\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,longtable,array,fancyhdr}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!60!black]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\one}{\mathbf 1}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\D}{\mathbb D}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Eo}{E^{\circ}}
\newcommand{\av}{\operatorname{av}}
\newcommand{\crad}{\operatorname{crad}}

\newcommand{\Span}{\operatorname{span}}
\newcommand{\id}{\operatorname{id}}

\newcommand{\Glu}{\mathfrak G}
\newcommand{\norm}[1]{\left\|#1\right\|}

\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,d}

\setlist[enumerate]{itemsep=3pt,topsep=5pt}
\setlist[itemize]{itemsep=3pt,topsep=5pt}
\hypersetup{pdftitle={Towards a conformal field theory of critical percolation. IV. Compatible renormalized fusions},pdfauthor={Alberto Gandolfi},pdfsubject={Compatible renormalized fusions in critical percolation, December 19, 2026}}
\begin{document}
\hypersetup{pageanchor=false}
\begin{titlepage}
\centering
\vspace*{2mm}
{\Large Towards a conformal field theory\\[3pt] of critical percolation. IV.\par}
\vspace{6mm}
{\LARGE\bfseries Compatible renormalized\\[4pt] fusions\par}
\vspace{7mm}
{\large Alberto Gandolfi$^{1,2}$\par}
\vspace{5mm}
{\small $^1$Division of Science, New York University Abu Dhabi,\\
PO Box 129188, Abu Dhabi, United Arab Emirates.\\[4pt]
$^2$NYUAD Center for Interdisciplinary Data Science \& AI (CIDSAI),\\
NYUAD Research Institute, New York University Abu Dhabi,\\
PO Box 129188, Abu Dhabi, UAE.\\[5pt]
Email: \href{mailto:ag189@nyu.edu}{ag189@nyu.edu}\par}
\vspace{6mm}
{\small December 19, 2026\par}
\vspace{4mm}
\begin{minipage}{0.92\textwidth}
\small
\begin{center}\textbf{Abstract}\end{center}

We continue the construction of the conformal field theory of critical site percolation on the triangular lattice. As several density insertions approach the same point, we ask whether the expansion of their product depends on the order in which we combine the fields.

For four insertions we prove that the leading term and the first correction, including its possible logarithmic contribution, are independent of the grouping wherever the corresponding expansions apply. Four is the smallest number of fields for which the pentagon relation of conformal field theory arises.

The main difficulty is that a term in the remainder of one expansion may contribute to a coefficient in the next. We show how to account for these contributions in all five ways of grouping four fields in a fixed order.

In the course of the proof, we show that a possible contribution of dimension $5/4$ left open in Paper~III vanishes. We also obtain a uniform expansion for three nearby density insertions. After averaging over their common orientation, the first possible correction to the leading density term is a multiple of the field of dimension $77/48$ constructed in Paper~II.

As an application, we determine the first correction to the factorization of a six-site connection probability as four of the sites approach one another.

\par\smallskip
{\bf Status of this version.} This is a preliminary preprint. The detailed verification of the mathematical arguments and their dependencies is ongoing and is not yet complete. The manuscript is being made public to make the arguments available for scrutiny and discussion while this verification continues. Its mathematical claims should therefore be regarded as provisional.
\end{minipage}
\vfill
\begin{minipage}{\textwidth}\small
\end{minipage}
\end{titlepage}
\pagenumbering{roman}
\hypersetup{pageanchor=true}
\begingroup
\small
\tableofcontents
\endgroup
\clearpage
\pagenumbering{arabic}

\section{Introduction}\label{sec:introduction}

Consider four density insertions approaching the same point. We may
combine them in two pairs, or start with one pair and bring in
the remaining two insertions successively. For instance, writing
$\Phi_j=\Phi(z_j)$, we may group the four fields as
\[
  (\Phi_1\Phi_2)(\Phi_3\Phi_4)
  \qquad\hbox{or}\qquad
  ((\Phi_1\Phi_2)\Phi_3)\Phi_4 ,
\]
keeping the order of the fields fixed. By \emph{fusion} we mean the
expansion of a product of fields as their points of insertion
approach one another.

Already for three fields we may ask whether the expansions obtained
from $(AB)C$ and $A(BC)$ agree wherever both apply. This is the
question of associativity of the operator product expansion. With
four fields a further question arises. We can pass from $((AB)C)D$
to $A(B(CD))$ in two steps, through $(AB)(CD)$, or in three steps,
through $(A(BC))D$ and $A((BC)D)$. The five groupings form the
vertices of a pentagon, each side corresponding to a change from
$(XY)Z$ to $X(YZ)$ (Figure~\ref{fig:pentagon}). In conformal field
theory, the requirement that the two sequences of changes give the
same result is known as the \emph{pentagon relation}.

Here we establish this compatibility for the leading term and the
first correction in the product of four density fields. Since each
grouping starts from the same percolation observable, one expects
to obtain the same coefficients. The difficulty is that a term in
the remainder of one fusion may contribute to a coefficient in the
next. We prove that these contributions have well-defined limits
and that their total change along the two paths is the same
(Section~\ref{sec:five-trees}, equation~\eqref{eq:pentagon}).

Recall that Camia~\cite{CamiaDensity} introduced the density field $\Phi$
of critical percolation by assigning to each open cluster an independent
random sign, equally likely to be $+1$ or $-1$. Closed sites are
assigned the value zero. The expectation of the product of these
values at four sites is the probability that all four belong to the
same open cluster or that they belong in pairs to two distinct open
clusters. Notice that the parentheses in the products above do not
prescribe which sites are connected.

In Paper~I~\cite{PaperI} we constructed the bulk stress tensor and
derived the Ward identities for its joint correlations with $\Phi$.
In Paper~II~\cite{PaperII} we obtained the scalar field $\Eo$ of
dimension $5/4$ by studying the effect of closing a small disk on
connection probabilities. In Paper~III~\cite{PaperIII}
we showed how $\Eo$ and its logarithmic partner $L_\ell$ arise when
two density marks approach each other. In particular, if the two marks
are a distance $r$ apart and have midpoint $z$, then
\[
 \frac{\Phi(z-r/2)\Phi(z+r/2)}
      {\langle\Phi(z-r/2)\Phi(z+r/2)\rangle}
 =\one+r^{5/4}\bigl[\kappa\log(\ell/r)\Eo(z)+L_\ell(z)+o(1)\bigr],
\]
where $\ell$ is a reference length and $\kappa>0$. We first take the lattice mesh
to zero at fixed separation and then let $r$ tend to zero.

To use this expansion when a third mark also approaches $z$, we need
to know how the error depends on the distance of the third mark from
the pair. As in the preceding papers, we surround the nearby marks by
a circle and record which sites on the circle are open, which of them
are connected inside the disk and whether each of the corresponding
clusters contains an even or an odd number of marks. We estimate the
error uniformly over all events determined by this information.
Thus the same estimate applies however the clusters reaching the
circle are joined outside it (Section~\ref{def:rows}).

Our first result answers a question left open in Paper~III. When a
density approaches $\Eo$, the leading term after angular averaging is
proportional to $\Phi$, and the first correction is given by the
field $\Psi$ of dimension $77/48$ constructed in Paper~II. For the analogous fusion of a density with $L_\ell$, we take $\ell$
equal to the distance between the two insertions. In this case the
expansion of Paper~III allowed a further term before the contribution
of $\Psi$. Its coefficient $\Omega$ would have dimension
$5/4$ and would change sign upon reversing all the cluster signs.
We prove that $\Omega=0$.

The same cancellation occurs when three marks approach one another
with their relative positions fixed up to a common rotation and
dilation. After averaging over the angle of rotation, the first possible correction to
the leading density term is again proportional to $\Psi$. We also
compare this limit with the one in which two marks are much closer
to each other than to the third. Notice that replacing the close pair
by the identity leaves the third density at its original position.
Keeping this position in the subtraction allows us to make the
estimate uniform even as the ratio of the two distances tends to zero
(Section~\ref{subsec:uniform-triples}).

To see why these terms vanish, we consider the following boundary conditions.
We divide the boundary of a disk into four arcs, alternately open and closed.
We mark one of the open arcs and let the angular length
$\theta$ of the other tend to zero
(Figure~\ref{fig:unmarked-boundary-arc}). In
Section~\ref{sec:critical-space} we show that, if any of the
coefficients in question were nonzero, the effect of closing the
unmarked arc would be of order $\theta^{1/3}$. On the other hand,
closing this arc can affect the event that every cluster contains
an even number of marks only if two open clusters extend away from
the arc, with a closed path between them. The probability of these three arms tends to zero
faster than $\theta^{1/3}$. Since the response to these boundary
conditions determines the coefficients for every exterior observation,
they must all vanish (Theorem~\ref{thm:critical-vanishing}).

For four nearby density marks we determine the coefficients of
$\one$, $L_r$ and $\Eo$ in the normalized product, where $r$ now
denotes the scale of the four marks. For each of the five groupings
we keep track separately of the terms retained at intermediate
stages and of the remainders. For instance, when we first combine two
pairs we must also consider the product of the two remainders. When
we first combine three marks, the angular dependence removed by
averaging over their common orientation must be included in the
remainder. We prove that the two contributions to the coefficients
converge separately as the auxiliary radii used to construct the
fields tend to zero independently. Wherever two groupings apply, the
change in one contribution is exactly compensated by the change in the
other (Theorem~\ref{thm:maincompat} and Figure~\ref{fig:pentagon}).

To compute the coefficients for two pairs, we determine the
three-point functions of $\Eo$ and $L_\ell$. Only the one with
three logarithmic insertions can be nonzero. Its constant $C_{LLL}$
is independent of the reference lengths and remains to be evaluated
(Proposition~\ref{prop:ELL-vanishing}). We also show that the
level-two null identity satisfied by $\Eo$ in Paper~II fails for its
logarithmic partner (Proposition~\ref{prop:null-defect-density}).

Finally, place four marks near the origin at scale $r$ and two others
at $-D$ and $D$. Consider the probability that the six marks can be
paired so that the sites in each pair are joined by an open path.
The two distant sites need not be paired with each other. We divide
this probability by the product of the analogous probability for the
four nearby sites and the probability that the two distant sites are
connected. After the mesh limit, the ratio has the expansion
\[
 1+\Lambda t^{5/4}\log(1/t)+M t^{5/4}
   +O\bigl(t^{5/4+\eta_4}[1+\log(1/t)]\bigr),
 \qquad t=r/D\downarrow0,\quad \eta_4>0 .
\]
Both coefficients depend on the shape of the four nearby marks.
Each admissible grouping, with its correction included, gives the
same values (Theorem~\ref{thm:six-mark}).

Sections~\ref{sec:main}--\ref{sec:related} summarize the results and
their relation to the literature. The formal development begins in
Section~\ref{sec:foundation}, followed by the strong Ward estimates
in Section~\ref{sec:ward}. We treat scalar triples, uniform nested
fusion, and the critical coefficient space in
Sections~\ref{sec:triple-packets}--\ref{sec:critical-space}.
Sections~\ref{sec:four-input}--\ref{sec:five-trees} construct the
common extraction and compare the five trees, while
Section~\ref{sec:collision-probabilities} derives the connectivity
asymptotics. We discuss the remaining amplitude and construction questions in
Section~\ref{sec:scope}.

\section{Main results}\label{sec:main}
Let $\boldsymbol\zeta=(\zeta_1,\ldots,\zeta_4)$ be four distinct points in the plane. We bring them together at $z$ by considering the normalized product
\[
 F_{\boldsymbol\zeta,r}(z)=r^{4x}\prod_{j=1}^4\Phi(z+r\zeta_j),
 \qquad x=5/48 .
\]
Here $x$ is the dimension of $\Phi$. We use the normalizations of Section~\ref{def:fields}. A protected configuration keeps a positive distance between the disks containing the local insertions and the other insertions or exterior observations.

\subsection{Common extraction and substitution}
A cluster reaching the observation circle is called odd if it contains an odd number of marked sites. With four density insertions inside the circle, only configurations with zero, two or four such clusters contribute after averaging over the signs of the clusters that do not reach the circle. We denote by $\mathcal S_4$ the norm completion of the space of regular even-parity packets with at most four odd clusters, as specified in Section~\ref{sec:four-input}. Theorem~\ref{thm:Pi4} constructs a bounded linear map
\[
\Pi_4S=(v(S),a(S),b(S))
\]
giving the coefficients of the identity, $L_r$ and $\Eo$, respectively. At a local scale $r$ and a protected outer scale $D$ it satisfies
\begin{equation}\label{eq:mainextract}
\left\|S-v(S)\one-r^{5/4}[a(S)L_r+b(S)E^\circ]\right\|_{D,*}
\le C\|S\|_{\mathrm{loc},*}
(r/D)^{5/4+\eta_4}[1+\log(D/r)]
\end{equation}
for some $\eta_4>0$. The norm on the left measures the largest error over all functions of the boundary record bounded in absolute value by one. The domain of $\Pi_4$ includes products of the two pair remainders. Lemma~\ref{lem:substitution} allows us to substitute these expansions in a larger protected configuration and to remove the auxiliary cutoffs independently.

\subsection{Convergence and compatibility of the five descriptions}
Each way of placing parentheses corresponds to a binary tree $T$. We compare two trees on compact sets of shapes for which both groupings are admissible and the configurations at each intermediate step are uniformly protected.

\begin{theorem}[Separate coefficient limits and compatibility]\label{thm:maincompat}
Use the source framework of Proposition~\ref{thm:predecessor-framework}, the scalar triple expansion of Theorem~\ref{thm:scalar-triple-transfer}, and the common extraction of Theorem~\ref{thm:Pi4}, all on their stated protected source domains. For the normalized four-density source $F_{\boldsymbol\zeta,r}$ and each of the five ordered binary trees
\[
(((12)3)4),\quad ((1(23))4),\quad (1((23)4)),\quad
(1(2(34))),\quad ((12)(34)),
\]
the coefficient maps of the retained terms and of the remainders
converge separately, uniformly on each compact overlap, as
the regulator of each compensated packet tends independently
to zero. Denote their respective limits by $\mathbf C_T^0$ and
$\mathbf H_T$. They satisfy
\begin{equation}\label{eq:maincompat}
\mathbf C_T^0+\mathbf H_T=\Pi_4F_{\boldsymbol\zeta,r}=: \mathbf C.
\end{equation}
The remainders include the angular components outside the scalar
intermediate packet. On an overlap of two tree descriptions, their
coefficient maps obey the affine compatibility relation
\[
\mathbf H_{T'}=\mathbf H_T+\mathbf C_T^0-\mathbf C_{T'}^0.
\]
\end{theorem}

Thus any difference between the contributions of the retained terms in two groupings is exactly compensated by the difference between the contributions of their remainders. Section~\ref{sec:five-trees} proves the separate convergence and identifies the common sum in~\eqref{eq:maincompat}.

\subsection{A six-mark probability ratio}
Place four marks at $r\zeta_1,\ldots,r\zeta_4$ and two marks at $-D,D$. Let $\mathcal E_6$ be the event that all six marked sites are open and every cluster contains an even number of marks. Thus the marks are distributed among the clusters as $6$, $4+2$ or $2+2+2$. Let $\mathcal E_4$ be the analogous event for the four nearby marks and $\mathcal C_2$ the event that the two distant sites are connected by an open path. For $t=r/D$ and lattice mesh $a$, define
\[
\mathscr R_{\boldsymbol\zeta}(t)=\lim_{a\downarrow0}
\frac{\Prob_a(\mathcal E_6)}
{\Prob_a(\mathcal E_4)\Prob_a(\mathcal C_2)}.
\]

\begin{theorem}[Six-mark expansion from common extraction]\label{thm:mainratio}
As $t\downarrow0$, uniformly for $\boldsymbol\zeta$ in a compact set $K$ of distinct quadruples,
\begin{equation}\label{eq:mainratio}
\mathscr R_{\boldsymbol\zeta}(t)=1+\Lambda_{\boldsymbol\zeta}t^{5/4}\log(1/t)
+M_{\boldsymbol\zeta}t^{5/4}
+O_K\big(t^{5/4+\eta_4}[1+\log(1/t)]\big).
\end{equation}
Writing $(V,A,B)=\Pi_4F_{\boldsymbol\zeta,r}$, one has $V>0$ and
\begin{align*}
\Lambda_{\boldsymbol\zeta}
 &=2^{5/4}\kappa C_\circ\frac{A(\boldsymbol\zeta)}{V(\boldsymbol\zeta)},\\
M_{\boldsymbol\zeta}
 &=\frac{2^{5/4}}{V(\boldsymbol\zeta)}
 \big[A(\boldsymbol\zeta)(C_{LL}-\kappa C_\circ\log2)
                  +C_\circ B(\boldsymbol\zeta)\big].
\end{align*}
Theorem~\ref{thm:maincompat} identifies these coefficients with the
values obtained from each corrected fusion tree wherever it is admissible.
\end{theorem}

Here $C_\circ$ and $C_{LL}$ are the leading coefficients in the fusion of $\Phi$ with $\Eo$ and $L_\rho$, respectively (Section~\ref{def:fields}). The formula for $M_{\boldsymbol\zeta}$ applies also when $\Lambda_{\boldsymbol\zeta}=0$.

\subsection{Vanishing and uniform scalar matching}
In the angular average of the product of $L_\rho$ and a density at distance $\rho$, Paper~III left open the possibility of a term of relative order $\rho^{55/48}$ with coefficient $\Omega$. A field of dimension $5/4$ would occur at this order since $5/4-5/48=55/48$. The corresponding coefficients for three density marks of fixed shape and for a close pair approaching a third mark are $\mathcal A_{\boldsymbol\zeta}$ and $\Gamma_\tau$, respectively (Sections~\ref{def:fields}, \ref{sec:triple-packets} and~\ref{sec:nested-scalar}). We prove
\begin{equation}\label{eq:main-critical-vanishing}
 \Omega=0,\qquad
 \Span\{\Omega,\Gamma_\tau,\mathcal A_{\boldsymbol\zeta}\}=\{0\},
\end{equation}
for every nondegenerate shape in those definitions. This is an
equality in the complete local source space. In particular, each of these coefficients vanishes against every bounded exterior observation. The proof combines
the common four-tip reconstruction, its amplitude relations, and a
boundary three-arm comparison
(Theorem~\ref{thm:critical-vanishing}).

Consequently, for a fixed nondegenerate triple shape, the first possible correction to the leading density in the normalized angular average is proportional to $\rho^{3/2}\Psi$, with error $O(\rho^{61/40})$ at fixed observation radius. The same conclusion holds for the product of $L_\rho$ and $\Phi$ after the normalization in~\eqref{eq:Ndef}.

For a close pair, let $\rho$ be the distance from its midpoint to the third mark and $\varepsilon\rho$ the separation of the pair. The estimate for the pair remainder contains the factor $q_\varepsilon=\varepsilon^\eta[1+\log(1/\varepsilon)]$, where $\eta>0$ is the convergence exponent for a pair in Paper~III. After the subtractions in~\eqref{eq:compensated-U}, we recover the same coefficient of $\Psi$ as in the fusion of $L_\rho$ with $\Phi$. The factor $q_\varepsilon$ and the cancellation in~\eqref{eq:main-critical-vanishing} allow $\varepsilon$ and $\rho$ to tend to zero independently (Corollary~\ref{cor:nested-after-critical-cancellation}).
By keeping the third density at its actual position in the contribution of the identity, we obtain an estimate uniform in the choice of the close pair and in its relative separation (Section~\ref{subsec:uniform-triples}).

\section{Related work}\label{sec:related}
\subsection{Scaling limits and local responses}
Cardy's crossing formula and Smirnov's conformal-invariance theorem
provide the starting point for the conformal description of planar
percolation~\cite{Cardy,Smirnov}. The one-arm exponent of
Lawler--Schramm--Werner and the polychromatic-arm exponents of
Smirnov--Werner determine the powers used in our local
estimates~\cite{LSW,SW}. Camia--Newman's full scaling limit and
exploration convergence, together with the quad-crossing framework of
Schramm--Smirnov, allow us to pass between discrete explorations and
continuum domains~\cite{CNFull,CNExploration,SS}. We use the arm
separation and marked-face constructions of Garban--Pete--Schramm when
we restore the connections left outside the source
disk~\cite{GPSMeasures}.

Camia introduced the cluster-sign density field and studied its conformal covariance~\cite{CamiaDensity}. For separated density roots we use the even-block sum of the exact partition weights constructed in \cite[Theorem~10.1 and Lemma~11.1]{PaperI}. In a domain left by exploration we retain the labels of its boundary arcs as in \cite[Theorem~11.1]{PaperIII}. Papers~I--III use the complete local
connection record to construct the stress, scalar, logarithmic,
and subleading fields~\cite{PaperI,PaperII,PaperIII}. Our contribution
is to compose their local limits with uniform control of intermediate
collisions. Zhan's two-curve Green function~\cite{Zhan} supplies the
four-tip propagation used in this analysis; we identify the common
geometric factor of the resulting critical fields and prove that its
attachment amplitudes determine the full local row. A comparison at
a shrinking unmarked boundary arc then forces these odd critical
responses to vanish.

\subsection{Logarithmic correlations and conformal blocks}
Vasseur--Jacobsen--Saleur identified logarithmic observables in
percolation~\cite{VJS}. Camia and Feng studied logarithmic density correlations~\cite{CFLog,CFOPE} and defined a microscopic energy and a logarithmic partner~\cite[(1.8), (1.15), (1.23)]{CFEnergy}. Our coefficient maps use the disk response $E^\circ$ constructed in \cite[Theorems~4.3--4.4]{PaperII} and the compensated density-pair field $L_\ell$ constructed in \cite[Theorem~5.1]{PaperIII}. Their source prescriptions fix the normalization and the reference length.

The interchiral bootstrap of He--Jacobsen--Saleur describes geometrical
Potts four-point functions~\cite{HJS}; He studies logarithmic operators
at central charge zero~\cite{He}, and Nivesvivat--Ribault--Jacobsen
derive analytic structure constants for critical loop
models~\cite{NRJ}. These results provide a broader analytic setting for
our finite coefficient sector. We determine its maps from the specified
percolation sources and keep the three-point amplitude $C_{LLL}$ in
the formulas where it occurs.

\subsection{Fusion and gluing in probabilistic conformal field theory}
The construction of Ising spin correlations by
Chelkak--Hongler--Izyurov is an important comparison for local
conformal limits~\cite{CHI}. In Liouville theory,
Kupiainen--Rhodes--Vargas prove local conformal identities and the
DOZZ structure constant, while Baverez--Wong establish fusion
asymptotics~\cite{KRVLocal,KRVDOZZ,BW}. The bootstrap and gluing
results of Guillarmou--Kupiainen--Rhodes--Vargas relate these local
objects to the composition of surfaces~\cite{GKRVBootstrap,GKRVSegal}.
Baverez--Guillarmou--Kupiainen--Rhodes--Xie construct Virasoro conformal
blocks and the associated modular functor for $c>25$~\cite{Blocks2026}.

Our comparison concerns the five binary descriptions of a fixed
four-density source. For each description, the retained coefficient
maps and the remainder maps converge separately and uniformly
on compact overlaps, with independent regulators. We evaluate all
these maps through the same bounded extraction. Their common sum
implies an affine compatibility relation, whose cocycle identity
follows by telescoping the coefficient differences. The local
convergence estimates also supply ingredients for more general
gluing questions in percolation.

\subsection{Connectivity formulas}
Beliaev--Izyurov and Conijn prove percolation factorization
formulas~\cite{BI,Conijn}. The three-point connectivity constant
predicted by Delfino--Viti~\cite{DV} is treated in the CLE
integrability work of Ang--Cai--Sun--Wu~\cite{ACSW}. Cai derives
boundary four-point connectivities for conformal loop
ensembles~\cite{Cai2026}, and Ang and collaborators propose exact
three-point functions for critical loop models~\cite{Ang2026}.

The probability ratio studied here counts every configuration in which
each cluster meeting six marked sites contains an even number of
marks. Thus it includes marked-cluster patterns $6$, $4+2$, and
$2+2+2$. We identify its first two corrections when four marks approach
one another, and express their shape dependence through the common
vacuum, logarithmic, and scalar coefficients.

\clearpage
\section{The model, boundary records, and local sources}\label{sec:foundation}
We begin with the information that must cross the boundary of a small
source region. Along with the cluster connections, we record the parity
marks that determine whether a completed sign expectation survives.
Throughout, $B_d(z)$ is the Euclidean disk of radius $d$ about $z$, and
$\D=B_1(0)$.

\subsection{Percolation, clusters, and boundary conditions}
Let $\mathbb T=\{m+n e^{i\pi/3}:m,n\in\mathbb Z\}$, with two vertices adjacent when their distance is one. At mesh $a>0$, the vertices of the triangular lattice $a\mathbb T$ are independently declared open or closed, each with probability $1/2$. Equivalently, color the hexagonal cells of the dual tiling by the state of their centers. An open path is a nearest-neighbor sequence of open vertices. An open cluster is a maximal set joined by open paths. We write $K\leftrightarrow K'$ if an open path joins the two specified vertex sets, allowing the deterministic identifications imposed by the boundary condition. A closed path is defined by reversing the colors.

A discrete domain is a finite connected union of cells approximating an open planar set. An unexplored source domain is the union of the fresh, unforced cells. Boundary colors are imposed on incident exterior boundary cells: an open boundary arc is forced open and a closed boundary arc is forced closed. An explored domain excludes both colored layers already revealed beside the exploration. All marked-domain convergence statements concern this fresh domain. For smooth initial boundaries this is the usual one-cell approximation; for rough generated boundaries we explicitly exclude the revealed layers. A \emph{wired terminal} is a specified boundary set whose vertices are additionally identified for purposes of connectivity. Distinct terminals remain distinct until an open path or an explicitly declared deterministic wire joins them. Two arcs having the same color does not, by itself, wire them together. A \emph{bank} is an open boundary arc with a specified terminal label. The outgoing record includes all boundary labels and deterministic identifications. A boundary tip is a change between an open and a closed boundary run; a four-tip component has four such changes in cyclic order.

The law with forced boundary colors is the product law on all remaining cells. If a collection of cells is explored by a rule using only the colors already revealed, the unexamined cells remain independent with their original parameter. We use this elementary product-measure fact as the spatial Markov property. A random revealed set with this property is called a stopping set. All finite-mesh conditional identities below are first proved for such sets.

For $0<s<t$, an arm across the annulus $B_t(z)\setminus\overline{B_s(z)}$ is a monochromatic path joining its two boundary components. A $j$-arm event requires $j$ disjoint such paths with a specified cyclic color sequence. A polychromatic event uses both colors; an alternating event has alternating open and closed colors. Half-plane arms are restricted to a half-annulus. The established exponents used below are
\begin{equation}\label{eq:arms}
x=\frac5{48},\qquad a_j=\frac{j^2-1}{12}\quad(j\ge2\text{ polychromatic}),\qquad a_{1,\partial}=\frac13.
\end{equation}
For example, a bound with slack means $\Prob(A_j(s,t))\le C_\eps(s/t)^{a_j-\eps}$ for every fixed $\eps>0$. We use \cite{LSW,SW} for these exponents, generally with slack below the limiting exponent. Russo--Seymour--Welsh estimates mean uniform positive crossing bounds for fixed-aspect-ratio rectangles, also used through standard arm separation and annular gluing; see \cite[Sections~3.2 and~4.2]{SW} and \cite[Section~2.1]{GPSMeasures}. An event is increasing if turning additional cells open cannot destroy it. The FKG inequality for the product law says $\Prob(E\cap F)\ge\Prob(E)\Prob(F)$ for two increasing events.

Let $\pi_a(t)$ be the probability that the cell nearest $0$ has an open arm to radius $t$ in the full plane, and put $\pi_a=\pi_a(1)$. We use the normalization
\begin{equation}\label{eq:onearmratio}
\lim_{a\downarrow0}\frac{\pi_a(t)}{\pi_a}=t^{-x},\qquad t>0,
\end{equation}
as in \cite[(10.2) and (11.3)]{PaperI}. Fixed multiplicative normalizations of the density field will be stated separately.

\subsection{Planar and conformal geometry}
A crosscut of a simply connected domain is a simple open curve in the domain whose two ends approach its boundary and whose removal separates the domain. A prime end specifies a boundary approach by a nested chain of crosscuts; for the domains below it is equivalently a point of the prime-end boundary circle furnished by a Riemann map. We use the prime-end compactification and kernel convergence in the sense of \cite[Chapters~1--2]{Pommerenke}. This convention distinguishes different sides of a slit even when they have the same Euclidean endpoint.

If $U$ is simply connected and $z\in U$, choose $f:U\to\D$ with $f(z)=0$. Its conformal radius is $\crad(U,z)=|f'(z)|^{-1}$, independent of the remaining rotation. A sequence of pointed domains converges in the Carath\'eodory sense when the inverses of their normalized disk maps converge locally uniformly in $\D$ to a nonconstant univalent map, where univalent means injective and holomorphic. Marked convergence additionally requires convergence of the images of all specified prime ends on the unit circle. A quad is a topological disk with four cyclically ordered boundary sides, or equivalently a homeomorphic image of $[0,1]^2$ with its sides distinguished. Its crossing event asks for an open path joining the two designated opposite sides. The continuum quad-crossing space and its Borel sigma-field are those of \cite[Section~1.3 and Theorem~1.13]{SS}. We use convergence of finite families of crossing events in that topology.

A \emph{protected configuration at scale $d$} places all local source modifications strictly inside designated disks and leaves a positive collar between these disks, any other insertion, and the exterior test. A family is \emph{uniformly protected} when the normalized separation and collar widths have a fixed positive lower bound. Constants indexed by a compact set $K$ may depend on these bounds. Throughout, compact families of source configurations include uniform lower bounds on these normalized separations and collars. A conformal germ is the restriction of a conformal map to a fixed
smaller disk about the source. We call it normalized when, in the
chosen local coordinates, it satisfies $f(0)=0$ and $f'(0)=1$.
We compare germs by the supremum of their maps and of the finitely
many derivatives used on that disk. Families of germs are chosen on
fixed nested disks with the same collar bounds.

\subsection{Local rows and the complete-record norm}\label{def:rows}
Fix a local disk $B_d(z)$. Integrate over its cells and record the occupations of the cut cells, the equivalence relation describing open connections between them, the boundary labels, and the cluster parities required by the observable. The resulting signed measure on the finite set of possible records is called a \emph{local row}. A cluster parity is the number of marked density roots in that cluster modulo two. An odd cluster that disappears before reaching a completion makes the density-sign expectation zero; an even disappearing cluster may be erased. We also record even clusters while they can still affect connections.

The variation of a finite signed row $\lambda$ is
\[
\norm{\lambda}_{\mathrm{var}}=\sup_{|g|\le1}|\lambda(g)|.
\]
For stress insertions, complex derivatives, and nonzero angular modes we use the complexified row space. At a
finite cut its norm is the sum of the absolute values of its complex
coordinates; quotient and completion are then taken as for real rows.
Every real completion kernel extends complex linearly and remains
a contraction. This convention also applies to the complex Ward
derivatives in the proof.

All subtractions are made on the same mesh and the same outgoing record space. The \emph{upper variation seminorm} of a regulated row family is the mesh upper limit of this quantity, followed by the explicitly prescribed regulator limits. Quotienting families at zero seminorm and completing defines the local source space. We denote its norm by $\norm{\cdot}_{d,*}$. We use the conventions of \cite[Section~9.2, equation~(9.5)]{PaperI}, \cite[Section~4.2]{PaperII}, and \cite[Section~4.2]{PaperIII}. Thus each comparison takes place on the same finite record before
passing to the mesh upper limit.

An \emph{exterior completion} fills the unexamined region and reads the final observable, using only this boundary record. It is a Markov kernel (a transition rule assigning a probability measure to each input record), or a deterministic push-forward, and has variation norm at most one. Gluing two disjoint local rows means taking their product and applying the common completion kernel. We write this bounded bilinear map as $\Glu$. If a completion also includes normalized distant density roots, its explicitly stated bounded-completion constant is included in the operator bound.

\subsection{Derivatives and uniform estimates}
For $z=u+iv$, we write
$\partial_z=(\partial_u-i\partial_v)/2$ and
$\partial_{\bar z}=(\partial_u+i\partial_v)/2$. A distribution in
the source coordinates is a continuous linear functional on their
smooth compactly supported test functions; its derivatives are defined
by integration by parts. A strong derivative of a local row is a limit
of difference quotients in $\|\cdot\|_{d,*}$. We establish the strong
derivatives needed below in Section~\ref{subsec:strong-ward}.

For $u\ge0$, $O_{d,*}(u)$ denotes a row of norm at most $Cu$ at the cut of
scale $d$. A shape compact is a compact family of configurations in
which the specified source points remain distinct. Uniform estimates
on such a family allow the constant to depend on its minimum separation
and the fixed protecting collars. A regulator is an auxiliary positive
length in a field approximation; we take the mesh limit with these
lengths fixed before applying the stated regulator estimates.

\subsection{Fields and their local approximations}\label{def:fields}
Give each open cluster an independent random sign with values $\pm1$, equally likely. A density insertion at an open root is $c_\Phi\pi_a^{-1}$ times its cluster sign, where $c_\Phi>0$ fixes the continuum normalization; the insertion is zero at a closed root. Averaging over the signs makes a product nonzero exactly when every marked cluster has even parity. The scaling limit is denoted $\Phi$. We choose its multiplicative normalization so that
\begin{equation}\label{eq:fieldnorms}
\langle\Phi(u)\Phi(v)\rangle=|u-v|^{-2x},\qquad x=5/48.
\end{equation}
Here angle brackets are the resulting signed correlation functional, obtained by completing all local rows. The lattice sign convention and the even-block identity are Camia's \cite[(1.8)--(1.9)]{CamiaDensity}. Paper~I constructs each exact partition appearing in the even-block sum and its finite-hole limit \cite[Theorem~10.1(i)--(ii) and Lemma~11.1]{PaperI}. The positive plane pair amplitude in \cite[Corollary~14.2]{PaperI} fixes $c_\Phi$ for \eqref{eq:fieldnorms}.

For the prescribed lattice approximation of $B_\rho(z)$, let $N_a(\rho,z)$ be its number of cells and set
\[
H_{a,\rho,z}=2^{N_a(\rho,z)}\one_{\{\text{all those cells are closed}\}}.
\]
Multiplication by $H_{a,\rho,z}$ is the operation of forcing that disk closed in an expectation. The scalar response $E^{\circ}(z)$ is the regulated limit of $\rho^{-y}(1-H_{a,\rho,z})$, where $y=5/4$. Its normalization is fixed by this source prescription and
\begin{equation}\label{eq:E3}
\langle E^{\circ}(z)\Phi(u)\Phi(v)\rangle
=C_{\circ}\frac{|u-v|^{y-2x}}{|z-u|^y|z-v|^y},\qquad C_{\circ}>0.
\end{equation}
The disk construction and its positive three-point normalization are proved in \cite[Theorems~4.3--4.4 and Section~5]{PaperII}. In the microscopic sign-pair convention the field is $k_{\mathrm{mic}}E^\circ$, where $k_{\mathrm{mic}}$ is the positive constant $k$ of \cite[Theorem~5.14]{PaperIII}. All scalar coefficients below use the disk normalization of \eqref{eq:E3}.

The unit or vacuum insertion $\one$ is the source with no insertion: multiplying a row by it leaves every completed correlation unchanged. Put $k=y-2x=25/24$ and define the finite density-pair quotient
\[
Q_u(z)=|u|^{-k}\big[\Phi(z-u/2)\Phi(z+u/2)-|u|^{-2x}\one\big].
\]
The logarithmic field with reference length $\ell>0$ is the limit of
\begin{equation}\label{eq:Ldef}
Q_u(z)-\kappa\log(\ell/|u|)E^{\circ}(z),\qquad u\to0,
\end{equation}
with $\arg u$ held fixed. Paper~III proves convergence on the complete record and in finite separated correlations, with the same limit for every angle \cite[Theorem~5.1]{PaperIII}. The positive dimensionless constant $\kappa$ is fixed by the same
construction. The first-merger expansion and a covariance lower bound give $\kappa=b_\Phi\chi>0$ and $C_{\log}=\kappa C_\circ>0$ in \cite[Section~5.8, (5.81)]{PaperIII}. The family obeys
\begin{equation}\label{eq:Lscale}
L_{\ell'}=L_\ell-\kappa\log(\ell'/\ell)E^{\circ}.
\end{equation}
We call a finite linear combination or angular average of local
sources a \emph{packet}. A \emph{compensated packet} includes every
subtraction in its defining expression, such as \eqref{eq:Ldef}; its
regulator belongs to that entire expression.

For $\av_\phi=(2\pi)^{-1}\int_0^{2\pi}\dd\phi$, define
\begin{align}
M_\rho&=\av_\phi\rho^y E^{\circ}(z)\Phi(z+\rho e^{i\phi})-C_{\circ}\Phi(z),\label{eq:Mdef}\\
N_\rho&=\av_\phi\rho^y L_\rho(z)\Phi(z+\rho e^{i\phi})-C_{LL}\Phi(z),\label{eq:Ndef}\\
B_\rho&=N_\rho-a_LM_\rho,\qquad
a_L=C_{LL}/C_{\circ}-18\kappa/5.\label{eq:Bdef}
\end{align}
The constant $C_{LL}$ is the leading coefficient of this logarithmic--density fusion. In the framework of \cite[Theorem~18.1]{PaperIII},
\begin{equation}\label{eq:OmegaPsi}
M_\rho=\rho^{3/2}\Psi+O_{d,*}(\rho^{61/40}),\qquad
N_\rho=\rho^{55/48}\Omega+a_L\rho^{3/2}\Psi+O_{d,*}(\rho^{61/40}).
\end{equation}
The powers in this display refer to a fixed outer cut. In particular, $B_\rho=\rho^{55/48}\Omega+O_{d,*}(\rho^{61/40})$. These equations define the critical coefficient notation $\Omega$; $\Psi$ is the subleading odd field constructed in \cite[Theorem~4.10 and Section~12]{PaperII}. Its weights are $(77/96,77/96)$ and dimension $77/48$. For a primary field, weights $(h,\bar h)$ specify the conformal
multiplier $f'(z)^h\overline{f'(z)}^{\bar h}$; their sum is its
scaling dimension and their difference its spin. For a general local
coefficient, scaling dimension refers to its law under similarities.
The critical coefficient $\Omega$ obeys the similarity law of dimension
$x+55/48=y$. We include it in the intermediate expansions;
Theorem~\ref{thm:critical-vanishing} will prove that it is zero.
A descendant such as $\partial\Phi$ denotes the derivative of the correlation functional in the source position, on the testing class where the derivative has been established.
The normalization of the subleading field is
\begin{equation}\label{eq:Psi-normalization}
 \langle\Psi(z)\Psi(w)\rangle
  =-\mathfrak k^2 C_\circ^2|z-w|^{-77/24},
 \qquad
 \mathfrak k=\frac5{12}
      \left(\frac{\Gamma(1/4)}{\Gamma(3/4)}\right)^2,
\end{equation}
as in \cite[(4.20) and Proposition~14.1]{PaperII}.
Here $\Gamma$ denotes Euler's gamma function. The mixed four-point input to this normalization is \cite[Theorem~4.8]{PaperII}. Its two-disk response counts successive bottlenecks with a plus sign and alternative routes with a minus sign \cite[Proposition~10.5 and (15.3)]{PaperII}.
We reserve $\kappa$ for the logarithmic mixing coefficient and
$k=y-2x$ for the pair exponent.

The stress insertion $T$ is the completed limit of the quadratically
normalized second angular coefficient of the small rotating
closed-ellipse source in
\cite[Section~4.3, equations~(4.8) and~(4.10), Theorem~9.1, and equation~(9.8)]{PaperI}; $\bar T$ uses the conjugate angular
weight. We keep one fixed ellipse shape parameter $e$ in these local rows.
Their identification in density-tested correlations is
\cite[Theorem~17.1]{PaperI}. A stress contour means the
integral around a fixed small circle separated from the other
insertions, with the analytic test factor specified by the Ward
identity. The fixed-contour convention is
\cite[Appendix~A.3, equation~(A.13)]{PaperI}. Its use with scalar
and logarithmic insertions below also requires the corresponding
mixed Ward identities from Papers~II--III.

\subsection{Radial exploration conventions}
\label{subsec:radial-conventions}

We use radial capacity to measure how far an exploration has approached
the source: elapsed time $t$ corresponds to conformal radius $e^{-t}$.
The radial SLE conventions are those of \cite[Section~2.1]{Zhan}.

Our radial Loewner normalization is
\begin{equation}\label{eq:radial-loewner-convention}
 \partial_t g_t(w)
 =g_t(w)\frac{e^{iW_t}+g_t(w)}{e^{iW_t}-g_t(w)},
 \qquad g_0(w)=w,
 \qquad g_t'(0)=e^t.
\end{equation}
The map $g_t$ sends the remaining component containing $0$ to
$\D$. Its removed set is the hull at time $t$; its conformal radius
at $0$ is $e^{-t}$. With $B_t$ a standard Brownian motion, taking
$W_t=W_0+\sqrt6 B_t$ defines radial stochastic Loewner evolution
at parameter six, denoted SLE$_6$. These
definitions and the boundary-point evolution are
\cite[Section~2.1]{Zhan}. We stop the percolation exploration outside a fixed source disk, as in the construction of \cite[Section~8.1, Lemma~8.1]{PaperI};
its local single-start SLE$_6$ realization and radialization before
the protecting disk is reached are supplied by
\cite[Section~7.1 and Lemma~7.3]{PaperII}. A frame rotating with the driving point
uses $e^{-iW_t}g_t$; it accounts for the common Brownian term in the
source angle and boundary angle below. The two-start balanced
exploration, in which two opposite marked tips are the targets,
has the convention of \cite[Section~4]{Zhan} and
\cite[Section~14]{PaperIII}.

\section{Ward estimates for local source spaces}\label{sec:ward}
An infinitesimal conformal change can be measured by a stress contour
surrounding the source. To use this fact inside a later fusion, we need
the derivative to exist in the norm of the complete boundary record.
We first identify the common local space supplied by Papers~I--III and
then prove this stronger differentiability statement.

\subsection{Joint sources and exterior completion}
\label{subsec:predecessor-proof}
A local field records how an experiment inside a small region changes
connections outside it. To combine several such experiments, we keep
one common cut and use the same rule for completing their boundary
records. We collect the results from Papers~I--III that make this
construction possible, including the finite boundary observations
needed when an exploration changes the surrounding domain.

A \emph{spectator} is an additional insertion separated from the
local source region, including its regulator support.

A Ward identity expresses a stress insertion as the infinitesimal
conformal variation of the other insertions. The identities used here
are those of \cite[Theorem~17.1 and Sections~17.2--17.5]{PaperI},
\cite[Theorem~4.4 and Section~5.5]{PaperII}, and
\cite[Theorem~6.1 and Section~12.1]{PaperIII}.
They are initially identities of distributions in the source
coordinates: we integrate against smooth compactly supported functions
before differentiating. Lemma~\ref{lem:protected-ward-taylor} below
establishes the stronger norm differentiability required for changes
of the collision shape.

Let the outer cut have scale $d$, and suppose that a local source $S$
lies inside a cut of scale $cd$, with fixed $0<c<1$. Choose a fixed
positively oriented circle $\gamma$, of length $O(d)$,
surrounding the inner cut and separated from both cuts, and let $v$ be holomorphic on
a neighborhood of the contour and its interior. We form $T(w)S$ by
disjoint local gluing, using the fixed ellipse shape of
Section~\ref{def:fields}.

The stress-center comparison in
\cite[Section~9.4, equations~(9.13)--(9.14)]{PaperI} follows from
the complete-row translation estimate~(4.13) and norm convergence
estimate~(9.8) of that paper. Applying those estimates before bounded
gluing yields
\[
 \|[T(w')-T(w)]S\|_{d,*}
 \le Cd^{-2}\left(\frac{|w'-w|}{d}\right)^{5/41}
                         \|S\|_{cd,*}
\]
for nearby contour points, with a fixed stress disk on each member
of a finite cover of $\gamma$. Thus $w\mapsto T(w)S$ is
norm-continuous along the contour, and we define
\[
 \mathscr W_vS=\frac{1}{2\pi i}\oint_\gamma v(w)T(w)S\,dw
\]
as the limit of Riemann sums in the completed row norm. Write
$\overline{\mathscr W}_v$ for the corresponding conjugate operation.
This agrees with the fixed-contour convention of
\cite[Appendix~A.3, equation~(A.13)]{PaperI}. The stress-row bound
and the contour length imply
\begin{equation}\label{eq:protected-contour-bound}
 \|\mathscr W_vS\|_{d,*}
 \le Cd^{-1}\sup_\gamma|v|\,\|S\|_{cd,*}.
\end{equation}
The bound extends the operation continuously to completed sources
and permits passage through source norm limits. Its constant depends
on the fixed annular geometry. A fixed finite number of nested
contours satisfies the analogous product bound.

\begin{proposition}[Compatible local sources]
\label{thm:predecessor-framework}
Use the source prescriptions of Section~\ref{def:fields} and one fixed
ellipse shape parameter for each stress prescription. The fields
$\Phi,E^\circ,T,\bar T,L_\ell,\Psi,\Omega$ belong to the local
completions of Section~\ref{def:rows}, with bounds
\begin{align}
 \|\Phi\|_{d,*}&\le Cd^{-x},&
 \|E^\circ\|_{d,*}&\le Cd^{-y},&
 \|T\|_{d,*}+\|\bar T\|_{d,*}&\le Cd^{-2},
 \label{eq:framework-old-bounds}\\
 \|L_\ell\|_{d,*}&\le Cd^{-y}(1+|\log(\ell/d)|),&
 \|\Psi\|_{d,*}&\le Cd^{-77/48},&
 \|\Omega\|_{d,*}&\le Cd^{-y}.
 \label{eq:framework-new-bounds}
\end{align}
The normalized scalar and stress Cauchy errors have exponents $11/15$
and $1/4$, respectively. Every fixed finite separated product can be
formed by bounded gluing, with independent regulators for its compensated factors. The resulting record includes the exterior
occupations, cluster partitions, and parities.

Fix a finite cyclic list of alternating boundary arcs and label each open arc separately. For every partition in which each interior root connects to another root or to a labeled arc, the density-normalized partition weight converges uniformly on the compact separated families of \cite[Theorem~11.1]{PaperIII}. For the conformal maps in that theorem the source-to-image covariance factors are $\prod_i|f'(q_i)|^x$, multiplying the weights in the image domain to give the original weights. Exterior wiring is applied afterward by the completion map.

The Ward identities and scalar null identities hold on the spectator
classes specified in Papers~II--III, as distributions in the moving
source coordinates. The expansions~\eqref{eq:OmegaPsi} hold in the
complete-record norm.
\end{proposition}

\begin{proof}
We first identify the common norm. Paper~I constructs the quotient of
same-mesh row families and its Banach completion in
\cite[Section~9.2, equation~(9.5)]{PaperI}; its conditional version
places the supremum over frontier occupations inside the mesh upper
limit. Paper~II adds the parity labels and the substochastic completion
rule in \cite[Section~4.2]{PaperII}, and Paper~III uses precisely this
space in \cite[Section~4.2]{PaperIII}. Restricting the three
constructions to the same cut therefore identifies their row spaces.
Since exterior completion contracts variation at every mesh, it also
acts continuously on the quotient and its completion.

The density bound follows by extracting its open arm to the local
cut. The other estimates in~\eqref{eq:framework-old-bounds} are
\cite[Theorem~9.1, equations~(9.4) and~(9.8)]{PaperI} and
\cite[Theorem~4.3]{PaperII}. Their Cauchy estimates have the stated
exponents. We keep the ellipse parameter fixed because the
complete-record stress limit in Paper~I has this parameter; its
identification in density-tested correlations is
\cite[Theorem~17.1]{PaperI}.
The logarithmic bound is \cite[Theorem~5.1]{PaperIII}.
The complete-record mixed expansions in
\cite[Theorem~18.1 and Sections~15--18]{PaperIII} construct
$\Psi$ and $\Omega$ and prove~\eqref{eq:OmegaPsi}.
Rescaling their bounds from a reference cut yields
\eqref{eq:framework-new-bounds}. The extracted $\Psi$ agrees with
\cite[Theorem~4.10 and Section~12]{PaperII} on its original
correlation class; Paper~II also constructs every fixed finite number
of separated copies in \cite[Theorem~4.11 and Section~13]{PaperII}.

For separated sources $S_1,\ldots,S_N$ and approximants
$S_{j,\epsilon_j}$, choose common bounds $B_j$ for each source and
its approximants. Multilinearity and bounded gluing give
\begin{equation}\label{eq:framework-telescope}
 \left\|\Glu(S_{1,\epsilon_1},\ldots,S_{N,\epsilon_N})
                   -\Glu(S_1,\ldots,S_N)\right\|_{d,*}
 \le C\sum_{j=1}^N
       \|S_{j,\epsilon_j}-S_j\|_{d_j,*}
       \prod_{i\ne j}B_i.
\end{equation}
Indeed, replace the factors one at a time and apply the product norm
bound to each difference. There are finitely many terms, and each
error tends to zero independently of the other regulators. For a
logarithmic factor, the approximant is the full expression in
\eqref{eq:Ldef}, whose norm is controlled by Paper~III's compensated
estimate. This proves joint convergence on the common completion.
For density-tested correlations, the required fixed-radius mesh
limits and bounded completion are supplied by
\cite[Theorem~10.1(i)--(iii), Lemma~11.1 and Sections~15--16]{PaperI}; the finite scalar
and mixed-chirality extension is
\cite[Theorem~4.4 and Sections~5.3--5.5]{PaperII}.

We next describe the boundary observations. The exploration of
\cite[Lemma~8.1 and Theorem~8.4]{PaperI} leaves a fixed source disk
unqueried. At mesh $a$, let $\tau$ denote its transcript, $\Pi_a$
its law, and $C_a(\tau)$ the map restoring the original outgoing
record. Conditional on $\tau$, the unexamined cells still have their
product law, and $C_a(\tau)$ has norm at most one. These objects
are common to all source modifications inside this disk.
Theorem~11.1 of \cite{PaperIII} then supplies the joint limits of
interior roots, separately labeled boundary arcs, and fixed closed
holes in the remaining domain. It proves continuity and uniformity
on compact families of marked domains, together with the stated
root covariance factors and the one-arc endpoint conventions. An isolated interior root has odd parity and contributes zero. Thus every surviving term joins that root to another root or to a labeled arc, exactly the class covered by the rooted theorem.
Summing the finite partition vector with the parity rule produces
the required signed response. A deterministic exterior wiring or
an average of exterior completions preserves these assertions by
contraction. Removing scalar, stress, and logarithmic regulators
uses~\eqref{eq:framework-telescope} on the same record.

For the Ward identities, begin at positive source regulators and use
the marked covariance just cited. In disk coordinates the reflected ellipse map of \cite[(8.6)--(8.9)]{PaperII} extends conformally across the outer circle and takes each labeled arc and each hole boundary to its counterpart. It therefore satisfies the map condition of \cite[Theorem~11.1]{PaperIII}. The proof of \cite[Lemma~12.1]{PaperIII} transports each partition and its smooth source test, removes the round hole, and takes the second angular coefficient. On separated source disks the same calculation applies to each density root. At a logarithmic slot it also gives the double pole of \cite[Theorem~6.1]{PaperIII}. Fixed nested stress
contours and the product bounds above permit any fixed derivative
order and any fixed finite number of separated sources. Thus the
boundary derivative poles remain outside the local source contours,
which is the finite-vector Ward statement used in
Lemma~\ref{lem:protected-ward-taylor}.

Finally, the four- and six-tip scalar null identities are
\cite[Propositions~8.2--8.3]{PaperII}, and their localization to
separated spectators is \cite[Theorem~9.1]{PaperII}. In the six-tip
identification, Lemma~7.10 and Proposition~7.11 of that paper show
that the killed angular diffusion exits through a simple collision
face almost surely and that its boundary values determine the
bounded response. For a logarithmic spectator, insert its full
positive-regulator expression, apply the scalar identity, and move
the derivatives onto the source test. The compensated Cauchy
estimate then passes the identity to the limit. The same bounded
completion and norm limits apply to the extracted fields as in
\cite[Sections~16--18]{PaperIII}. This establishes the identities
on the stated spectator classes while preserving the complete
outgoing record.
\end{proof}

\subsection{Strong derivatives at a fixed cut}
\label{subsec:strong-ward}
Moving the roots changes both the local field and every connection
that an exterior observer can detect. We control this change by
surrounding the roots with fixed stress contours, and then transfer
their Taylor estimates through an exploration that is independent of
the root positions. A multi-index $\alpha$ specifies the orders of
the real coordinate derivatives; complex derivatives are their
Wirtinger combinations.

\begin{lemma}[Ward--Taylor estimates for separated sources]
\label{lem:protected-ward-taylor}
Fix an integer $n\ge1$ and a compact set $K$ of ordered $n$-tuples
$\boldsymbol q=(q_1,\ldots,q_n)$ with distinct coordinates. At a
fixed center $z$ and scale $r$, let
\[
 V_{\boldsymbol q,r}=r^{(n-1)x}\prod_{j=1}^n\Phi(z+rq_j).
\]
Choose $R_K$ so that one source disk of radius $R_Kr$ contains
all these roots and a neighborhood of their allowed positions.

Then $\boldsymbol q\mapsto V_{\boldsymbol q,r}$ is strongly
$C^\infty$ on that neighborhood, and for every fixed multi-index $\alpha$,
\begin{equation}\label{eq:strong-raw-shape}
 \sup_{\boldsymbol q\in K}
 \|D_{\boldsymbol q}^{\alpha}V_{\boldsymbol q,r}\|_{R_Kr,*}
 \le C_{\alpha,K}r^{-x}.
\end{equation}
Its derivatives are the fixed stress-contour operations
selected by the Ward identities. The same conclusion holds for
finite separated density, scalar, and stress words, with the
product of their local bounds in place of $r^{-x}$ and one inverse
separation factor per derivative in the source positions. Fixed
additional stress contours and bounded exterior completions
preserve the conclusion. At each fixed order the estimates are
uniform over the normalized conformal germs of Section~\ref{sec:foundation}.
\end{lemma}

\begin{proof}
First take a small coordinate neighborhood in which each root stays
inside its own fixed disk of radius $c_Kr$. Surround each of these
disks by a fixed annulus, disjoint from the other root disks. A
finite number of nested stress contours can be placed in these
annuli at any fixed derivative order.

Apply the source-independent exploration from the preceding proof
outside a larger fixed source disk, common to every point in
this coordinate neighborhood. At mesh $a$ denote its transcript
by $\tau$, its law by $\Pi_a$, and its norm-one restoration map by
$C_a(\tau)$. Let $v^a_\tau(\boldsymbol q)$ be the local response
vector on the remaining finite boundary partitions and parities.
The exact identity is
\begin{equation}\label{eq:ward-vector-reconstruction}
 V^a_{\boldsymbol q,r}
 =\int v^a_\tau(\boldsymbol q)C_a(\tau)\,\Pi_a(d\tau).
\end{equation}
Both $\Pi_a$ and $C_a$ are independent of $\boldsymbol q$ in the
chosen neighborhood. The same identity holds with any fixed
regulated stress contours attached. In particular, composing any bounded test of the original outgoing
record with $C_a$ produces a bounded test of the finite partition
vector. We can therefore estimate the variation norm through this
identity.

For fixed finite boundary data, the joint partition theorem and the
Ward identities in Proposition~\ref{thm:predecessor-framework}
produce a smooth limiting vector $v_\tau$. A contour with test factor one around root $j$ selects
$\partial_{z+rq_j}$; its other derivative poles lie outside, and
its own double pole has zero residue. Any boundary-deformation term is holomorphic inside this local contour and also integrates to zero. Repeated disjoint nested
contours give every fixed mixed derivative. The raw density
product has local norm at most $C_Kr^{-x}$ after its displayed
normalization. Each stress costs $r^{-2}$, each contour has length
$O(r)$, and conversion from a derivative in $z+rq_j$ to one in $q_j$ contributes $r$. Consequently
\begin{equation}\label{eq:finite-vector-derivatives}
 \|D_{\boldsymbol q}^{\alpha}v_\tau(\boldsymbol q)\|_{\ell^1}
 \le C_{\alpha,K}r^{-x}.
\end{equation}
The $\ell^1$ norm is the sum of the absolute coordinates of this
finite row. Its bound is a raw source-row bound followed by a
norm-one completion; its constant is independent of the number
and separations of the boundary tips. Distributional derivatives
of every fixed order with these local bounds give the stated
smooth representative, and the contour formulas agree with it.

We explain why this finite-vector assertion implies the strong
statement, despite the changing microscopic record. A transcript
is called good if its tip count is at most $M$ and the Euclidean
distance between its distinct frozen tips is at least $\delta$.
If $R$ is the fixed exploration protection radius, the estimates
and marked compactness of \cite[Section~8.2,
equations~(8.3)--(8.5), and Theorem~8.4(ii)--(iii)]{PaperI} give
\begin{equation}\label{eq:ward-goodbad}
 \limsup_{a\downarrow0}\Pi_a(\text{bad})
 \le Ce^{-cM}+C\delta/R.
\end{equation}
The frozen tips in this exploration lie within $O(a)$ of the
fixed protecting circle and have access paths of diameter $O(a)$
from its inside. Consequently Euclidean separation on good
transcripts gives separation of their prime-end images, by
\cite[Lemmas~8.2--8.3]{PaperI}. Good domains have subsequential
marked Carath\'eodory limits with separated prime ends. On this compact family, Theorem~11.1 of \cite{PaperIII} gives
uniform convergence of the finite partition vectors, including the
root normalizations and any fixed positive regulator holes. The
scalar and stress Cauchy estimates then remove those regulators
uniformly. To see that the assertion also holds while the roots vary
over a compact neighborhood, take a sequence of domains and roots
violating uniformity. Marked compactness provides a convergent
subsequence to which the same theorem applies, contradicting the
assumed failure. Thus the estimates are uniform in both the
transcript and the allowed root positions.

For one real coordinate write
$\delta_hv(q)=(v(q+h)-v(q))/h$. The finite-vector Taylor formula
and \eqref{eq:finite-vector-derivatives} at order two imply
\[
 \|\delta_hv_\tau(q)-\delta_kv_\tau(q)\|_{\ell^1}
 \le C_Kr^{-x}(|h|+|k|).
\]
Hold the nonzero steps $h,k$ fixed. Apply
\eqref{eq:ward-vector-reconstruction}, pass to the mesh limit
and the permitted source-regulator limits on the good compact
family. On the bad event all private root disks are still unqueried. Conditional on the transcript the colors in these disjoint disks have product law, so the probability of the required point arms is at most the product of their one-arm probabilities. With the density normalization this gives the same $C_Kr^{-x}$ bound at each of $q,q+h,q+k$, uniformly in the frontier word. Integrate this bound over the bad event before taking the mesh upper limit, using the word-uniform tail in \cite[Theorem~8.4(ii)]{PaperI}. The contribution of the two difference quotients is at most
\[
 C_Kr^{-x}(|h|^{-1}+|k|^{-1})
       (Ce^{-cM}+C\delta/R).
\]
At these fixed steps let $M\to\infty$ and $\delta\downarrow0$.
Thus
\begin{equation}\label{eq:strong-difference-quotients}
 \|\delta_hV_{q,r}-\delta_kV_{q,r}\|_{R_Kr,*}
 \le C_Kr^{-x}(|h|+|k|).
\end{equation}
Completeness gives a strong derivative. The same good/bad
argument applied to the contour representation identifies that
derivative with the stress integral. Applying Taylor's
formula at higher orders and using mixed finite differences
proves the assertion at every fixed order, uniformly on smaller
coordinate neighborhoods. A finite cover of $K$ completes the
proof of \eqref{eq:strong-raw-shape}.

For separated scalar and stress words use their raw Cauchy
constructions in each slot and the same finite-vector Ward
hierarchy. The product bound and telescoping estimate
\eqref{eq:framework-telescope} justify the regulator limits in
the preceding argument. The prescribed germ families preserve
the root separations and the contour collars; Cauchy's estimates
for their holomorphic maps bound every fixed derivative on a
smaller disk. Finally, an additional bounded completion commutes
with the strong limits. These operations prove all the claimed
extensions.
\end{proof}

Throughout the remaining sections, we first take the mesh limit at
fixed positive geometry and positive source regulators. Subsequent
regulator and collision limits follow the uniform estimates stated
for the complete packets.

\section{Scalar fusion of three density insertions}
\label{sec:triple-packets}

A group of three nearby density marks first looks like one density
to an observer outside the group. After averaging its orientation, we
extract the next two possible contributions and control the error while the
shape of the group varies. The norm of Section~\ref{def:rows} makes
these estimates uniform over the exterior observation. As in that
definition, we compare rows at a common mesh and cut before taking
the mesh and collision limits. The critical coefficient constructed
here will vanish by Theorem~\ref{thm:critical-vanishing}, leaving
the scalar expansion stated in
Corollary~\ref{cor:triples-after-critical-cancellation}.

Put
\begin{equation}\label{eq:fusion-exponents}
x=\frac5{48},\quad y=\frac54,\quad k=y-2x=\frac{25}{24},\quad
s=y-x=\frac{55}{48},\quad p=\frac32,\quad
\eta_{\mathrm{tr}}=\frac{61}{40}.
\end{equation}
The two correction orders are $s$ and $p$, so their coefficient fields
have dimensions $x+s=y$ and $x+p=77/48$, respectively. We use
$\eta_{\mathrm{tr}}$ for the remainder exponent; its strict inequality
$\eta_{\mathrm{tr}}>p$ will allow us to extract both coefficients.

\begin{definition}[Triple shape and angular components]\label{def:triple-shape}
A triple shape is an ordered triple $\boldsymbol\zeta=(\zeta_1,\zeta_2,\zeta_3)$
of distinct complex numbers. A shape compact is a compact set of such triples.
For $z\in\mathbb C$, $\rho>0$ and $\phi\in[0,2\pi)$, set
\begin{align}
U_{\boldsymbol\zeta,\rho,\phi}(z)
 &=\rho^{2x}\prod_{j=1}^3\Phi(z+\rho e^{i\phi}\zeta_j),
 \label{eq:triple-source}\\
F_{\boldsymbol\zeta,m}(\rho;z)
 &=\frac1{2\pi}\int_0^{2\pi}e^{-im\phi}
             U_{\boldsymbol\zeta,\rho,\phi}(z)\,d\phi,
 \qquad m\in\mathbb Z.\label{eq:triple-modes}
\end{align}
The products use the separated insertions of Section~\ref{def:fields},
and we form the integral after propagating all its rows to the same
cut. The scalar component is $m=0$. We extract its first three
coefficients here; the other angular components enter the
remainder used in Section~\ref{sec:five-trees}. Shape derivatives use
the Wirtinger convention fixed in Section~\ref{sec:foundation}.
\end{definition}

We normalize a conformal germ on a protected source disk to fix the
origin with derivative one, and measure its distance from another
germ in $C^1$ on a fixed smaller disk. A slightly larger disk supplies uniform distortion bounds, as in
\cite[Sections~14.3--14.4]{PaperIII}. A one-arc completion fills the
unit disk with an open wired boundary arc and a closed complementary
arc, placing one additional parity mark on the open boundary class.
We call this a compensating odd mark.
Its endpoint values are the limits as the open arc shrinks to a
point or fills the boundary; Lemma~\ref{trproof:lem:endpoints}
identifies the resulting boundary conditions for the angular operator.

We shall compare the triple with the centered mixed source $M_r$
of \eqref{eq:Mdef}. Write $a_M$ for the coefficient of
$r^{3/2}\varphi_1$ in its one-arc expansion, where the profile
$\varphi_1$ is defined in Lemma~\ref{trproof:lem:onearc} below.
The mixed-fusion construction proves $a_M\ne0$
\cite[Lemma~13.4, Section~16.3 and Theorem~18.1]{PaperIII}.

The leading coefficient $\mathcal C(\boldsymbol\zeta)$ is normalized by
\begin{equation}\label{eq:triple-leading-detector}
\mathcal C(\boldsymbol\zeta)
 =\lim_{|w|\to\infty}|w|^{2x}
   \left\langle\prod_{j=1}^3\Phi(\zeta_j)\Phi(w)\right\rangle.
\end{equation}
Paper~II constructs this symmetric coefficient and its leading
complete-record projection \cite[Appendix~A, Proposition~A.1]{PaperII}.
We establish its smooth dependence on the separated shape coordinates
below, using the Ward estimates before passing to the
far-root limit.

\begin{theorem}[Strong scalar transfer and coherent recentering]\label{thm:scalar-triple-transfer}
For every shape compact $K$, the triple sources in
\eqref{eq:triple-source} admit local coefficient rows
$\mathcal A_{\boldsymbol\zeta}$ and scalar coefficients
$b(\boldsymbol\zeta)$ such that, at every protected outer cut of scale $d$,
\begin{align}
F_{\boldsymbol\zeta,0}(\rho)
 &=\mathcal C(\boldsymbol\zeta)\Phi
   +\rho^s\mathcal A_{\boldsymbol\zeta}
   +\rho^p b(\boldsymbol\zeta)\Psi
   +\mathcal R_{\boldsymbol\zeta,0}(\rho),\label{eq:AT0}\\
\|\mathcal R_{\boldsymbol\zeta,0}(\rho)\|_{d,*}
 &\le C_K d^{-x}(\rho/d)^{\eta_{\mathrm{tr}}}.
 \label{eq:AT2}
\end{align}
The estimates are uniform on $K$ and on the protected normalized
conformal germs used in substitution and changes of channel, including
the one-arc endpoint limits. They also hold after attaching any fixed
finite collection of separated stress contours. The coefficient maps
are strongly smooth in the six real shape coordinates.
For every fixed multi-index $\alpha$, the remainder satisfies
\begin{equation}\label{eq:AT-shape-derivatives}
\|D_{\boldsymbol\zeta}^{\alpha}
           \mathcal R_{\boldsymbol\zeta,0}(\rho)\|_{d,*}
 \le C_{\alpha,K}d^{-x}(\rho/d)^{\eta_{\mathrm{tr}}}.
\end{equation}
For a difference between two germs, the bound has their distance as
an additional factor.

The coefficient limits also commute with bounded changes of reference
center. For $\zeta_0\in\mathbb C$, replacing every shape coordinate
$\zeta_j$ by $\zeta_j+\zeta_0$ shifts the center by
$\rho e^{i\phi}\zeta_0$. We use this displacement before angular averaging. After expressing the coefficient rows at the common reference
point, coherent recentering gives
\begin{equation}\label{eq:scalar-shape-covariance}
\mathcal A_{\boldsymbol\zeta+\zeta_0}=\mathcal A_{\boldsymbol\zeta},
\qquad b(\boldsymbol\zeta+\zeta_0)=b(\boldsymbol\zeta).
\end{equation}
The estimates and these identifications are uniform for bounded $\zeta_0$ and
protected germs. Translations, dilations and rotations commute
with the coefficient limits. In particular, for $\alpha\ne0$,
\begin{equation}\label{eq:scalar-shape-scaling}
\mathcal A_{\alpha\boldsymbol\zeta}
 =|\alpha|^{s-2x}\mathcal A_{\boldsymbol\zeta},
\qquad
b(\alpha\boldsymbol\zeta)=|\alpha|^{p-2x}b(\boldsymbol\zeta).
\end{equation}
\end{theorem}

\subsection{One open boundary arc}
\label{trproof:sec:onearc}

With one open boundary arc, a surviving odd cluster has a single place
to attach. We can therefore study a scalar response depending on the
width of that arc before returning to the full observation circle.
We take shape derivatives on a slightly enlarged compact and choose
the containing disk and its collars for that compact. The same
exterior exploration and stress contours then serve every shape in
the differentiation argument.

For any fixed multi-index $\alpha$, the Ward--Taylor
estimate of Lemma~\ref{lem:protected-ward-taylor} yields
\begin{equation}\label{trproof:eq:raw}
 \sup_{\boldsymbol\zeta\in K,\phi}
 \|D_{\boldsymbol\zeta}^{\alpha}
             U_{\boldsymbol\zeta,r,\phi}\|_{R_Kr,*}
       \le C_{\alpha,K}r^{-x}.
\end{equation}
Here $R_K$ is a fixed radius containing all the root disks, and the
derivative acts in the completed row space. Since a finite-tip
completion has norm at most one, it preserves this bound. The
leading triple projection
\cite[Appendix~A, Proposition~A.1]{PaperII} gives
\begin{equation}\label{trproof:eq:leading}
 \|U_{\boldsymbol\zeta,r,\phi}
        -\mathcal C(\boldsymbol\zeta)\Phi\|_{d,*}
 \le C_{K,\gamma}d^{-x}(r/d)^\gamma,
 \qquad 0<\gamma<x.
\end{equation}
We include all rotations of $K$ in the compact used for this
estimate. The same Ward contours also control derivatives of the
finite far-root coefficients in \eqref{eq:triple-leading-detector}.
Indeed, a differentiated local row still has odd total parity, so
propagation to distance $R$ costs $O(R^{-x})$ by
\cite[Section~7.1, equations~(7.3)--(7.5)]{PaperIII}. The remote
root contributes a second factor $O(R^{-x})$, exactly compensating
the normalization $R^{2x}$. We thus have bounds on every derivative,
uniformly in $R$. Compactness on a smaller shape set supplies locally
uniform subsequential limits of those derivatives; integrating along
coordinate segments identifies each limit as the corresponding
derivative of $\mathcal C$. Uniqueness then proves smoothness and
convergence for the full family.

In the unit disk, wire the open boundary arc from $1$ to $e^{i\theta}$,
color its complementary arc closed, and place a compensating odd mark
on the wired arc. Define its
completed response by
\[
 S_{\boldsymbol\zeta}(r,\phi,\theta)
 =r^{2x}\left\langle
       \prod_{j=1}^3\Phi(re^{i\phi}\zeta_j)\right\rangle_\theta.
\]
The completion and its endpoint limits are those of
\cite[Sections~13.1--13.2]{PaperIII}. Let
$m_{\mathrm w}>0$ be the density one-point value at the center of the
fully wired unit disk, and put
\[
 h(\theta)=\sin(\theta/4)^{1/3},\qquad
 U=S_{\boldsymbol\zeta}-\mathcal C(\boldsymbol\zeta)m_{\mathrm w}h.
\]
Since the one-point response is $m_{\mathrm w}h$, the leading
projection \eqref{trproof:eq:leading} implies $U\to0$ uniformly
on the shape compact and the closed interval of boundary angles.

For $n\ge1$, define the differential operators on shape functions
\begin{equation}\label{trproof:eq:Wn}
 W_n=\sum_{j=1}^3
       \bigl(2\zeta_j^{n+1}\partial_{\zeta_j}
                    +x(n+1)\zeta_j^n\bigr),
 \qquad \overline W_n
 =\sum_{j=1}^3
       \bigl(2\bar\zeta_j^{n+1}\partial_{\bar\zeta_j}
                    +x(n+1)\bar\zeta_j^n\bigr).
\end{equation}
Write $D_r=r\partial_r$ and abbreviate $S_{\boldsymbol\zeta}$
by $S$ in the radial equations. The exact exploration equation is
\begin{equation}\label{trproof:eq:exact-pde}
 \left[D_r+3(\partial_\theta+\partial_\phi)^2
       +\cot(\theta/2)\partial_\theta+x\right]S
 =-\sum_{n\ge1}r^n
       (e^{in\phi}W_n+e^{-in\phi}\overline W_n)S.
\end{equation}
To verify this equation, use radial capacity time and a frame rotating
with the driving point. Up to a stopping time staying outside the
fixed source disk, the source coordinates have the form
$r_te^{i\phi_t}\zeta_j(t)$ with
\[
 r_t=e^tr,\qquad \phi_t=\phi-\sqrt6 B_t,\qquad
 d\zeta_j(t)=2\sum_{n\ge1}r_t^ne^{in\phi_t}
                         \zeta_j(t)^{n+1}\,dt,
\]
and
$d\theta_t=-\sqrt6\,dB_t+\cot(\theta_t/2)dt$.
The derivative of the radial Loewner vector field is
$1+2\sum_{n\ge1}(n+1)w^n$. Its three density Jacobians, together
with the normalization $r^{2x}$, give the constant term $x$ and
the multiplication terms in~\eqref{trproof:eq:Wn}. The stopped
spatial Markov identity and the covariance of the finite-tip
density responses, supplied by \cite[Theorem~11.1]{PaperIII},
therefore yield \eqref{trproof:eq:exact-pde}. The shape operators
keep track of the relative motion of all three roots under this
exploration. By \eqref{trproof:eq:raw}, the power series and every
fixed shape derivative converge absolutely when $r$ is sufficiently
small, uniformly on $K$.

For a $2\pi$-periodic function $f$ let
$f_m=(2\pi)^{-1}\int_0^{2\pi}e^{-im\phi}f\,d\phi$ and define
\[
 A_m=3(\partial_\theta+im)^2
           +\cot(\theta/2)\partial_\theta.
\]
Equation~\eqref{trproof:eq:exact-pde} is equivalently
\begin{equation}\label{trproof:eq:mode-pde}
 (D_r+A_m+x)S_m
   =-\sum_{n\ge1}r^n
       (W_nS_{m-n}+\overline W_nS_{m+n}).
\end{equation}
We first interpret these equations weakly on compact stopped
intervals of $\theta$. Strong shape and scaling derivatives bound
the radial derivative, while \eqref{trproof:eq:raw} bounds the
right side at fixed $r$. Interior regularity for the resulting
one-dimensional equation supplies the regular representative and
the variation-of-constants formula. To extend that formula to the
angular interval, we now determine its endpoint conditions
from the percolation experiment.

\begin{lemma}[Boundary conditions for triple responses]\label{trproof:lem:endpoints}
For each fixed positive $r$, the scalar mode of $U$ has the
killed-left, regular-right realization of $A_0$. Every nonzero
mode of the undeformed triple source has the killed realization
at both endpoints. These assertions remain valid after fixed shape
derivatives.
\end{lemma}

\begin{proof}
A nonzero odd response when $\theta\downarrow0$ requires an open arm
from the small wired arc to the source neighborhood. The
boundary one-arm estimate and the local row bound give
$C_{r,K,\epsilon}\theta^{1/3-\epsilon}$. At the other endpoint,
couple a closed gap of length $\delta=2\pi-\theta$ with the fully
wired boundary. A change visible from the source neighborhood forces
one open and two closed arms from the gap. This includes the case
in which a marked cluster loses its only attachment to the wire.
The boundary three-arm estimate gives
\[
 \sup_\phi |S(r,\phi,2\pi-\delta)-S(r,\phi,2\pi)|
       \le C_{r,K,\epsilon}\delta^{2-\epsilon}.
\]
These boundary-arm comparisons are proved in
\cite[Section~13.2, Lemma~13.1]{PaperIII}; their arm exponents are
\cite[Theorem~3]{SW}. The fully wired disk is invariant under a
common rotation of the three roots. Thus $S_m(r,2\pi)=0$ for
$m\ne0$. Shape derivatives are represented by the same fixed
stress contours. Since these contours lie inside the arm annulus,
the same comparisons apply after any fixed such derivative.

For the scalar endpoint, put $m(\theta)=\sin(\theta/2)^{2/3}$.
Then $A_0f=3m^{-1}(mf')'$. The equation and raw derivative bounds
make $A_0U_0$ bounded at fixed $r$. Integrating twice at the right
endpoint gives
$U_0(2\pi-\delta)-U_0(2\pi)=c\delta^{1/3}+O(\delta^2)$.
The three-arm bound forces $c=0$. This is the regular, or zero-flux,
endpoint condition. At the left the vanishing value selects the
killed branch. For $m\ne0$ the two indicial powers are again $0$
and $1/3$, and the vanishing endpoint values select the killed
branches. For a nonlinear deformation, the image of the rotating
triple can vary even in the fully wired disk. We estimate that
variation in the proof of Lemma~\ref{trproof:lem:onearc}.
\end{proof}

\subsection{Scalar asymptotics and shape derivatives}
\label{trproof:sec:scalar}

The first angular modes control how a conformal map changes a
circular average. Once those modes decay, their contribution to
the scalar equation is smaller than its first nonconstant
eigenmode. We use this separation of exponents to identify the
coefficient uniformly in the triple shape.

\begin{lemma}[One-arc expansion with shape derivatives]
\label{trproof:lem:onearc}
There is a smooth scalar function $a(\boldsymbol\zeta)$ such that,
for every integer $j\ge0$ and shape compact $K$,
\begin{equation}\label{trproof:eq:onearc-expansion}
 U_0(r,\theta)
   =a(\boldsymbol\zeta)r^{3/2}\varphi_1(\theta)
            +O_{C^j(K),\infty}(r^{17/10}),
 \qquad
 \varphi_1=h\bigl(\cos(\theta/2)+1/6\bigr).
\end{equation}
Here $O_{C^j(K),\infty}$ bounds all shape derivatives of order
at most $j$, uniformly for $\theta\in[0,2\pi]$, including its
endpoint values. The coefficient $a$ is unchanged by
a protected normalized conformal germ, and
the corresponding difference of remainders is bounded by
$C_{j,K}\delta r^{17/10}$ when the two germs have distance $\delta$.
\end{lemma}

\begin{proof}
For the killed realization at both ends,
\cite[Section~13.3, Lemma~13.2 and equations~(13.24)--(13.26)]{PaperIII} proves
\begin{equation}\label{trproof:eq:first-semigroup}
 \|e^{t(A_{\pm1}+x)}\|_{\infty\to\infty}
       \le C_\lambda e^{-\lambda t},
       \qquad 0<\lambda<43/48.
\end{equation}
The operator domain in that calculation is precisely the one
selected by Lemma~\ref{trproof:lem:endpoints}. Combining the raw
shape bounds with \eqref{trproof:eq:mode-pde}, we bound the
first-mode forcing by $Cr^{1-x}$ and apply Duhamel's formula on
the finite interval $[r,r_0]$, with $r_0$ fixed:
\[
 \|S_{\pm1}(r)\|_\infty
 \le C(r/r_0)^{7/10}\|S_{\pm1}(r_0)\|_\infty
       +C\int_r^{r_0}(r/v)^{7/10}v^{1-x}\,\frac{dv}{v}
 \le Cr^{7/10}.
\]
Because $A_m$ is independent of the shape, we can differentiate
this finite-interval identity using the raw bounds. At any fixed
derivative order, the coefficients produced by differentiating
$W_n$ are bounded on $K$ by
$C_j(n+1)^{j+1}B_K^{n+1}$. Their series with coefficients $r^n$
is $O_{j,K}(r)$. We therefore obtain
\begin{equation}\label{trproof:eq:first-derivatives}
 \|D_{\boldsymbol\zeta}^{\alpha}S_{\pm1}(r)\|_\infty
       \le C_{\alpha,K}r^{7/10}.
\end{equation}
The bounds hold uniformly along the radial interval, allowing the
same passage to $r\downarrow0$ at every fixed derivative order.

The scalar equation for $U_0$ is
\begin{equation}\label{trproof:eq:scalar-forcing}
 (D_r+A_0+x)U_0=\mathfrak F_0,
 \qquad
 \mathfrak F_0=-\sum_{n\ge1}r^n
       (W_nS_{-n}+\overline W_nS_n).
\end{equation}
The $n=1$ terms are $O_{C^j(K)}(r^{17/10})$ by
\eqref{trproof:eq:first-derivatives}. The terms $n\ge2$ are
$O_{C^j(K)}(r^{2-x})$ by the raw estimates, and
$2-x=91/48>17/10$. Thus
\begin{equation}\label{trproof:eq:forcing-bound}
 \|D_{\boldsymbol\zeta}^{\alpha}\mathfrak F_0(r)\|_\infty
      \le C_{\alpha,K}r^{17/10}.
\end{equation}
The shape derivatives of $\mathcal C$ enter the equations for
the nonzero modes; their direct contribution to the scalar
harmonic vanishes because it is multiplied by $e^{\pm in\phi}$.

To identify the scalar coefficient, set $t=\cos(\theta/2)$ and
\[
 d\pi_J(t)=\frac3{2\pi}(1-t)^{1/6}(1+t)^{-1/6}\,dt.
\]
Conjugating $A_0+x$ by $h$ gives the Jacobi generator
$\frac34[(1-t^2)\partial_t^2+(-1/3-2t)\partial_t]$.
For the endpoint conditions just established, its eigenvalues are
$0,-3/2,-9/2,\ldots$. Define bounded functionals on ordinary
bounded functions of $\theta$ by
\[
 \ell_0(f)=\int(f/h)\,d\pi_J,\qquad
 \ell_1(f)=\frac{108}{35}\int(t+1/6)(f/h)\,d\pi_J.
\]
These functionals are bounded because $d\pi_J/h$ is integrable,
and their spectral projections are $h\ell_0$ and
$\varphi_1\ell_1$. After removing both projections, the scalar
semigroup is bounded by $Ce^{-9u/2}$ at time $u\ge1$, in the
ordinary supremum norm including the endpoints
\cite[Section~13.5]{PaperIII}.

Since \eqref{trproof:eq:leading} makes the ground coefficient
tend to zero, integrating its equation from zero to $r$ yields
$\ell_0(U_0(r))=\int_0^r\ell_0(\mathfrak F_0(v))\,dv/v$.
The first coefficient is
\begin{equation}\label{trproof:eq:a-integral}
 a(\boldsymbol\zeta)
 =r_0^{-3/2}\ell_1(U_0(r_0))
      -\int_0^{r_0}v^{-5/2}\ell_1(\mathfrak F_0(v))\,dv.
\end{equation}
The integrand and each fixed shape derivative are $O(v^{-4/5})$,
so the integral converges and defines a smooth coefficient.
Integrating the ground equation, estimating the omitted tail of
\eqref{trproof:eq:a-integral}, and using the higher spectral gap
each produce an error $O(r^{17/10})$. Applying the same argument
to the differentiated equations proves
\eqref{trproof:eq:onearc-expansion} with all its shape bounds.

We next transport the source by a normalized germ
$f(w)=w+c_2w^2+O(w^3)$. Before subtracting its leading density
term, its completed value is
\[
 r^{2x}\prod_j|f'(re^{i\phi}\zeta_j)|^x
       \left\langle\prod_j\Phi(f(re^{i\phi}\zeta_j))
       \right\rangle_\theta,
\]
and the leading subtraction remains the same. Taylor expansion
on the fixed source disk expresses its first scalar variation as
\[
 \frac r2\bigl(c_2W_1S_{-1}
                    +\bar c_2\overline W_1S_1\bigr).
\]
The terms of degree at least three in $f$, and the second-order
Taylor remainder of its quadratic term, are bounded by
$Cr^{2-x}$. For a difference of two germs these bounds have the
additional factor $\delta$, by Cauchy's coefficient estimates on
the nested disks. Equation~\eqref{trproof:eq:first-derivatives}
therefore bounds the difference by $C_{j,K}\delta r^{17/10}$,
also after fixed shape derivatives. Since $17/10>3/2$, its
leading coefficient $a$ is independent of the germ. The same
Taylor calculation bounds the two first angular modes of the
deformed source by $Cr^{7/10}$, including the contribution of
the deformation at the fully wired endpoint.
\end{proof}

\subsection{From four boundary tips to the observation circle}
\label{trproof:sec:fullrow}

With two open boundary arcs, an exterior observation must distinguish
which arc carries the odd cluster and whether the arcs have joined.
Three scalar boundary experiments recover that information, after
which we can restore every connection saved by the exploration.
A four-tip reduction is a stopped exploration whose remaining source
component has four alternating boundary tips. Denote its two
geometric open banks by $A,B$.
Before any exterior identification of the banks, its odd-parity
row has three reduced states: $U_A$ has an odd cluster on $A$,
$U_B$ has an odd cluster on $B$, and $J$ has the two banks joined
and odd. For $\nu=aU_A+bU_B+cJ$, the completions attaching a
compensating odd mark to $A$, to $B$, or to their deterministic
wire have responses
\begin{equation}\label{trproof:eq:three-columns}
 F_A=a+c,\qquad F_B=b+c,\qquad F_J=a+b+c.
\end{equation}
Thus
\begin{equation}\label{trproof:eq:three-inverse}
 a=F_J-F_B,\quad b=F_J-F_A,\quad c=F_A+F_B-F_J,
 \qquad
 \|\nu\|_{\mathrm{var}}
       \le2|F_A|+2|F_B|+3|F_J|.
\end{equation}
The saved exterior record is restored by a completion of norm at
most one. Thus these three coordinates suffice on the reduced
component even when the original observation circle has many labeled boundary sites.

In balanced disk coordinates the tips have arguments
$0,Z_1,\pi,\pi+Z_2$, with $0<Z_1,Z_2<\pi$. Define
\[
 g(Z)=\left[\sin Z_1\sin Z_2
                  \cos\frac{Z_1-Z_2}{2}\right]^{1/3},
 \qquad w(Z)=1+g(Z)^{-1}.
\]
We use the joint angle and conformal-map process of
\cite[Sections~14.2--14.4]{PaperIII}. Its state is $(Z,F)$, where
$F$ maps the disk to the remaining percolation domain in coordinates
of unit conformal radius, with $F(0)=0$ and $F'(0)=1$; write $Q_t$
for its transition operator.
The source is mapped into the disk by the inverse germ $\psi=F^{-1}$.
If $G_t$ is the forward Loewner map, their updates are
\begin{equation}\label{trproof:eq:germ-updates}
 F_t=e^tF\circ G_t^{-1},\qquad
 \psi_t=G_t\circ\psi\circ(e^{-t}\id),
\end{equation}
with the common target-frame rotation understood. When two states
follow the same angular path, their domain germs contract on a
fixed smaller disk:
$d(F_t,\widetilde F_t)\le Ce^{-t}d(F,\widetilde F)$.
Distortion and the inverse derivative formula provide the
corresponding bounded-time estimates for $\psi$.

Let $\mathcal B$ be the space of measurable state functions for
which the following norm is finite, and use
$\|\cdot\|_{w,\infty}$ for its weighted supremum part:
\[
 \|H\|_{\mathcal B}
 =\sup_{Z,F}\frac{|H(Z,F)|}{w(Z)}
 +\sup_{Z,F\ne\widetilde F}
       \frac{|H(Z,F)-H(Z,\widetilde F)|}
            {w(Z)d(F,\widetilde F)},
 \qquad
 \|H\|_{w,\infty}=\sup|H|/w.
\]
The stationary projection $\Pi H$ is expectation under the
stationary joint angle--germ law. The probability-weighted
two-curve transform and relaxation theorem
\cite[Sections~14.2--14.4, Lemma~14.1]{PaperIII} give
\begin{equation}\label{trproof:eq:mixing}
 \|(Q_n-\Pi)H\|_{w,\infty}
       \le Ce^{-11n/15}\|H\|_{\mathcal B},\qquad n\ge1.
\end{equation}
Here the input norm controls both size and germ dependence, while
the output is measured in the weighted supremum norm. The weight
is integrable against the stationary angular density
\[
 \frac1{3\pi}(\sin Z_1\sin Z_2)^{1/3}
                         (\sin Z_1+\sin Z_2),
\]
because division of this density by $g$ remains integrable at
the corners.

To apply this process to the percolation source, let $p_\alpha$
denote the probability of either noncrossing pairing and
$G_\alpha$ its conditional Green function. The normalization of
\cite[Section~14.2, equation~(14.4)]{PaperIII} satisfies
$p_\alpha G_\alpha=g$. Summing the stopped conditional
identities of \cite[Lemma~5.4]{Zhan} therefore yields
\begin{equation}\label{trproof:eq:physical-transform}
 \mathbb E[\mathbf1_{\{t<\tau_4\}}H(Z_t,F_t)]
       =e^{-yt}g(Z)Q_t(H/g)(Z,F).
\end{equation}
Here $\tau_4$ is the first loss of the four-tip component, and
$H$ is the unconditioned response in the remaining domain,
evaluated with the same saved completion for both initial
pairings. To see the terminal normalization, the conditional change of measure
in \cite[equation~(14.5)]{PaperIII} contributes the factor
$1/G_\alpha(Z_t)$ for pattern $\alpha$. Since the source response
$H$ is common to both patterns, their terminal factors add to
\[
 \sum_\alpha\frac1{G_\alpha(Z_t)}
   =\frac{\sum_\alpha p_\alpha(Z_t)}{g(Z_t)}
   =\frac1{g(Z_t)}.
\]
Together with $p_\alpha(Z)G_\alpha(Z)=g(Z)$ at the initial state,
this proves \eqref{trproof:eq:physical-transform}, with the
normalization of \cite[equation~(14.6)]{PaperIII}.

We apply the exploration to the centered triple
$P_r=F_{\boldsymbol\zeta,0}(r)-\mathcal C(\boldsymbol\zeta)\Phi$.
For each completion $b\in\{A,B,J\}$, write $F_b(r;Z,F)$ for
its scalar response. Choose a small $r_0$ for which the source
remains protected during one unit of radial time, and set
$r_n=r_0e^{-n}$ and $H_n=F_b(r_n)/(r_n^sg)$. On a surviving
path, \eqref{trproof:eq:physical-transform} contributes $e^{-y}$,
while the dilation degree $x$ of $P_r$ contributes $e^x$.
Since $r_n=e r_{n+1}$ and $s=y-x$, the remaining normalization
is $e^{s+x-y}=1$. Thus the exact stopped identity is
\begin{equation}\label{trproof:eq:renewal}
 H_{n+1}=Q_1H_n+e_n.
\end{equation}
The exit term $e_n$ contains every path on which the four-tip
component is lost during that unit interval. On such a path the
remaining source has one open bank, or its odd parity makes the
response zero. In particular, a merger or a lost attachment is
evaluated by this same terminal rule.

We spell out the scaling of the first exit contribution. At exit
time $\tau_4\le1$, the collision radius in the remaining unit
disk is $e^{\tau_4}r_{n+1}$. Its one-arc term has size
$a(\boldsymbol\zeta)(e^{\tau_4}r_{n+1})^p\varphi_1$,
and transport of the source adds $e^{x\tau_4}$. Let
$\mathcal C_{b,\tau_4}\varphi_1$ denote this profile read through
the saved completion for experiment $b$, with value zero on a
killed exit. Dividing by $r_{n+1}^sg(Z)$ leaves
$r_{n+1}^{p-s}a(\boldsymbol\zeta)e^{(x+p)\tau_4}
\mathcal C_{b,\tau_4}\varphi_1/g(Z)$.
Consequently, with $q=p-s=17/48$, the fixed exit profile is
\[
 \mathfrak e_b(Z)
 =\frac{r_0^qe^{-q}}{g(Z)}
   \mathbb E_Z\!\left[
       e^{(x+p)\tau_4}\mathcal C_{b,\tau_4}\varphi_1;
       \tau_4\le1\right].
\]
The factor $r_0^qe^{-q}$ comes from
$r_{n+1}^q=r_0^qe^{-q}e^{-qn}$. The expectation uses the
unconditioned stopped exploration; its geometry and saved
completion depend on $Z$ and $b$, while the one-arc coefficient
is independent of the initial normalized germ. Thus
$\mathfrak e_b$ depends on $r_0$ and $b$, and is independent of
the shape and of $F$.

Put $\epsilon_*=1/40$. Applying the remainder and germ estimates
of Lemma~\ref{trproof:lem:onearc} to the same stopped identity,
we obtain
\begin{equation}\label{trproof:eq:exit}
 e_n=e^{-qn}a(\boldsymbol\zeta)\mathfrak e_b+\delta_n,
 \quad
 \|H_0\|_{\mathcal B}\le C_K,
 \quad
 \|\delta_n\|_{\mathcal B}
       \le C_Ke^{-(q+\epsilon_*)n}.
\end{equation}
Indeed, the stronger one-arc error $r^{17/10}$ implies the
bound at order $r^{61/40}$ used here. After division by
$r_{n+1}^sg$, its radial exponent is
$61/40-s=q+\epsilon_*$. The factor $1/g$ is absorbed by
$w$, and the germ-Lipschitz estimate controls the second part
of the $\mathcal B$ norm. Because the exploration and its
exit partition are fixed across the shape compact, the same
calculation applies to every fixed shape derivative.

Iterating \eqref{trproof:eq:renewal} and separating its stationary
part, we find
\begin{equation}\label{trproof:eq:renewal-asymptotic}
 H_n=K_{\boldsymbol\zeta,b}
       +e^{-qn}a(\boldsymbol\zeta)\mathfrak h_b
       +O_{w,\infty}(e^{-(q+\epsilon_*)n}),
\end{equation}
where the absolutely convergent expressions are
\begin{align*}
 K_{\boldsymbol\zeta,b}
   &=\Pi H_0+\sum_{j\ge0}\Pi e_j,\\
 \mathfrak h_b
   &=e^q\sum_{k\ge0}e^{qk}(Q_1^k-\Pi)\mathfrak e_b
                  -\frac{\Pi\mathfrak e_b}{1-e^{-q}}.
\end{align*}
To verify the expansion, subtract the stationary sum from the
iterated recurrence:
\[
 (Q_1^n-\Pi)H_0
 +\sum_{j=0}^{n-1}(Q_1^{n-1-j}-\Pi)e_j
 -\sum_{j=n}^\infty\Pi e_j.
\]
Substitution of \eqref{trproof:eq:exit} identifies the leading
convolution and its stationary tail with $\mathfrak h_b$.
For the remaining terms, \eqref{trproof:eq:mixing} and its
bounded time-zero estimate reduce the error to a convolution
of $e^{-11k/15}$ with $e^{-(q+\epsilon_*)j}$. Since
$11/15>q+\epsilon_*$, this convolution has the latter decay
rate. The same argument applies after each fixed shape
derivative. To cover all sufficiently small radii, let $r_0$
range over a compact multiplicative interval and compare two
choices by the stopped identity over the fractional radial
time between them. Its exit term tends to zero at the critical
normalization, while $Q_t$ preserves constants, so their
critical coefficients agree. The factor $r_0^q$ cancels when
the subleading term is restored to its $r^p$ normalization,
as in \cite[Section~15, following Proposition~15.2]{PaperIII}.

For the germ difference, we use common angular driving and
the contraction in \eqref{trproof:eq:germ-updates}. At positive
integer time $k$ this yields
$|Q_kH(Z,F)-Q_kH(Z,\widetilde F)|
 \le Ce^{-k}d(F,\widetilde F)\|H\|_{\mathcal B}$,
because the expectation of $w(Z_k)$ is bounded after a fixed
positive time. The leading exit profile is independent of $F$,
so only the initial term and the errors $\delta_j$ contribute
to the germ difference in \eqref{trproof:eq:renewal-asymptotic}.
Their convolution has decay $e^{-(q+\epsilon_*)n}$ because
$1>q+\epsilon_*$. The zero-lag term is controlled directly
by \eqref{trproof:eq:exit}, giving the bound
$C\delta e^{-(q+\epsilon_*)n}$ in the weighted supremum norm.

We bring an arbitrary four-tip geometry into these balanced
coordinates by growing the start in the shorter arc between
the two target labels. If its angular distances to the targets
are $a,b$ and $a+b=\Delta\le\pi$, the radial equation implies
\[
 \dot\Delta=\cot(a/2)+\cot(b/2)\ge2.
\]
Thus the targets become opposite, or the source leaves the
four-tip sector, within time $\pi/2$. This bounded startup
keeps the source uniformly protected. Combining the balanced
estimate on survival with the one-arc estimate on exit, and
then applying \eqref{trproof:eq:three-inverse}, proves the
reduced-row bounds. The saved completion restores the original
labels with norm at most one.

It remains to sum over the scales at which the original
exploration first reaches such a reduced component. Use the
protected exploration of Section~\ref{subsec:predecessor-proof},
whose queries are independent of the source inside its unexamined
disk. A late first reduction at scale $t$ requires six sampled
polychromatic arms in the preceding buffered annulus. Its
restricted kernel therefore has mass at most
$C(t/d)^{35/12-\xi}$, uniformly in the incoming record.
Multiplying this probability by the local error of order
$\eta_{\mathrm{tr}}$ bounds that scale's contribution by
\begin{equation}\label{trproof:eq:shell}
 C_Kr^{\eta_{\mathrm{tr}}}t^{-x-\eta_{\mathrm{tr}}}
                      (t/d)^{35/12-\xi}.
\end{equation}
This signed-row estimate is preserved by every bounded
completion, as in \cite[Section~16.2]{PaperIII}. Choosing
$0<\xi<103/80$, we can sum the dyadic scales because
$35/12-x-\eta_{\mathrm{tr}}=103/80$; their total is at most
$C_Kd^{-x}(r/d)^{\eta_{\mathrm{tr}}}$. If reduction has not
occurred by scale comparable with $r$, the raw bound
$C_Kr^{-x}$ and the same six-arm probability control the
unresolved part. The coefficient tails are summable too, with
margins $35/12-(x+s)=5/3$ and $35/12-(x+p)=21/16$.

For a shape derivative, we differentiate the local row while
keeping this exterior kernel fixed. For a germ difference, we
first subtract the two transported rows inside the source
region, where their raw difference is bounded by the additional
factor $\delta$. The same unresolved and dyadic estimates
therefore prove the claimed derivative and germ-Lipschitz
bounds in the complete-record norm.

We can now isolate the two coefficients on the original record.
Let $\mathcal A_{\boldsymbol\zeta,r}$ extract the order-$s$
term, and let $D_{\boldsymbol\zeta,r}$ extract the order-$p$
term, through the finite-scale formulas
\[
 \mathcal A_{\boldsymbol\zeta,r}
 =\frac{P_r-2^pP_{r/2}}{r^s(1-2^{p-s})},\qquad
 D_{\boldsymbol\zeta,r}
 =\frac{P_r-2^sP_{r/2}}{r^p(1-2^{s-p})}.
\]
Each numerator cancels the other displayed power. Comparing
two radii in one fixed multiplicative interval with the same
exploration, we apply \eqref{trproof:eq:shell} to the remaining
errors. Summing these comparisons over a dyadic chain makes
the two families Cauchy, at rates
$\eta_{\mathrm{tr}}-s=91/240$ and
$\eta_{\mathrm{tr}}-p=1/40$, respectively. This also holds
after every fixed shape derivative. Denote the limits by
$\mathcal A_{\boldsymbol\zeta}$ and $D_{\boldsymbol\zeta}$.
The exact identity
\[
 P_r=r^s\mathcal A_{\boldsymbol\zeta,r}
                       +r^pD_{\boldsymbol\zeta,r}.
\]
then converts the two Cauchy bounds into the expansion and
remainder of \eqref{eq:AT0}--\eqref{eq:AT2}.

To identify $D_{\boldsymbol\zeta}$, compare the exit forcing
in \eqref{trproof:eq:exit} with that of $M_r$. They differ
only by their coefficients $a(\boldsymbol\zeta)$ and $a_M$.
The resolvent, the three-column inverse, and the restoration of
the exterior record are linear and use the same kernels for
both sources. Since the mixed coefficient is $\Psi$ and
$a_M\ne0$ \cite[Section~16.3 and Theorem~18.1]{PaperIII},
we conclude that
\begin{equation}\label{trproof:eq:b-identification}
 D_{\boldsymbol\zeta}
       =b(\boldsymbol\zeta)\Psi,
 \qquad b(\boldsymbol\zeta)=a(\boldsymbol\zeta)/a_M.
\end{equation}
The stationary coefficients $K_{\boldsymbol\zeta,b}$ instead
form the order-$s$ row $\mathcal A_{\boldsymbol\zeta}$ through
the same exterior restoration.

\subsection{Changes of the reference center}
\label{trproof:sec:recenter}

Changing the point about which we rotate the triple changes its
scalar average through the first angular modes. Their decay
will show that this shift affects only the remainder. We first
prove their complete-record bound:
\begin{equation}\label{trproof:eq:full-first-modes}
 \|F_{\boldsymbol\zeta,1}(r)\|_{d,*}
 +\|F_{\boldsymbol\zeta,-1}(r)\|_{d,*}
       \le C_Kd^{-x}(r/d)^{7/10}.
\end{equation}
Lemma~\ref{trproof:lem:onearc} already proves this estimate
for one-arc responses, including normalized germs. In a four-tip
component, stop at its loss time $\tau_4$ or at
$T=\log(r_0/r)$. The transform
\eqref{trproof:eq:physical-transform} bounds survival by
$\Prob(\tau_4>t)\le Ce^{-yt}$ after a fixed positive time.
We take the angular projection inside the stopped expectation;
the change of target frame contributes a phase of modulus one,
so it preserves the one-arc bound. The exit contribution is
therefore at most
\[
 Cr^{7/10}\mathbb E[e^{(x+7/10)\tau_4};\tau_4\le T]
       \le Cr^{7/10},
\]
because $x+7/10=193/240<y$. On survival to $T$, the raw
source bound contributes $Cr^s$, of higher order. We can
therefore apply the bounded startup, three-column inverse,
and six-arm summation as above to obtain
\eqref{trproof:eq:full-first-modes} on the original record.

Let $\mathcal T=\sum_j\partial_{\zeta_j}$ and
$\overline{\mathcal T}=\sum_j\partial_{\bar\zeta_j}$.
The exact displaced-source identity is
\[
 U_{\boldsymbol\zeta+\zeta_0,r,\phi}(z)
       =U_{\boldsymbol\zeta,r,\phi}(z+re^{i\phi}\zeta_0).
\]
Strong differentiation at the common cut yields
\begin{equation}\label{trproof:eq:translation-identity}
 \mathcal T F_{\boldsymbol\zeta,0}
      =r\partial_zF_{\boldsymbol\zeta,-1},
 \qquad
 \overline{\mathcal T}F_{\boldsymbol\zeta,0}
      =r\partial_{\bar z}F_{\boldsymbol\zeta,1}.
\end{equation}
We represent the center derivative by a stress contour enclosing
the source. This bounded operator, of norm $C/d$, acts
on the angularly projected row in
\eqref{trproof:eq:full-first-modes}. Integrating
\eqref{trproof:eq:translation-identity} along
$\boldsymbol\zeta+t\zeta_0$, $0\le t\le1$, we obtain, uniformly
for $|\zeta_0|\le A$,
\begin{equation}\label{trproof:eq:recenter-bound}
 \|F_{\boldsymbol\zeta+\zeta_0,0}(r)
           -F_{\boldsymbol\zeta,0}(r)\|_{d,*}
       \le C_{K,A}|\zeta_0|d^{-x}(r/d)^{17/10}.
\end{equation}
The far-root formula makes $\mathcal C$ translation invariant,
so its contributions cancel when we subtract the two scalar
expansions. Dividing first by $r^s$ identifies their critical
coefficients, and then dividing by $r^p$ identifies their
subleading coefficients. Both limits follow from
$17/10>\eta_{\mathrm{tr}}>p>s$, proving
\eqref{eq:scalar-shape-covariance}.

Under a normalized outer germ $f$, the source displacement
also changes the density Jacobians. Put $h_\Phi=x/2$ and,
on the image disk, define the analytic vector field
$v_f(w)=f'(f^{-1}(w-z))$. The derivative identity is
\[
 \partial_u\bigl(|f'(u)|^x\Phi(z+f(u))\bigr)
 =|f'(u)|^x\left[
       f'(u)\partial_w\Phi(w)
       +h_\Phi\frac{f''(u)}{f'(u)}\Phi(w)\right]_{w=z+f(u)}.
\]
The Ward contour with vector field $v_f$ supplies both terms,
because $v_f'(z+f(u))=f''(u)/f'(u)$. Distortion on the common
source disk bounds its operator norm by $C/d$, just as for
ordinary translation. We may therefore repeat the preceding
integration for the transported source, including all its
Jacobian factors. The differentiated remainder estimates prove
the germ-Lipschitz version along the same shape path.

The dilation relation is
$F_{\alpha\boldsymbol\zeta,0}(r)
 =|\alpha|^{-2x}F_{\boldsymbol\zeta,0}(|\alpha|r)$.
Uniqueness of the coefficients at the two distinct powers proves
\eqref{eq:scalar-shape-scaling}. Translations and
rotations commute with the fixed-cut comparisons and hence with
their limits. Finally, attach the prescribed separated stress
insertions or contours to the compensated row.
Bounded gluing preserves its angular cancellation and all the
estimates, with constants depending on the fixed spectator
geometry. This proves Theorem~\ref{thm:scalar-triple-transfer}.

\begin{remark}[Angular components and pair collisions]\label{rem:AT-status}
The estimates above are uniform on compacts of noncolliding
shapes. Theorem~\ref{thm:uniform-pair-transfer} treats the
additional limit in which a pair of shape points approaches
collision. For the unaveraged source, the scalar expansion is
accompanied by its nonzero angular modes; we include those
components in the remainder of Section~\ref{sec:five-trees}.
\end{remark}

\begin{proposition}[Finite approximations of the scalar coefficients]
\label{prop:triple-filters}
Each coefficient row in \eqref{eq:AT0} is the strong limit of
a finite linear combination of the triple rows in~\eqref{eq:triple-source}. The
coefficients in these combinations depend only on the known
exponents $s,p$ and the chosen collision radius.
\end{proposition}

\begin{proof}
Suppress $\boldsymbol\zeta,z$ and write $G(\rho)=F_0(2\rho)-F_0(\rho)$.
Define
\begin{align}
\mathcal A^{(\rho)}
 &=\frac{2^pG(\rho)-G(2\rho)}
 {(2^s-1)(2^p-2^s)\rho^s},\label{eq:filter-A}\\
\mathcal P^{(\rho)}
 &=\frac{G(2\rho)-2^sG(\rho)}
 {(2^p-1)(2^p-2^s)\rho^p}.\label{eq:filter-P}
\end{align}
Since $0<s<p$, all the denominators are nonzero. Expanding
$G(\rho)$ by~\eqref{eq:AT0} shows that the numerator in
\eqref{eq:filter-A} cancels the $\rho^p$ term and the numerator in
\eqref{eq:filter-P} cancels the $\rho^s$ term. The constant term has
already canceled in $G$, so the common-record remainder estimate
implies
\begin{align}
\|\mathcal A^{(\rho)}-\mathcal A\|_{d,*}
 &\le C_Kd^{-y}(\rho/d)^{91/240},\label{eq:filter-A-error}\\
\|\mathcal P^{(\rho)}-b\Psi\|_{d,*}
 &\le C_Kd^{-77/48}(\rho/d)^{1/40}.\label{eq:filter-P-error}
\end{align}
For example,
$\rho^{-s}d^{-x}(\rho/d)^{\eta_{\mathrm{tr}}}
=d^{-x-s}(\rho/d)^{\eta_{\mathrm{tr}}-s}$, and $x+s=y$.
The second estimate follows from $\eta_{\mathrm{tr}}-p=1/40$.

The leading coefficient row also has a filter:
\begin{equation}\label{eq:filter-leading}
\mathcal C^{(\rho)}
 =\frac{F_0(4\rho)-(2^s+2^p)F_0(2\rho)
                  +2^{s+p}F_0(\rho)}{(2^s-1)(2^p-1)}.
\end{equation}
Both nonconstant displayed powers cancel, and
$\|\mathcal C^{(\rho)}-\mathcal C\Phi\|_{d,*}
\le C_Kd^{-x}(\rho/d)^{\eta_{\mathrm{tr}}}$.

We form each compensated sum after pushing all its
three-density rows to the common cut, where contributions to
the same outgoing record can cancel. The resulting approximants
are uniformly bounded by the displayed convergence estimates.
Each occurrence of a coefficient packet can consequently use
its own base radius, while the ratios $1:2:4$ within that packet
remain fixed by its definition.
\end{proof}

\section{Uniform fusion through a pair collision}
\label{sec:nested-scalar}

If a pair of density marks is much closer than the third mark, its
logarithmic subtraction can be large even though the compensated
remainder is small. We prove that this small remainder keeps its
inner-scale factor throughout the outer fusion. The exact displacement
of the third density will then let us combine the estimates uniformly
across all three pair-collision channels.

The pair prescription in Section~\ref{def:fields} gives the exact row
\begin{align}
Q_u(z)&=|u|^{-k}\left[
 \Phi(z-u/2)\Phi(z+u/2)-|u|^{-2x}\mathbf1\right],\label{eq:exact-Q}\\
R_u(z)&=Q_u(z)-\kappa\log(\ell/|u|)E^\circ(z)-L_\ell(z).
\label{eq:exact-R}
\end{align}
Since $L_{\ell'}=L_\ell-\kappa\log(\ell'/\ell)E^\circ$,
$R_u$ is independent of $\ell$. Choose an admissible positive
pair-convergence exponent $\eta$ and put
\begin{equation}\label{eq:q-epsilon}
q_\varepsilon=\varepsilon^\eta[1+\log(1/\varepsilon)],
\qquad 0<\varepsilon<\varepsilon_0<1.
\end{equation}
We fix $\eta=\tfrac14\min\{\delta_C,\delta_E,11/15\}$, or any smaller positive exponent, as allowed by \cite[Theorems~5.1 and~5.6]{PaperIII}.

For real $0<\varepsilon<\varepsilon_0$ define
\begin{align}
D_{\varepsilon,\rho}(z)
 &=\frac1{2\pi}\int_0^{2\pi}\rho^y
 R_{\varepsilon\rho e^{i\phi}}(z)
 \Phi(z+\rho e^{i\phi})\,d\phi,\label{eq:nested-D}\\
a(\varepsilon)
 &=\varepsilon^{-y}
   [\varepsilon^{2x}\mathcal C(-\varepsilon/2,\varepsilon/2,1)-1]
   -\kappa C_\circ\log(1/\varepsilon)-C_{LL},\label{eq:nested-a}\\
P_{\varepsilon,\rho}&=D_{\varepsilon,\rho}-a(\varepsilon)\Phi.
\label{eq:nested-P}
\end{align}
The logarithm in this expression is the finite coefficient left
after matching the pair reference length to $\rho$. The triple
boundary expansion of \cite[Proposition~8.2]{PaperIII} implies
$|a(\varepsilon)|\le Cq_\varepsilon$.

We recall the centered mixed packets, now fixing every normalization:
\begin{align}
M_\rho&=\frac1{2\pi}\int_0^{2\pi}\rho^yE^\circ(z)
               \Phi(z+\rho e^{i\phi})\,d\phi-C_\circ\Phi(z),\\
N_\rho&=\frac1{2\pi}\int_0^{2\pi}\rho^yL_\rho(z)
               \Phi(z+\rho e^{i\phi})\,d\phi-C_{LL}\Phi(z),\\
a_L&=\frac{C_{LL}}{C_\circ}-\frac{18\kappa}{5},\qquad
B_\rho=N_\rho-a_LM_\rho.\label{eq:MN-def}
\end{align}
With the logarithmic reference length matched to the separation,
\cite[Theorem~18.1]{PaperIII} proves
\begin{align}
M_\rho&=\rho^p\Psi+O_{d,*}\bigl(d^{-x}(\rho/d)^{\eta_{\mathrm{tr}}}\bigr),
\label{eq:M-input}\\
N_\rho&=\rho^s\Omega+a_L\rho^p\Psi
 +O_{d,*}\bigl(d^{-x}(\rho/d)^{\eta_{\mathrm{tr}}}\bigr).
\label{eq:N-input}
\end{align}
These are the complete-record expansions recalled in
\eqref{eq:OmegaPsi}; in particular, the second one fixes the
normalization of $\Omega$.

For a complex relative separation $0<|\tau|<\varepsilon_0$, define
$D_{\tau,\rho}$ by replacing $R_{\varepsilon\rho e^{i\phi}}$ in
\eqref{eq:nested-D} with $R_{\tau\rho e^{i\phi}}$, and put
\[
 a(\tau)=|\tau|^{-y}
  [|\tau|^{2x}\mathcal C(-\tau/2,\tau/2,1)-1]
  -\kappa C_\circ\log(1/|\tau|)-C_{LL},
 \qquad P_{\tau,\rho}=D_{\tau,\rho}-a(\tau)\Phi.
\]
We use the three four-tip completions, the Green factor $g$, the
operators $Q_t$, and the norms $\mathcal B$ and $\|\cdot\|_{w,\infty}$
defined in Section~\ref{trproof:sec:fullrow}, and write $Q=Q_1$.

\begin{theorem}[Uniform transfer of the compensated pair]
\label{thm:uniform-pair-transfer}
In unit conformal-radius coordinates, there is a sufficiently small
$\rho_0>0$, independent of $\tau$, such that the following estimates
hold for $0<\rho\le\rho_0$ and $0<|\tau|<\varepsilon_0$,
uniformly in the argument of $\tau$.
\begin{enumerate}
\item In a one-arc completion the scalar response of $P_{\tau,\rho}$ is
\[
 A_\tau\rho^p\varphi_1
       +O(q_{|\tau|}\rho^{\eta_{\mathrm{tr}}}),
 \qquad |A_\tau|+|a(\tau)|\le Cq_{|\tau|},
\]
where $\varphi_1$ is defined in
\eqref{trproof:eq:onearc-expansion}. The error satisfies the same
bound in the normalized-germ Lipschitz seminorm.

\item Let $a_M\ne0$ be the one-arc coefficient of $M_\rho$, as in
\eqref{trproof:eq:b-identification}, and put
$Y_{\tau,\rho}=P_{\tau,\rho}-(A_\tau/a_M)M_\rho$.
For any of its three four-tip responses $F_b$, $b\in\{A,B,J\}$,
choose a sufficiently small fixed $\rho_0$ and set
\[
 \rho_n=\rho_0e^{-n},\qquad
 H_n(Z,F)=\frac{F_b(\rho_n;Z,F)}{\rho_n^s g(Z)}.
\]
Here $F$ is the normalized inverse disk map used in
\eqref{trproof:eq:germ-updates}. The exact recurrence and its bounds
are
\begin{gather*}
 H_{n+1}=Q_1H_n+e_n,\\
 \|H_0\|_{\mathcal B}\le Cq_{|\tau|},\qquad
 \|e_n\|_{\mathcal B}
    \le Cq_{|\tau|}e^{-\delta_{\mathrm{tr}}n},
 \qquad \delta_{\mathrm{tr}}=\eta_{\mathrm{tr}}-s=91/240.
\end{gather*}
The corresponding fractional radial blocks obey the same estimates.

\item The three completion values reconstruct the reduced odd row
through \eqref{trproof:eq:three-inverse}. A six-arm bound controls the
part whose first reduction occurs at a smaller scale, uniformly in
the incoming complete record. Both operations preserve the factor
$q_{|\tau|}$.

\item The estimates hold under bounded coherent changes of reference
center, protected normalized conformal germs, and fixed separated
stress contours. Here a coherent change moves every part of the
source, including its density subtraction. The coefficients
constructed in Theorem~\ref{thm:nested-Gamma} obey the translation
laws of
Theorem~\ref{thm:scalar-triple-transfer}. For each finite $A$,
\begin{equation}\label{eq:strong-density-displacement}
 \sup_{|\zeta_0|\le A}
 \left\|\frac1{2\pi}\int_0^{2\pi}
   \Phi(z+\rho e^{i\phi}\zeta_0)\,d\phi-\Phi(z)\right\|_{d,*}
 \le C_A d^{-x}(\rho/d)^2.
\end{equation}
The cut is protected from the entire displaced source. The same
estimate holds for the coherently transported density, including its
conformal multiplier.
\end{enumerate}
\end{theorem}

\subsection{Derivatives and conformal transport of the pair}
\label{nestproof:uniform-pair}

We begin by differentiating the entire pair remainder on contours at
the outer scale. This preserves its small norm while the two inner
marks approach each other. The constants below are uniform in
$0<|\tau|<\varepsilon_0$ and its argument, and may depend on the
fixed derivative order, protecting collars, and outer germ class.
Our choice of pair exponent satisfies
\begin{equation}\label{nestproof:eta-margin}
0<\eta\le 11/60<2-y=3/4.
\end{equation}
Changing a cut by a fixed factor changes only these constants.

Recall the contour operation $\mathscr W_v$ from
Section~\ref{subsec:predecessor-proof}. If a fixed contour surrounds
the source $X$ at scale $d$, then
\eqref{eq:protected-contour-bound} reads
\begin{equation}\label{nestproof:contour-bound}
 \|\mathscr W_vX\|_{d,*}
    \le Cd^{-1}\sup_C|v|\,\|X\|_{cd,*}.
\end{equation}
We shall apply this bounded operation directly to $R_u$, so each
derivative preserves the factor $q_{|u|/d}$.

\begin{lemma}[Ward derivatives of the compensated remainder]
\label{nestproof:remainder-ward}
For fixed nonnegative integers $a,b,j,l$, and $|u|<cd$,
\begin{equation}\label{nestproof:remainder-derivatives}
 \left\|\partial_z^a\partial_{\bar z}^b
       (u\partial_u)^j(\bar u\partial_{\bar u})^lR_u(z)
 \right\|_{d,*}
 \le C_{a,b,j,l}d^{-y-a-b}q_{|u|/d}.
\end{equation}
The derivatives and the Ward identities defining them hold in the
complete-record norm.  In particular,
\begin{equation}\label{nestproof:exact-R-ward}
 \partial_zR_u=\mathscr W_1R_u,
 \qquad
 (u\partial_u+y/2)R_u=\mathscr W_{w-z}R_u.
\end{equation}
\end{lemma}

\begin{proof}
The starting estimate is the pair-regulator estimate of
\cite[Theorems~5.1 and~5.6]{PaperIII}:
\begin{equation}\label{nestproof:R-small}
 \|R_u\|_{d,*}\le Cd^{-y}q_{|u|/d}.
\end{equation}
This estimate is uniform in the pair angle, as also used in
\cite[Theorem~8.1 and Proposition~8.2]{PaperIII}, and applies to
the compensated row.

At positive separation, the density Ward identity and the product rule
give, in the coordinates centered at $z$,
\[
 \mathscr W_{w-z}Q_u=(u\partial_u+y/2)Q_u,
 \qquad \mathscr W_{w-z}E^\circ=(y/2)E^\circ.
\]
For example, the prefactor $|u|^{-k}$ contributes $-k/2$ to
$u\partial_u$, and the two density weights sum to $x$; since
$k/2+x=y/2$, the first equality includes the identity subtraction
exactly.  The logarithmic Ward identity is
\[
 \mathscr W_{w-z}L_\ell=(y/2)L_\ell-(\kappa/2)E^\circ.
\]
To obtain this identity in norm from the finite pair, set
$Z_u=Q_u-\kappa\log(\ell/|u|)E^\circ=L_\ell+R_u$.
The finite-separation Ward identity says
\[
 \mathscr W_{w-z}Z_u
   =u\partial_u Z_u+(y/2)Z_u-(\kappa/2)E^\circ.
\]
Average $u=\epsilon e^{t+i\theta}$ against
$\chi(t)\,dt\,d\theta/(2\pi)$, where $\chi$ is smooth, compactly
supported and has integral one.  Since
$u\partial_u=(\partial_t-i\partial_\theta)/2$, integration by parts
replaces its contribution by $-\frac12\int\chi'(t)Z_u$.
This tends to zero in norm by~\eqref{nestproof:R-small} and
$\int\chi'=0$.  Boundedness of the fixed contour allows the other
terms to pass to their norm limits, proving the asserted strong
logarithmic identity.  For center derivatives one uses a separate
bounded-contour argument: $\partial_z Z_u=\mathscr W_1Z_u$ at
positive separation, and
$\|\mathscr W_1(Z_u-Z_v)\|_{d,*}\le Cd^{-1}
\|Z_u-Z_v\|_{cd,*}\to0$.
Thus the derivatives are norm Cauchy on a common coordinate
neighborhood.  Integrating along center-coordinate line segments
identifies their limit with the strong derivative of $L_\ell$.
Nested contours give the higher, antiholomorphic and mixed
derivatives.  The Ward--Taylor lemma supplies these derivatives at
positive separation, and their contour bounds make them Cauchy as
the pair regulator vanishes.

Now
$u\partial_u\log(\ell/|u|)=-1/2$.  Substituting the three identities
in~\eqref{eq:exact-R} cancels both logarithmic anomalies and gives
\eqref{nestproof:exact-R-ward}.  Apply
\eqref{nestproof:contour-bound} to the entire $R_u$.  For repeated
derivatives, use a fixed finite sequence of nested contours and the
mixed Ward hierarchy, all at scale $d$.  Each center derivative costs
$d^{-1}$; each logarithmic separation derivative costs only a fixed
constant.  Formula~\eqref{nestproof:R-small} then proves
\eqref{nestproof:remainder-derivatives}.  Since the contours remain at scale $d$, their constants are
uniform as $|u|/d$ tends to zero.
\end{proof}

\begin{lemma}[Conformal transport of the compensated pair]
\label{nestproof:transported-pair}
In unit outer coordinates, let $f$ be a normalized univalent map on
a fixed protected disk, so that $f(0)=0$ and $f'(0)=1$.  Transport both
density insertions in $Q_u$ with their conformal multipliers and
transport the counterterms at $0$ with their field laws.  The
resulting remainder $R_u^f$ satisfies
\begin{align}
 \|R_u^f\|_*&\le Cq_{|u|},\label{nestproof:transport-small}\\
 \|R_u^f-R_u^g\|_*&\le C\delta q_{|u|},
 \qquad \delta=\|f-g\|_{C^1},\label{nestproof:transport-lip}
\end{align}
where the $C^1$ distance is taken on a slightly larger disk.
Every fixed coherent derivative of this transported source has the
same $q_{|u|}$ factor.  A coherent derivative acts on the transported packet,
including the conformal multipliers and the central subtractions.
\end{lemma}

\begin{proof}
Put
\[
 m=\frac{f(u/2)+f(-u/2)}2,
 \quad v=f(u/2)-f(-u/2),
 \quad J=|f'(u/2)f'(-u/2)|^x.
\]
Taylor's formula, with uniform Cauchy bounds on that disk,
gives
\[
 m=O(|u|^2),\qquad v=u(1+O(|u|^2)),\qquad J=1+O(|u|^2).
\]
Define $A=J|v/u|^k$ and
$B=|u|^{-y}[J|v/u|^{-2x}-1]$.  The finite pair identity is
\begin{equation}\label{nestproof:transport-Q-exact}
 Q_u^f=AQ_v(m)+B\one.
\end{equation}
Thus $A-1=O(|u|^2)$ and $B=O(|u|^{2-y})$.
Use the reference length $1$, allowed because $R_u$ is independent
of that length.  The normalized map leaves the central counterterms
unchanged.  Equation~\eqref{nestproof:transport-Q-exact} becomes
\begin{align}\label{nestproof:transport-R-exact}
R_u^f={}&AR_v(m)+[AL_1(m)-L_1(0)]\notag\\
 &+\kappa\log(1/|u|)[AE^\circ(m)-E^\circ(0)]\notag\\
 &-\kappa A\log|v/u|E^\circ(m)+B\one.
\end{align}
The first term is bounded by $Cq_{|u|}$ by
\eqref{nestproof:R-small}.  Strong center derivatives of the old
fields bound the remaining terms by
$C[|u|^2(1+|\log|u||)+|u|^{2-y}]$.
This is at most $Cq_{|u|}$ by~\eqref{nestproof:eta-margin}.

For two germs at distance $\delta$, the differences of $m,v,A,B$
are respectively bounded by
$C\delta|u|^2,C\delta|u|^3,C\delta|u|^2$ and
$C\delta|u|^{2-y}$.  Integrating the center and logarithmic
separation derivatives in~\eqref{nestproof:remainder-derivatives}
along their short paths gives~\eqref{nestproof:transport-lip}.
The same reasoning applies locally along a path of normalized germs;
a fixed finite cover of the prescribed germ class supplies the
uniform constant.

For higher coherent derivatives, an infinitesimal change of germ
acts by the Ward vector field $\dot f\circ f^{-1}$.
It has a double zero at $0$.  Consequently it introduces no central
translation, dilation or logarithmic anomaly.  Its action on
\eqref{nestproof:transport-R-exact} is the action on the transported remainder.  Repeated use of these fixed contours and
\eqref{nestproof:contour-bound} proves the asserted bounds.
Equivalently, one can differentiate the displayed identity,
using~\eqref{nestproof:remainder-derivatives} at each step.  In either form, the midpoint displacement remains part of the
finite identity and is controlled by the center derivative bound.
\end{proof}

\subsection{One-arc transfer with a degenerating inner pair}
\label{nestproof:onearc}

The one-arc calculation determines the first subleading coefficient
that appears when the outer exploration leaves a single open boundary
arc. To keep uniformity in the inner pair, we formulate the radial
equation for its entire conformal image. Write
\[
 X_{\tau,r,\phi}(z)=r^yR_{\tau r e^{i\phi}}(z)
                         \Phi(z+re^{i\phi}).
\]
Its angular average is $D_{\tau,r}$.  The source in this formula is
first glued on disjoint patches at scale $r$ and is then propagated
to a common cut.  Lemmas~\ref{nestproof:remainder-ward} and
\ref{nestproof:transported-pair} imply, for every fixed coherent
derivative $D_h^\alpha$,
\begin{equation}\label{nestproof:raw-coherent}
 \|D_h^\alpha X_{\tau,r,\phi}^{,h}\|_{Cr,*}
 \le C_\alpha q_{|\tau|}r^{-x}.
\end{equation}
Here $h$ is a normalized source embedding on a fixed template disk,
with $h(0)=0$ and $h'(0)=1$.  At fixed $(r,\phi,h)$ the three roots
are $z+re^{i\phi}h(-\tau/2)$, $z+re^{i\phi}h(\tau/2)$ and
$z+re^{i\phi}h(1)$.  The superscript means transport of the entire
packet by the local map
$z+re^{i\phi}w\mapsto z+re^{i\phi}h(w)$, including the factors
$|h'(\pm\tau/2)|^x$ and $|h'(1)|^x$ and the central counterterms.
We hold the template $h$ fixed while $\phi$ rotates. The midpoint
of the image pair and the image of its original center both remain
in the transported expression, as prescribed by
\eqref{nestproof:transport-R-exact}.

For a fixed template, denote the leading density coefficient by
$a(\tau,h)$, so that $a(\tau,\id)=a(\tau)$.
It is obtained by the same far-density projection as
\eqref{eq:nested-a}, applied to the transported packet.
The leading triple and mixed projection theorems identify this
limit at every fixed noncolliding template.  The odd-source
propagation bound of \cite[Section~7.1, equations~(7.3)--(7.5)]{PaperIII} and the remote
density bound make its normalized far-probe functional uniformly
bounded on the local rows in~\eqref{nestproof:raw-coherent}.
Consequently $|D_h^\alpha a(\tau,h)|\le C_\alpha q_{|\tau|}$
for every fixed coherent derivative.  To pass derivatives through
this projection one can use its uniformly bounded derivatives of
one higher order on a template compact, extract a convergent
subsequence, and identify the limit by the already established
pointwise projection.  Taylor's formula then identifies the limits of the derivatives
with those of the template-dependent coefficient $a(\tau,h)$.

\begin{lemma}[Uniform one-arc expansion]
\label{nestproof:onearc-lemma}
The centered packet $P_{\tau,r}$ has, in every one-arc
completion, scalar response
\begin{equation}\label{nestproof:onearc-expansion}
 A_\tau r^{3/2}\varphi_1+O(q_{|\tau|}r^{17/10}),
 \qquad |A_\tau|\le Cq_{|\tau|}.
\end{equation}
The scalar remainder is Lipschitz in the normalized outer germ with
the same bound, and $A_\tau$ is independent of that germ.  In
particular the weaker remainder exponent $61/40$ in
Theorem~\ref{thm:uniform-pair-transfer} holds.
\end{lemma}

\begin{proof}
The one-arc completion is the unit disk with open boundary arc from
$1$ to $e^{i\theta}$, closed complementary arc and a compensating
odd boundary mark; this is the completion of
\cite[Section~13.1]{PaperIII}.  Denote its unaveraged response to
$X_{\tau,r,\phi}^{,h}$ by $S(r,\phi,\theta,h)$.
The radial exploration can be performed on the full coherent
embedding.  In rotating disk coordinates it satisfies
\[
 dr_t=r_t\,dt,\qquad d\phi_t=-\sqrt6\,dB_t,
 \qquad d\theta_t=-\sqrt6\,dB_t+\cot(\theta_t/2)\,dt,
\]
and
\[
 dh_t(w)=2\sum_{n\ge1}r_t^ne^{in\phi_t}h_t(w)^{n+1}\,dt.
\]
The two occurrences of Brownian motion are the same.  The packet
has total dilation weight $x$; the running logarithmic reference
is already matched in the $R$ identity.  If $V_n$ denotes
coherent differentiation in direction $2w^{n+1}$, including all
conformal multipliers, the exact source equation is
\begin{equation}\label{nestproof:source-pde}
 [r\partial_r+3(\partial_\theta+\partial_\phi)^2
          +\cot(\theta/2)\partial_\theta+x]S
 =-\sum_{n\ge1}r^n(e^{in\phi}V_n+e^{-in\phi}\bar V_n)S.
\end{equation}
It is obtained at a stopped positive source separation from the
domain Markov identity, then by the finite-tip convergence in
Proposition~\ref{thm:predecessor-framework}.  The derivative bounds at the fixed cut
justify differentiation and the convergent power series.  Using the full embedding keeps the midpoint displacement in
\eqref{nestproof:transport-R-exact} inside this evolution.

For $S_m=\av_\phi e^{-im\phi}S$, the left-hand angular operator is
\[
 A_m=3(\partial_\theta+im)^2+\cot(\theta/2)\partial_\theta.
\]
Its endpoint realization is the one proved in the
general-triple transfer argument.  It can also be checked directly
at each fixed $\tau\ne0$: shrinking the wired arc forces a boundary
one-arm event, whereas a change caused by a shrinking closed gap
requires one open and two closed boundary arms.  The latter event
includes the loss of the only attachment to the wired arc.  Thus
the scalar mode has the killed left endpoint and regular right
endpoint; nonzero modes have killed endpoints for every fixed
template $h$.  At full wiring their values vanish by rigid rotation
of that entire template.  Coherent derivatives with respect to $h$
preserve this endpoint condition.  The constants in this preliminary endpoint verification
may depend on $\tau$; the operator realization does not.  Uniform
bounds below follow from~\eqref{nestproof:raw-coherent}.  For a nonlinear outer germ we subsequently estimate the complete
coherent image, including its first harmonic at full wiring.

We now use the fixed endpoint realization to obtain bounds that
are uniform in $\tau$.
The killed first-mode semigroup satisfies
\[
 \|e^{t(A_{\pm1}+x)}\|\le C_\lambda e^{-\lambda t},
 \qquad \lambda<43/48,
\]
as in the endpoint and semigroup calculation of
\cite[Sections~13.3--13.4]{PaperIII}.  The right side of
\eqref{nestproof:source-pde}, estimated by
\eqref{nestproof:raw-coherent}, is
$O(q_{|\tau|}r^{1-x})$.  Variation of constants on a finite
logarithmic radial interval, followed by its limit, gives
$S_{\pm1}=O(q_{|\tau|}r^{7/10})$.
The same calculation gives this estimate after every fixed coherent
derivative: $A_m$ is independent of $h$, and every differentiated
term on the right has the raw bound
\eqref{nestproof:raw-coherent}.  On the fixed template disk the
$n$th vector field has norm at most
$C_j(n+1)^{j+1}B^{n+1}$ after $j$ differentiations.  Choosing the
fixed initial radius with $r_0B<1$ makes the series of these bounds
$O(r)$ for each fixed $j$.

In the scalar equation, the $n=1$ terms therefore have size
$O(q_{|\tau|}r^{17/10})$.  The sum of the $n\ge2$ terms is
$O(q_{|\tau|}r^{2-x})$, with $2-x=91/48>17/10$.
The scalar Jacobi operator has, after the density ground state is
removed, first exponent $p=3/2$ and next exponent $9/2$;
its first profile is precisely $\varphi_1$ in the statement.
At a general fixed template the ground coefficient is
$a(\tau,h)$, which is subtracted before scalar spectral projection.
For the original template $h=\id$ it is $a(\tau)$, by the leading
density projection and~\eqref{eq:nested-a}.  Its angle-uniform bound
$|a(\tau)|\le Cq_{|\tau|}$ is
\cite[Proposition~8.2]{PaperIII}.  In that proposition, take pair separation $\epsilon=|\tau|$,
pair angle $\theta=\arg\tau$, and third-root coordinate $u=1$.  Its stated error is
uniform in both angles, and its formula is the complex
$a(\tau)$ used here.

Writing $\ell_1$ for the bounded scalar spectral projection onto
$\varphi_1$, the coefficient is explicitly
\[
 A_\tau=r_0^{-p}\ell_1U_0(r_0)
       -\int_0^{r_0}v^{-p-1}\ell_1\mathfrak F_0(v)\,dv.
\]
Here $U_0$ is the centered scalar response and $\mathfrak F_0$ is
its scalar forcing in~\eqref{nestproof:source-pde}.
The integrand is $O(q_{|\tau|}v^{-4/5})$, so the integral converges
with the same small factor.
The bounded scalar spectral projections and the next spectral gap
give~\eqref{nestproof:onearc-expansion}.

Finally write a normalized outer germ as
$f(w)=w+a_2w^2+O(w^3)$.  Its first scalar variation is
$r(a_2V_1S_{-1}+\bar a_2\bar V_1S_1)/2$.
The just-proved derivative estimate bounds this by
$Cq_{|\tau|}r^{17/10}$.  Higher terms and the quadratic Taylor
remainder are bounded by $Cq_{|\tau|}r^{2-x}$.
For two germs these estimates include their $C^1$ distance as a
factor.  They apply along protected locally univalent paths of
germs; a finite subdivision supplies the general comparison.
This proves the asserted Lipschitz remainder.  Since $17/10>p$,
the coefficient $A_\tau$ cannot depend on the normalized germ.
\end{proof}

\subsection{Four-tip propagation and changes of center}
\label{nestproof:propagation}

We carry the one-arc estimate through the four-tip exploration. The
same annular transition acts on every source shape, so it preserves
the small pair factor once that factor has been established for the
complete incoming row.

\begin{proof}[Proof of Theorem~\ref{thm:uniform-pair-transfer}]
Lemma~\ref{nestproof:onearc-lemma} proves the first clause and the
bound for $a(\tau)$.  The coefficient $a_M$ is the nonzero one-arc
coefficient of the already constructed $M$ packet: its identification
with the nonzero $\Psi$ source and its scalar critical cancellation
are \cite[Propositions~16.1 and~17.2, Theorem~18.1]{PaperIII}.
Put $\beta_\tau=A_\tau/a_M$.  Then $|\beta_\tau|\le Cq_{|\tau|}$,
and the one-arc response of
$Y_{\tau,r}=P_{\tau,r}-\beta_\tau M_r$ is
$O(q_{|\tau|}r^{61/40})$, in value and in the normalized-germ
Lipschitz seminorm.  We use $61/40$ here because it is the
available remainder exponent for $M$.

The four-tip construction is the unconditioned construction
of \cite[Sections~14--16]{PaperIII}.  Its state consists of the two
balanced angles and the normalized inverse disk map $F$ from the
disk to the source component.  If $G_t$ is the forward
Loewner map in the initial disk, the updates are
\[
 F_t=e^tF\circ G_t^{-1},\qquad
 F_t^{-1}=G_t\circ F^{-1}\circ(e^{-t}\id).
\]
Thus the coherent source embedding is the inverse of the domain
germ, and both evolve with the same exploration state.

For either noncrossing link pattern $\alpha$, let $p_\alpha$ be its
probability and $G_\alpha$ its conditional two-curve Green
function.  The probability-weighted identity is
$p_\alpha G_\alpha=g$ with the $g$ in the theorem; see
\cite[Section~14.2]{PaperIII} and \cite[Lemma~5.4]{Zhan}.
For one and the same unconditioned remaining response $H$, summing
the two link patterns gives
\[
 \E[\one_{\{t<\tau_4\}}H(Z_t,F_t)]
       =e^{-yt}g(Z)Q_t(H/g)(Z,F).
\]
The future response $H$ includes the probabilities of
its completion labels and bank identifications.

On survival through a unit block, the packet dilation contributes
$e^x$ and the Green transform contributes $e^{-y}$.
Since $s+x-y=0$, division by $r^sg$ gives exactly $QH_n$.
All other paths contribute $e_n$.  At their first four-tip exit the
remaining response is a one-bank response, or is zero by
parity.  In particular, the exit term includes both a merger and the loss
of a propagating odd cluster, weighted by their probabilities.  The unit-block exit contribution
is therefore bounded by
\[
 Cq_{|\tau|}r_n^{61/40-s}(1+g^{-1}).
\]
Its germ difference has the same estimate: the exploration law
does not depend on the initial domain germ, and a bounded radial
block changes germ distance by only a fixed factor.  The raw
coherent bound at the fixed initial radius gives
$\|H_0\|_{\mathcal B}\le Cq_{|\tau|}$.  Thus
\[
 H_{n+1}=QH_n+e_n,
 \qquad
 \|e_n\|_{\mathcal B}\le Cq_{|\tau|}e^{-(91/240)n}.
\]
The stationary law, integrability of $w=1+g^{-1}$ and the
$11/15$ mixing bound are properties of this same $Q$, proved in
\cite[Section~14.3 and Lemma~14.1]{PaperIII}; they are independent
of the packet and of $\tau$.  Fractional blocks use the same
identity.  This proves the recurrence and error estimate in the second clause.

To reconstruct the complete row, we keep the small factor in
each restricted annular kernel.  After
a genuine four-tip reduction, the three boundary completions give
the row
\[
 (F_J-F_B)U_A+(F_J-F_A)U_B+(F_A+F_B-F_J)J,
\]
whose variation is at most $2|F_A|+2|F_B|+3|F_J|$.
An arbitrary initial quad is balanced by the unconditioned startup
of \cite[Section~16.1]{PaperIII}; its duration is at most $\pi/2$, and the restoration of the
original exterior labels is a norm-one map. Both operations
therefore preserve the same uniform estimate.

For the higher-tip part, work at a fixed mesh, cut and protection
scale before taking any limit.  Let $K_E$ be the source-independent
annular kernel restricted to the event that no reduction has yet
occurred.  The protected exploration of Proposition~\ref{thm:predecessor-framework}
and the six-arm argument of \cite[Section~16.2]{PaperIII} give,
between buffered cuts of scales $t$ and $d$,
\[
 \sup_\omega K_E\one(\omega)
       \le C_\xi(t/d)^{35/12-\xi}.
\]
These six alternating arms run through the fresh annulus, so the
probability bound is uniform over the incoming boundary labels.  Apply this kernel to the already compensated local row
$\nu$: for every signed row,
\[
 \|\nu K_E\|_{\mathrm{var}}
 \le\sup_\omega K_E\one(\omega)\|\nu\|_{\mathrm{var}}.
\]
Consequently the $q_{|\tau|}$ in
\eqref{nestproof:raw-coherent} remains a common factor.  A first
reduction at scale $t$ contributes to the scalar remainder at most
\[
 Cq_{|\tau|}r^{61/40}t^{-(x+61/40)}
                         (t/d)^{35/12-\xi}.
\]
Its dyadic sum converges since
$35/12-x-61/40=103/80>0$.  The unresolved term at scale comparable
with $r$ is bounded by
$Cq_{|\tau|}r^{-x}(r/d)^{35/12-\xi}$ and is smaller.
Because the kernel estimate applies to the signed row, its
sum proves the third clause in the original complete-record norm.

It remains to verify coherent recentering.  We first need the two
first angular modes of the normalized source in the full
record norm.  On a one-arc exit they are
$O(q_{|\tau|}r^{7/10})$ by the argument above.  Stop a four-tip
exploration when it exits or when the local radius reaches the
fixed initial radius $r_0$.  Four-tip survival has decay exponent
$y$, while the exit integrand has weight $e^{(x+7/10)t}$.
The relevant exponential moment is finite because
\[
 y-x-7/10=107/240>0.
\]
The surviving terminal term is $O(q_{|\tau|}r^s)$ and is smaller.
The same three-column inverse and six-arm shell sum therefore give
\begin{equation}\label{nestproof:first-modes}
 \|\av_\phi e^{\mp i\phi}X_{\tau,r,\phi}\|_{d,*}
 \le Cq_{|\tau|}d^{-x}(r/d)^{7/10}.
\end{equation}
The leading density subtraction is scalar and does not affect this
bound.  For a bounded coherently translated template, the raw
center Ward bound changes its first modes by at most
$Cq_{|\tau|}d^{-x}(r/d)^{1-x}$; since $1-x>7/10$, the same bound
holds along the entire translation path.

Translate every point and counterterm of the source by
$re^{i\phi}\zeta_0$.  Differentiating this path before angular averaging
selects the first modes and then an outer center derivative.
That derivative is represented by a fixed contour at scale $d$,
so it costs $C/d$, by Lemma~\ref{lem:protected-ward-taylor}.
Integrating the path and using~\eqref{nestproof:first-modes} yields
\begin{equation}\label{nestproof:recenter}
 \|P_{\tau,r}^{\,\zeta_0}-P_{\tau,r}^{\,0}\|_{d,*}
 \le C_A|\zeta_0|q_{|\tau|}d^{-x}(r/d)^{17/10},
 \qquad |\zeta_0|\le A.
\end{equation}
Here the superscript denotes coherent translation of the entire
centered packet, including its displaced density subtraction.
Since $17/10>61/40>p>s$, uniqueness of the extracted coefficients
gives their stated translation laws.

For the separate density displacement, the strong Ward--Taylor
lemma supplies two center derivatives with bound $Cd^{-x-2}$.
Taylor expansion with integral remainder gives
\[
 \Phi(z+re^{i\phi}\zeta_0)=\Phi(z)
   +re^{i\phi}\zeta_0\,\partial_z\Phi(z)
   +re^{-i\phi}\overline{\zeta_0}\,\partial_{\bar z}\Phi(z)
   +O_{d,*}(d^{-x}(r/d)^2).
\]
The linear terms average to zero.  This proves
\eqref{eq:strong-density-displacement} in the required norm.

The same calculation under an outer map uses the density
multiplier $|f'|^x$.  For the logarithmic term we use
\[
 f^*L_\ell(z)=|\lambda|^y
    [L_\ell(f(z))-\kappa\log|\lambda|E^\circ(f(z))],
 \qquad \lambda=f'(z).
\]
For an affine map this gives exactly
$f^*R_u(z)=|\lambda|^yR_{\lambda u}(f(z))$.
For a general germ, we normalize it at the moving pair reference
center and apply Lemma~\ref{nestproof:transported-pair}. The estimate
controls the midpoint displacement, the change of local scale, and
the density Jacobian while preserving the factor $q_{|\tau|}$.
Germ differences
carry the same distance factor in the raw row and in each restricted
kernel estimate; the normalized inverse-germ contraction is
$Ce^{-t}$.  Since $91/240<1$, convolution with the exit errors
preserves their Lipschitz remainder bound.

Finally, any fixed separated stress word is attached by bounded
gluing after the angular cancellation.  Its regulator limits are
independent by Proposition~\ref{thm:predecessor-framework}; this does not change
the $q_{|\tau|}$ factor or the powers of $r/d$.  All four clauses,
including arbitrary relative angles and coherent transport, are
proved.
\end{proof}

\begin{theorem}[Exact finite-shape critical subtraction]\label{thm:nested-Gamma}
There are a local field
$\Gamma_\varepsilon$ and a scalar $\beta_\varepsilon$ such that
\begin{equation}\label{eq:Gamma-expansion}
P_{\varepsilon,\rho}
 =\rho^s\Gamma_\varepsilon
    +\beta_\varepsilon\rho^p\Psi
    +\mathcal E_{\varepsilon,\rho},
\end{equation}
where
\begin{align}
\|\Gamma_\varepsilon\|_{d,*}&\le Cq_\varepsilon d^{-y},&
|\beta_\varepsilon|&\le Cq_\varepsilon,\label{eq:Gamma-bounds}\\
\|\mathcal E_{\varepsilon,\rho}\|_{d,*}
 &\le Cq_\varepsilon d^{-x}(\rho/d)^{\eta_{\mathrm{tr}}}.
\label{eq:Gamma-error}
\end{align}
In particular
$\|P_{\varepsilon,\rho}\|_{d,*}
\le Cq_\varepsilon d^{-x}(\rho/d)^s$.
The same statements hold for complex $\tau$ with
$0<|\tau|<\varepsilon_0$, replacing $\varepsilon$ and
$q_\varepsilon$ by $\tau$ and $q_{|\tau|}$, uniformly in its
argument.
\end{theorem}

\begin{proof}
Let $\beta_\varepsilon=A_\varepsilon/a_M$ and
$Y_{\varepsilon,\rho}=P_{\varepsilon,\rho}-\beta_\varepsilon M_\rho$.
Its one-arc term of order $\rho^p$ vanishes. For any one of the three
completions, define
\[
K_\varepsilon=\Pi H_0+\sum_{j=0}^\infty\Pi e_j.
\]
The series converges absolutely and has size $O(q_\varepsilon)$.
Iteration of the recurrence gives
\begin{align*}
H_n-K_\varepsilon
 ={}&(Q^n-\Pi)H_0
 +\sum_{j=0}^{n-1}(Q^{n-1-j}-\Pi)e_j
 -\sum_{j=n}^\infty\Pi e_j.
\end{align*}
Because $11/15>\delta_{\mathrm{tr}}$, the convolution is bounded by
$Cq_\varepsilon e^{-\delta_{\mathrm{tr}}n}$. Restoring the factor $\rho^s$
gives an error of order $q_\varepsilon\rho^{s+\delta_{\mathrm{tr}}}$, and
$s+\delta_{\mathrm{tr}}=\eta_{\mathrm{tr}}$.

We reconstruct the row in the three states $U_A,U_B,J$ of
Section~\ref{trproof:sec:fullrow}. If their boundary completion values are $F_A,F_B,F_J$, the row is
\[
(F_J-F_B)U_A+(F_J-F_A)U_B+(F_A+F_B-F_J)J.
\]
Its variation norm is at most $2|F_A|+2|F_B|+3|F_J|$. Thus the three
response estimates give the reduced-row estimate. A first reduction at
scale $u$ costs, for any $0<\xi<103/80$,
\[
Cq_\varepsilon\rho^{\eta_{\mathrm{tr}}}
u^{-(x+\eta_{\mathrm{tr}})}(u/d)^{35/12-\xi}.
\]
The dyadic sum converges since
$35/12-x-\eta_{\mathrm{tr}}=103/80>0$.
Here $u$ is the reduction scale. We restore the exterior
identifications by their norm-one completion map. The common-cut Cauchy comparison and
the fractional-block identity give a single coefficient
$\Gamma_\varepsilon$ independent of the radial sequence. Adding back
$\beta_\varepsilon M_\rho$ and using~\eqref{eq:M-input} proves the claim.
\end{proof}

\begin{proposition}[Nested compatibility at both extracted scales]
\label{prop:nested-compatibility}
Define the compensated finite-pair packet
\begin{align}
\mathcal U_{\varepsilon,\rho}
 ={}&\frac1{2\pi}\int_0^{2\pi}\rho^y
 [Q_{\varepsilon\rho e^{i\phi}}(z)
       -\kappa\log(1/\varepsilon)E^\circ(z)]
 \Phi(z+\rho e^{i\phi})\,d\phi\notag\\
 &-[C_{LL}+a(\varepsilon)]\Phi(z),
 \qquad \Omega_\varepsilon=\Omega+\Gamma_\varepsilon.
 \label{eq:compensated-U}
\end{align}
With the coefficients constructed in Theorem~\ref{thm:nested-Gamma},
\begin{align}
\|\Omega_\varepsilon-\Omega\|_{d,*}
 &\le Cq_\varepsilon d^{-y},\label{eq:Omega-shape}\\
\left\|\rho^{-p}
 [\mathcal U_{\varepsilon,\rho}-\rho^s\Omega_\varepsilon]
      -a_L\Psi\right\|_{d,*}
 &\le Cd^{-77/48}
       [q_\varepsilon+(\rho/d)^{1/40}].\label{eq:nested-Psi}
\end{align}
Both small parameters in~\eqref{eq:nested-Psi} may tend to zero at
arbitrary relative rates after the mesh limit.
\end{proposition}

\begin{proof}
The definitions give the identity
$\mathcal U_{\varepsilon,\rho}=N_\rho+P_{\varepsilon,\rho}$.
Insert~\eqref{eq:N-input} and~\eqref{eq:Gamma-expansion}, subtract the
coefficient $\rho^s(\Omega+\Gamma_\varepsilon)$, and divide by
$\rho^p$. The remaining coefficient error is
$\beta_\varepsilon\Psi$, bounded by $Cq_\varepsilon d^{-77/48}$.
The remainder exponent is $\eta_{\mathrm{tr}}-p=1/40$.
Subtracting $\rho^s\Omega_\varepsilon$ at its finite shape
is what permits the independent limits: the estimate then contains
only $q_\varepsilon$ and the positive outer power $\rho^{1/40}$.
\end{proof}

A two-radius difference cancels the subleading term and extracts
the critical coefficient directly:
\begin{equation}\label{eq:Gamma-two-scale}
\Gamma_\varepsilon^{[\rho]}
 =\frac{P_{\varepsilon,\rho}-2^pP_{\varepsilon,\rho/2}}
        {\rho^s(1-2^{p-s})},
\qquad
\|\Gamma_\varepsilon^{[\rho]}-\Gamma_\varepsilon\|_{d,*}
 \le Cq_\varepsilon d^{-y}(\rho/d)^{91/240}.
\end{equation}
This follows by canceling the $\Psi$ term in
\eqref{eq:Gamma-expansion}; it is another compensated packet.

\subsection{The exact triple identity and changes of channel}
\label{subsec:triple-channels}

For $\boldsymbol\zeta_\varepsilon=(-\varepsilon/2,\varepsilon/2,1)$,
let $\overline\Phi_\rho=(2\pi)^{-1}\int\Phi(z+\rho e^{i\phi})\,d\phi$.
Expanding $Q$ and $R$ gives, before taking any collision limit,
\begin{equation}\label{eq:nested-exact-35}
\begin{split}
F_{\boldsymbol\zeta_\varepsilon,0}(\rho)
 -\mathcal C(\boldsymbol\zeta_\varepsilon)\Phi
 ={}&\varepsilon^k
 [P_{\varepsilon,\rho}+N_\rho
       +\kappa\log(1/\varepsilon)M_\rho]\\
 &+\varepsilon^{-2x}(\overline\Phi_\rho-\Phi).
\end{split}
\end{equation}
We keep the last summand in its exact form when both scales tend to zero.
At a fixed positive $\varepsilon$, the complete-record displacement
estimate~\eqref{eq:strong-density-displacement} makes it $O_{d,*}(\rho^2)$.
It therefore contributes to neither the $\rho^s$ nor the $\rho^p$
coefficient. By the two scalar transfer theorems, uniqueness of
these strong coefficient limits gives
\begin{align}
\mathcal A_{\boldsymbol\zeta_\varepsilon}
 &=\varepsilon^k(\Omega+\Gamma_\varepsilon),\label{eq:triple-A-boundary}\\
b(\boldsymbol\zeta_\varepsilon)
 &=\varepsilon^k[\kappa\log(1/\varepsilon)+a_L+\beta_\varepsilon].
 \label{eq:triple-b-boundary}
\end{align}
Since both coefficients are extracted from the same identity,
their powers and logarithms have the normalization of the finite pair.

For a general triple and a chosen pair $(ij)$ with remaining index $l$,
put
\[
u=\zeta_j-\zeta_i,\qquad
m=(\zeta_i+\zeta_j)/2,\qquad v=\zeta_l-m.
\]
When $v\ne0$, set $\tau=u/v$. For $0<|\tau|<\varepsilon_0$,
$\Gamma_\tau,\beta_\tau$ are supplied by
Theorem~\ref{thm:uniform-pair-transfer} and Theorem~\ref{thm:nested-Gamma},
with their stated uniformity in $\arg\tau$. At any other nondegenerate
shape $\boldsymbol\zeta_\tau=(-\tau/2,\tau/2,1)$, define them from the
scalar coefficients by
\[
\Gamma_\tau=|\tau|^{-k}\mathcal A_{\boldsymbol\zeta_\tau}-\Omega,
\qquad
\beta_\tau=|\tau|^{-k}b(\boldsymbol\zeta_\tau)
            -\kappa\log(1/|\tau|)-a_L.
\]
The identity above and uniqueness of the two extracted powers
show that these definitions agree on the small-$|\tau|$ domain.
The coherent recentering, dilation, and rotation laws of
Theorems~\ref{thm:scalar-triple-transfer} and~\ref{thm:uniform-pair-transfer} yield
\begin{align}
\mathcal A_{\boldsymbol\zeta}
 &=|u|^k|v|^{-x}(\Omega+\Gamma_\tau),\label{eq:A-channel}\\
b(\boldsymbol\zeta)
 &=|u|^k|v|^{1/4}
 [\kappa\log(|v|/|u|)+a_L+\beta_\tau].\label{eq:b-channel}
\end{align}
We use the change of shape reference center in
\eqref{eq:scalar-shape-covariance}, together with dilation and rotation,
to identify these channel coefficients.
If $v=0$, the original triple and its endpoint coordinates remain
well defined, but the separated midpoint formula is unavailable.

Define $\mathsf A(t)=\mathcal A_{(0,1,t)}$ and
$\mathsf b(t)=b(0,1,t)$ for $t\notin\{0,1\}$. Permutation symmetry,
translation and scaling yield
\begin{align}
\mathsf A(t)&=\mathsf A(1-t)=|t|^{15/16}\mathsf A(1/t),\label{eq:A-crossing}\\
\mathsf b(t)&=\mathsf b(1-t)=|t|^{31/24}\mathsf b(1/t).
\label{eq:b-crossing}
\end{align}
Indeed, $U_{\alpha\boldsymbol\zeta,\rho}$ is $|\alpha|^{-2x}$ times
$U_{\boldsymbol\zeta,|\alpha|\rho}$ after changing the angular variable;
its two coefficients scale as $|\alpha|^{s-2x}$ and $|\alpha|^{p-2x}$.
This proves the displayed exponents. The identities hold for the smooth real-coordinate coefficient maps.

For the boundary of a second pair channel, consider the shape $(-\tau/2,\tau/2,1)$ and take the
pair consisting of the second and third roots. Its relative parameter is
$\tau'=2(\tau-2)/(2+3\tau)$. Equation~\eqref{eq:A-channel} gives
\[
\Omega+\Gamma_\tau
 =\left|\frac{2-\tau}{2\tau}\right|^k
  \left|\frac{2+3\tau}{4}\right|^{-x}
 (\Omega+\Gamma_{\tau'}).
\]
Since $\Gamma_{\tau'}=O_{d,*}(q_{|\tau'|})$, this proves
\begin{equation}\label{eq:other-pair-collision}
|\tau-2|^{-k}(\Omega+\Gamma_\tau)\longrightarrow2^{-35/16}\Omega,
\qquad \Gamma_\tau\longrightarrow-\Omega.
\end{equation}
The corresponding scalar identity gives
$\beta_\tau\to\kappa\log2-a_L$. Exchanging the original pair endpoints
gives the limits at $\tau=-2$.

\subsection{Uniform scalar triples through a pair collision}
\label{subsec:uniform-triples}

A normalized centered triple in this subsection satisfies
$\zeta_1+\zeta_2+\zeta_3=0$ and
$\operatorname{diam}\{\zeta_1,\zeta_2,\zeta_3\}=1$.
For each of the three pair channels
$c=(ij\mid l)\in\{(12\mid3),(13\mid2),(23\mid1)\}$, define
$u_c=\zeta_j-\zeta_i$, $m_c=(\zeta_i+\zeta_j)/2$,
$v_c=\zeta_l-m_c$ and $\epsilon_c=|u_c|/|v_c|$, with
$\epsilon_c=+\infty$ if $v_c=0$.
Choose continuous cutoffs $0\le\chi_c\le1$, equal to one sufficiently
near $\epsilon_c=0$, and supported in
$\epsilon_c<\epsilon_1<2/3$.
These three supports can be chosen disjoint. Indeed, two small-pair
conditions with side lengths $\ell_1,\ell_2$ and common ratio bound
$e$ imply $\ell_1\le e(\ell_2+\ell_1/2)$ and
$\ell_2\le e(\ell_1+\ell_2/2)$, which require $e\ge2/3$.

Write
$\overline\Phi_{\zeta_l,r}(z)
 =(2\pi)^{-1}\int\Phi(z+re^{i\phi}\zeta_l)\,d\phi$ and retain the
following exact displaced identity contraction:
\begin{equation}\label{eq:uniform-identity-subtraction}
\mathcal I_{\boldsymbol\zeta,r}
 =\mathcal C(\boldsymbol\zeta)\Phi(z)
   +\sum_{c=(ij\mid l)}\chi_c(\boldsymbol\zeta)|u_c|^{-2x}
          [\overline\Phi_{\zeta_l,r}(z)-\Phi(z)].
\end{equation}
Theorem~\ref{thm:scalar-triple-transfer} and the uniform relative-angle and
coherent-recentering clauses of Theorem~\ref{thm:uniform-pair-transfer} give
\begin{equation}\label{eq:uniform-triple-collision}
\left\|F_{\boldsymbol\zeta,0}(r)
       -\mathcal I_{\boldsymbol\zeta,r}
       -r^s\mathcal A_{\boldsymbol\zeta}
       -r^p b(\boldsymbol\zeta)\Psi\right\|_{d,*}
 \le Cd^{-x}(r/d)^{\eta_{\mathrm{tr}}}
\end{equation}
uniformly over all distinct normalized centered triples, including
arbitrarily small pair separations.

To prove this uniform extension, first consider shapes outside the
collision neighborhoods. There the normalized shapes form a compact,
so Theorem~\ref{thm:scalar-triple-transfer} applies. In the neighborhood of channel $c$,
use the exact pair identity at $m_c$, retaining the density at its
third-root position. The remaining packet is a sum of the
compensated $P,N,M$ packets at scale $R_c=r|v_c|$, with prefactor
$|u_c|^k|v_c|^{-y}$. Its error is bounded by a constant times
\[
|u_c|^k[1+\log(1/|u_c/v_c|)+q_{|u_c/v_c|}]
                d^{-x}(r/d)^{\eta_{\mathrm{tr}}}.
\]
The bracketed prefactor stays bounded and tends to zero at the collision.
Also $1/(1+\epsilon_1/2)\le |v_c|\le1$ and
$m_c/v_c=-1/3$, so the allowed coherent recentering has a uniform
constant. On the cutoff transition regions the shapes are separated;
changing the cutoff alters only a bounded multiple of an angular density
displacement. Its order-$r^2$ bound in the complete-record norm is
\eqref{eq:strong-density-displacement}. Since $2>\eta_{\mathrm{tr}}$,
that change is absorbed in the remainder. This proves
\eqref{eq:uniform-triple-collision} and shows that its coefficient fields
are independent of the particular cutoffs.

The diverging coefficient $|u_c|^{-2x}$ explains why we retain the
identity contraction in \eqref{eq:uniform-identity-subtraction} exactly.
For the same reason, after dividing by the small pair prefactor we
subtract $\kappa\log(|v_c|/|u_c|)M_{R_c}$ as a finite packet.
The resulting normalized source is
$N_{R_c}+P_{u_c/v_c,R_c}$, transported to the common center, so
Proposition~\ref{prop:nested-compatibility} applies at arbitrary
relative inner and outer rates.

\section{Vanishing of the critical coefficients}
\label{sec:critical-space}\label{subsec:critical-line}

The preceding collision limits can produce several fields at the same
critical order. We now compare them by placing each source inside a
domain with two open boundary arcs. Three ways of attaching the odd
mark determine its entire response there. We show that these three
numbers also determine the source on an arbitrary observation circle,
and that symmetry and a distant density insertion impose two linear
relations among them. We then shrink an unmarked open boundary arc.
A boundary three-arm estimate makes its effect smaller than the
common Green factor, forcing the remaining amplitude to vanish.
Reconstruction turns this scalar cancellation into the vanishing
of the complete critical coefficient space.

Let
\[
 \mathscr V=\Span\{\Omega,\Gamma_\tau,
                         \mathcal A_{\boldsymbol\zeta}\},
\]
where the span consists of finite linear combinations and the shape
parameters range over the nondegenerate configurations defined in
Section~\ref{sec:nested-scalar}. All equalities of fields in this
section refer to the local completion of Section~\ref{def:rows}.

\subsection{Response in a quadrilateral}

We call a simply connected unexplored component \emph{clean} when its
boundary consists of four alternating monochromatic arcs with distinct
color-change prime ends. We label its two open arcs $A,B$
before exterior wiring is imposed. We use the three completions of
Section~\ref{trproof:sec:fullrow}: attach a compensating odd mark to
$A$, attach it to $B$, or first wire the banks together and attach the
mark to their common class. We denote these completions by
$\mathcal C_A,\mathcal C_B,\mathcal C_J$. Their three reduced odd
states are $U_A,U_B,J$, as in~\eqref{trproof:eq:three-columns}.

As a reference quadrilateral, take the unit disk with interior mark
$0$, boundary marks $1,i,-1,-i$, and alternating colors; fix the labels
of its two open arcs. For a clean component
$(U,z;p_1,p_2,p_3,p_4)$, choose a conformal map $f:U\to\D$ with
$f(z)=0$, put $\xi_j=f(p_j)$, and define
\begin{equation}\label{critproof:green}
 G(U,z;p_1,p_2,p_3,p_4)
 =|f'(z)|^{5/4}
 \left(\frac{\prod_{1\le i<j\le4}|\xi_i-\xi_j|}{16}\right)^{1/3}.
\end{equation}
A rotation is the only remaining freedom in $f$, and it changes
neither factor. This normalization makes $G$ equal to one in the
reference quadrilateral.

\begin{theorem}[Common critical reconstruction]\label{thm:critical-reconstruction}
For $X\in\mathscr V$, let $K_b^X$, $b\in\{A,B,J\}$, be its three
completion values in the reference quadrilateral. In every clean
four-tip component,
\begin{equation}\label{critproof:response}
 \langle X(z);\mathcal C_b\rangle_U
       =G(U,z;p_1,p_2,p_3,p_4)K_b^X.
\end{equation}
The function $G$ is positive, continuous under marked
Carath\'eodory convergence, and bounded below by a positive constant
on each compact family of nondegenerate four-tip domains. Every
one-arc response of $X$ is zero.

The amplitude map $K:X\mapsto(K_A^X,K_B^X,K_J^X)$ is injective on
$\mathscr V$. On the protected classes of Section~\ref{def:rows},
there are constants $0<c\le C<\infty$ such that
\begin{equation}\label{critproof:norm-equivalence}
 c\max_b|K_b^X|\le d^y\|X\|_{d,*}
                  \le C\max_b|K_b^X|,
 \qquad y=5/4.
\end{equation}
In the reconstruction at outer scale $d$, the contribution unresolved
below a protection scale $\varrho<d$ is bounded by
\begin{equation}\label{critproof:unresolved}
 C M_Xd^{-y}(\varrho/d)^{5/3-\xi},
 \qquad 0<\xi<5/3,
\end{equation}
where $M_X$ is any constant satisfying
$\|X\|_{t,*}\le M_Xt^{-y}$ on the protected local cuts.
\end{theorem}

\begin{proof}
We first identify the response in a quadrilateral, then reconstruct the
source by exploring inward from its observation circle. These steps
use the same source-independent exploration and the same exterior
completion as the finite-radius packets.

\emph{One-arc responses.}
Each generator of $\mathscr V$ occurs as the coefficient of order
$r^s$, with $s=y-x$, in a centered source packet. For $\Omega$ we
use $B_r$ from~\eqref{eq:MN-def}; for $\Gamma_\tau$ in the small-pair
range we use $P_{\tau,r}$; and for $\mathcal A_{\boldsymbol\zeta}$ we
use $F_{\boldsymbol\zeta,0}(r)-\mathcal C(\boldsymbol\zeta)\Phi$.
Outside the small-pair range, the definition of $\Gamma_\tau$ in
Section~\ref{subsec:triple-channels} supplies the corresponding linear
combination of the triple packet and $B_r$. Thus, for every finite
linear combination $X$, we have a packet $P_r^X$ satisfying
\begin{equation}\label{critproof:coefficient-limit}
 r^{-s}P_r^X\longrightarrow X,
 \qquad \|X\|_{t,*}\le M_Xt^{-y}.
\end{equation}
The one-arc estimates bound its centered response by $O(r^p)$, where
$p=3/2>s$, uniformly up to the endpoint angles. Since a fixed
completion is bounded, we may divide by $r^s$ and pass to the limit;
the resulting one-arc response of $X$ is zero.

\emph{The angular Green function.}
For four cyclic arguments $\theta_1,\ldots,\theta_4$, set
\[
 H(\boldsymbol\theta)
 =\left(16^{-1}\prod_{i<j}
                |e^{i\theta_i}-e^{i\theta_j}|\right)^{1/3}.
\]
When the two targets are opposite, the arguments are
$(0,Z_1,\pi,\pi+Z_2)$ and direct multiplication yields
\[
 H=g(Z)=\left[\sin Z_1\sin Z_2
                       \cos\frac{Z_1-Z_2}{2}\right]^{1/3}.
\]
This is the probability-weighted Green factor
in~\eqref{trproof:eq:physical-transform}. The balanced transfer
therefore identifies the critical response as $g(Z)K_b^X$, independently
of the initial normalized conformal germ. Here the constant is precisely
the response at the reference quadrilateral, because $g=1$ there.

To extend this identity to an arbitrary quadrilateral, we grow an
unconditioned radial SLE$_6$ from tip $i$, stopping before the four-tip
component is lost. With time normalized by conformal radius $e^{-t}$,
the angular generator is
\begin{equation}\label{critproof:generator}
 \mathscr L_i
 =3\partial_{\theta_i}^2
  +\sum_{j\ne i}\cot\frac{\theta_j-\theta_i}{2}
                         \partial_{\theta_j}.
\end{equation}
This is the balancing exploration used in
Section~\ref{trproof:sec:fullrow}. We claim that
\begin{equation}\label{critproof:eigenfunction}
 (\mathscr L_i+y)H=0.
\end{equation}
For $i=1$, write $c_j=\cot((\theta_j-\theta_1)/2)$, $j=2,3,4$.
Logarithmic differentiation gives
\[
 \partial_{\theta_1}\log H=-\frac16\sum_{j=2}^4c_j,
 \qquad
 \partial_{\theta_1}^2\log H
       =-\frac1{12}\sum_{j=2}^4(1+c_j^2).
\]
In the drift term we combine the terms indexed by $j,k$ through
\[
 (c_j-c_k)\cot\frac{\theta_j-\theta_k}{2}
                         =-(1+c_jc_k).
\]
The squared and mixed cotangents then cancel against those from
$3\partial_{\theta_1}^2H/H$, leaving
$\mathscr L_1H/H=-3/4-3/6=-5/4$. Relabeling proves
\eqref{critproof:eigenfunction} for each starting tip.

We also have $0\le H\le1$, including at the collision faces. Indeed,
the Vandermonde determinant with rows $(1,\xi_j,\xi_j^2,\xi_j^3)$
has modulus $\prod_{i<j}|\xi_i-\xi_j|$, and each row has Euclidean
norm $2$. Hadamard's inequality therefore bounds the product by $16$.
Whenever two marks collide, the product tends to zero; the same
conclusion holds at a simultaneous collision.

Choose two opposite labels as targets and grow the start in their
shorter arc. If its angular distances from the targets are $a,b$ and
$\Delta=a+b\le\pi$, then
\[
 \frac{d\Delta}{dt}
 =\cot(a/2)+\cot(b/2)\ge2.
\]
Consequently the stopping time $\sigma$ at balancing or four-tip loss
satisfies $\sigma\le\pi/2$. To justify stopping at a collision, first
stop when the minimum angular gap reaches $\epsilon>0$, or when
balancing occurs, whichever happens first. It\^o's formula and
\eqref{critproof:eigenfunction} make $e^{yt}H(\boldsymbol\theta_t)$
a martingale on each such compact stopped region. Its stopped values
are bounded by $e^{5\pi/8}$, so dominated convergence applies as
$\epsilon\downarrow0$. On loss, continuity makes the terminal value
zero. We obtain
\begin{equation}\label{critproof:startup-green}
 H(\boldsymbol\theta)
 =\E\big[e^{y\sigma}g(Z_\sigma);
                         \text{balancing before four-tip loss}\big].
\end{equation}

Apply this same startup to $P_r^X$ at positive source radius. On a
surviving path, covariance supplies $e^{x\sigma}$ and changes the
radius to $e^\sigma r$. After division by $r^s$, the balanced response
therefore tends to
$e^{(x+s)\sigma}g(Z_\sigma)K_b^X$. On a loss path, the one-arc
bound is $O(r^p)$ and its normalized contribution tends to zero.
The bounded startup keeps a fixed disk around the source unexamined.
Moreover, the balanced transfer error remains uniformly bounded up
to the angular boundary, because its weight satisfies
$g(Z)[1+g(Z)^{-1}]=1+g(Z)\le2$. We may therefore pass the limit
through the stopped expectation. Since $x+s=y$,
\eqref{critproof:startup-green} identifies the response as $HK_b^X$.

We carry the labels $A,B$ on their geometric banks throughout
survival. An interior join that removes the four-tip geometry belongs
to the loss term, whose critical contribution is zero. Exterior
identifications act afterward by the recorded completion. Thus the
same amplitude $K_b^X$ remains attached to each of the three chosen
completions during the startup.

\emph{Conformal radius.}
For a general domain $U$, transport the finite packet by $f:U\to\D$,
including the density Jacobians and the matched logarithmic reference
length. If $\lambda=|f'(z)|$, its leading normalization contributes
$\lambda^x$, its collision radius becomes $\lambda r$, and the
remaining local change is a normalized germ. The critical coefficient
is independent of that germ by the transfer estimates, so its total
factor is $\lambda^{x+s}=\lambda^y$. This proves
\eqref{critproof:response} with~\eqref{critproof:green}. Marked
Carath\'eodory convergence preserves both $f'(z)$ and the four disk
images of the boundary marks, which proves continuity. Positivity
then gives the lower bound on such a compact family. The determinant
bound also implies
\begin{equation}\label{critproof:green-upper}
 0\le G(U,z;p_1,p_2,p_3,p_4)\le\crad(U,z)^{-y}.
\end{equation}

\emph{Reconstruction at the observation circle.}
For $K=(K_A,K_B,K_J)$ define
\begin{equation}\label{critproof:inverse}
 I(K)=(K_J-K_B)U_A+(K_J-K_A)U_B
                         +(K_A+K_B-K_J)J.
\end{equation}
The three-column inverse~\eqref{trproof:eq:three-inverse} bounds its
variation by $2|K_A|+2|K_B|+3|K_J|$. At a genuine four-tip reduction,
the critical row is therefore $GI(K(X))$. The saved exterior
connections are restored by the same norm-one map that completes the
finite source.

Fix the observation scale $d$ and a smaller protection radius $\varrho$.
Run the source-independent exploration of
\cite[Section~8.1, Lemma~8.1]{PaperI}, stopping at its first reduction
to at most four active tips above radius $\varrho$. The corresponding
first-entry decomposition is the one used in
Section~\ref{trproof:sec:fullrow}. At fixed $\varrho$, every completion
kernel is bounded, so the strong limit in
\eqref{critproof:coefficient-limit} passes through it. One-arc terms
vanish, while each four-tip term equals $GI(K(X))$ followed by its
exterior push-forward. Write $\mathcal R_{d,\varrho}K(X)$ for the integral
of these resolved terms. The transcript is integrated out in this
formula; the resulting row is on the original observation record.

On the unresolved event, at least six active tips persist to radius
$\varrho$. Across a buffered annulus between $\varrho$ and $d$, this requires six
sampled polychromatic arms in the fresh cells. The six-arm estimate
\cite[Theorem~4]{SW} therefore bounds every row sum of the positive
restricted kernel $\mathsf K_{\rm unres}$ by
$C(\varrho/d)^{35/12-\xi}$, uniformly in its incoming record. For any signed
row $\nu$, positivity implies
\[
 \|\nu\mathsf K_{\rm unres}\|_{\rm var}
 \le \sup_s\mathsf K_{\rm unres}(s,\one)
                                    \|\nu\|_{\rm var}.
\]
We apply this estimate to $X$ after extracting it at the fixed cut
$\varrho$, where its norm is at most $M_X\varrho^{-y}$. It follows that
\begin{equation}\label{critproof:reconstruction-error}
 \|X-\mathcal R_{d,\varrho}K(X)\|_{d,*}
 \le C M_X\varrho^{-y}(\varrho/d)^{35/12-\xi}
 =C M_Xd^{-y}(\varrho/d)^{5/3-\xi}.
\end{equation}
Because $\xi<5/3$, this tends to zero as $\varrho\downarrow0$.

To bound the resolved integral, group first reductions by their dyadic
scale $t$. Before a late first reduction, the preceding comparable
scale still has six tips. Its probability factor is therefore
$C(t/d)^{35/12-\xi}$. Combining it with
\eqref{critproof:green-upper} and~\eqref{critproof:inverse} bounds the
shell by
\[
 C\max_b|K_b^X|\,t^{-y}(t/d)^{35/12-\xi}.
\]
For reductions at scale comparable to $d$, the same estimate holds
with the probability factor absorbed into the constant. The shell
sum is bounded by $Cd^{-y}\max_b|K_b^X|$, since
$35/12-y=5/3>\xi$. Letting $\varrho\downarrow0$ in
\eqref{critproof:reconstruction-error} proves the upper inequality in
\eqref{critproof:norm-equivalence}. In particular, three zero
amplitudes imply a zero source in the complete-record norm.

Conversely, rescale each reference completion to radius $2d$. It is
a bounded exterior test of the row at radius $d$, and its Green factor
is $(2d)^{-y}$. Hence
$\max_b|K_b^X|\le Cd^y\|X\|_{d,*}$, proving the lower inequality.
\end{proof}

\subsection{The dimension bound}

The reconstruction reduces the comparison of critical fields to three
amplitudes. A half-turn equates the amplitudes of the two separate
banks. We obtain the remaining relation by connecting the source to
one distant density mark; this pairing vanishes for every critical
coefficient, although the exterior connection has a strictly positive
chance of joining both banks.

\begin{proposition}[Rank at most one]\label{prop:critical-line}
There is a number $\lambda\ge0$ such that
\begin{equation}\label{critproof:amplitude-line}
 (K_A^X,K_B^X,K_J^X)=k_X(1,1,-\lambda)
                         \qquad(X\in\mathscr V).
\end{equation}
Consequently,
\begin{equation}\label{eq:critical-rank-one}
 \dim\Span\{\Omega,\Gamma_\tau,
                        \mathcal A_{\boldsymbol\zeta}\}\le1.
\end{equation}
\end{proposition}

\begin{proof}
Because each generating packet is a scalar angular average, a
half-turn preserves its critical coefficient. At the reference
quadrilateral, that rotation exchanges the open banks. We therefore
have $K_A^X=K_B^X=:k_X$ for every $X\in\mathscr V$.

We next prove
\begin{equation}\label{critproof:zero-density-pairing}
 \langle X(0)\Phi(w)\rangle=0,\qquad w\ne0.
\end{equation}
For a triple, apply the M\"obius map $z\mapsto z/(1-z/w)$ and put
$t=re^{i\phi}/w$. Covariance and the far-root definition of
$\mathcal C$ express the normalized correlation as
\[
 |w|^{-2x}\prod_{j=1}^3|1-t\zeta_j|^{-2x}
 \mathcal C\left(\frac{\zeta_1}{1-t\zeta_1},
                  \frac{\zeta_2}{1-t\zeta_2},
                  \frac{\zeta_3}{1-t\zeta_3}\right).
\]
At a fixed separated shape, this is $C^2$ in the real and imaginary
parts of $t$ near zero. Angular averaging cancels its linear terms,
so subtraction of the leading density leaves $O_w(r^2)$. Since
$s<2$, the coefficient of $r^s$ has zero pairing with $\Phi(w)$.

For $M_r$ and $N_r$, the explicit three-point functions have respective
brackets
\[
 C_\circ|1-t|^k,
 \qquad
 |1-t|^k\big[C_{LL}-\kappa C_\circ\log|1-t|\big].
\]
The same angular Taylor expansion proves the assertion for $\Omega$.
For fixed $0<|\tau|<\varepsilon_0$, the exact triple identity and
the strong density-displacement bound yield
\[
 \Gamma_\tau
 =|\tau|^{-k}\mathcal A_{(-\tau/2,\tau/2,1)}-\Omega.
\]
This is also the defining identity for the remaining nondegenerate
$\tau$, so~\eqref{critproof:zero-density-pairing} holds throughout
$\mathscr V$.

Now complete a reduced row with the distant density. On the ordered
states $(U_A,U_B,J)$, the parity test has values $(0,0,0)$ if the
root reaches neither bank, $(1,0,1)$ if it reaches $A$ alone,
$(0,1,1)$ if it reaches $B$ alone, and $(1,1,1)$ if it reaches both.
The last three vectors are the three completion columns
$\mathcal C_A,\mathcal C_B,\mathcal C_J$. The reconstruction thus
provides nonnegative, source-independent weights $W_A,W_B,W_J$ with
\begin{equation}\label{critproof:positive-weights}
 \langle X(0)\Phi(w)\rangle
        =W_AK_A^X+W_BK_B^X+W_JK_J^X.
\end{equation}
Their shell sums converge because the local factor is $O(t^{-y})$
and a late first reduction costs $O((t/d)^{35/12-\xi})$, leaving
the positive exponent $5/3-\xi$. The separated root has its fixed
bounded density normalization.

We can construct one common weight vector directly from finite-mesh
completions. At a fixed protection cutoff, sum the three nonnegative
weights over the source-independent transcripts. Their uniform bounds
allow a convergent subsequence in $\R^3$, and the summable six-arm tail
allows a diagonal removal of the cutoff. The reconstruction error in
\eqref{critproof:reconstruction-error} then proves
\eqref{critproof:positive-weights} for every $X\in\mathscr V$.
Indeed, convergence of the three scalar weights can be chosen once,
after which the strong limit identifies their action on each amplitude vector $K(X)$.

We choose the fixed-scale part of the exploration so that
\begin{equation}\label{critproof:joined-positive}
 W_J>0.
\end{equation}
To see this, place nested macroscopic cuts around the source, away
from a small fixed disk about $w$. In the annulus between them, stop
interfaces on a separated four-face event, leaving a fresh simply
connected domain $D_\Theta$ around the source disk. A face
is a monochromatic boundary path between consecutive tips; the four
faces have alternating colors and bound $D_\Theta$, as in
\cite[Section~3, preceding Proposition~3.1]{GPSMeasures}. We record
their geometric positions and two open-bank labels while leaving the
interior crossing undecided.

Choose four separated landing intervals and require a fixed finite
collection of buffered crossings. RSW and arm separation make this
stopped event have positive probability uniformly in the mesh; the
fixed-ratio separation can also be obtained from
\cite[Lemma~3.3]{GPSMeasures}. In the unused exterior buffer, join
both open landing regions to one open circuit and join that circuit
to the fixed neighborhood of $w$. These crossings can be arranged in
finitely many disjoint or buffered rectangles of fixed aspect ratio,
so their joint probability has a positive lower bound. Connecting
the root cell to its neighborhood costs a one-arm probability
comparable to $\pi_a$, which is canceled by the density
normalization. We may restrict to a compact family of the resulting
marked domains with separated tips; there the Green factor in~\eqref{critproof:green} is
bounded below. This event therefore contributes a positive amount,
uniform in the mesh, to the joined completion weight.

All cells of $D_\Theta$ remain unqueried during this construction.
The joining paths lie outside its recorded boundary, so conditional
on the stopped transcript the interior still has the product law.
The event reads the $J$ completion of the same quadrilateral source
in~\eqref{critproof:response}. On its complement, continue with the
usual first-reduction exploration. The initial reveals lie outside
a deterministic disk of radius $\varrho_0$ comparable to $d$, leaving the
annulus from $\varrho<\varrho_0$ to $\varrho_0$ fresh. An unresolved component there
still forces six arms, and the fixed ratio $\varrho_0/d$ changes only the
tail constant. Thus the modified exploration has the same summable
tail and preserves the positive joined contribution when its cutoffs
are removed. This proves~\eqref{critproof:joined-positive}.

Combining~\eqref{critproof:zero-density-pairing}
with~\eqref{critproof:positive-weights} and $K_A^X=K_B^X=k_X$, we
obtain
\[
 K_J^X=-\lambda k_X,
 \qquad \lambda=\frac{W_A+W_B}{W_J}\ge0.
\]
This proves~\eqref{critproof:amplitude-line}. Injectivity of $K$ then
implies the dimension bound.
\end{proof}

\subsection{A shrinking unmarked boundary arc}
\label{subsec:unmarked-bank}

We can distinguish the remaining critical amplitude by changing a small
piece of the boundary, far from the source. An open arc carrying no
mark changes a completed sign expectation only when it joins two
clusters that both extend away from that arc. This requires three
boundary arms and makes the change smaller than the four-tip Green
factor near the same degeneration. We make the comparison at a fixed
source cut, where the complete-record norm controls every compensated
source by a single bound.

Work in the unit disk with source point $0$ and source cut
$D_0=B_{1/4}(0)$. We specify boundary arcs by their arguments and set
\[
 A=(0,\pi/2),\qquad B_\theta=(\pi,\pi+\theta),
 \qquad 0<\theta<1/64.
\]
Force these two arcs open, wire each arc separately, and force the
remaining boundary closed. Attach one compensating odd mark to $A$,
with unit weight. This is the completion $\mathcal C_A$ used in
Theorem~\ref{thm:critical-reconstruction}. We compare it with the
one-arc completion obtained by closing $B_\theta$ and keeping the
marked arc $A$ fixed.

At mesh $a$, let $\sigma$ be an incoming record on the cut of
$D_0$, including its occupations, open-cluster identifications, and
parities. Define $K_\theta^a(\sigma)$ to be the probability that
fresh filling between this cut and the prescribed outer boundary
leaves every marked cluster with even parity. Define
$K_0^a(\sigma)$ by the one-arc comparison. Both functions take
values in $[0,1]$. The incoming row contains the density normalizations
and all coefficients of the local source; the completion reads its
parities and the single additional mark on $A$. Each accepted boundary
partition contributes its probability under the fresh product law.

For a source $S$ supplied by
Proposition~\ref{thm:predecessor-framework}, we write $S(K_\theta)$
and $S(K_0)$ for the resulting scalar responses. Their construction
at fixed boundary arcs follows from that proposition and the bounded
exterior completion of Section~\ref{def:rows}. The following lemma
extends these functionals to the norm closure of finite linear
combinations of those sources.

\begin{lemma}[Comparison at an unmarked boundary arc]
\label{lem:unmarked-bank-comparison}
For every $0<\xi<2$, there is a constant $C_\xi$ such that
\begin{equation}\label{eq:unmarked-bank-kernel}
 \limsup_{a\downarrow0}\;
 \sup_\sigma
 |K_\theta^a(\sigma)-K_0^a(\sigma)|
 \le C_\xi\theta^{2-\xi},
 \qquad 0<\theta<1/64.
\end{equation}
Consequently the two scalar responses extend continuously to the
norm closure at $D_0$ of the real or complex linear span of the
sources in Proposition~\ref{thm:predecessor-framework}.
Every source $S$ in this closure satisfies
\begin{equation}\label{eq:unmarked-bank-source}
 |S(K_\theta)-S(K_0)|
 \le C_\xi\|S\|_{1/4,*}\theta^{2-\xi}.
\end{equation}
The constant depends only on $\xi$ and the fixed disk and cut
conventions.
\end{lemma}

\begin{proof}
Use the same lattice domain, inner cut, and fresh occupations in the
two experiments. Their incident outer boundary cells differ only on
$B_\theta$. Choose the fixed boundary neighborhood
\[
 U=\D\cap B_{1/8}(-1).
\]
It is separated from $D_0$ and from the marked arc $A$, while it
contains the entire changing arc for the stated range of $\theta$.
No mark lies in $U$: the local marks are contained in $D_0$, and
the compensating mark lies on $A$.
Figure~\ref{fig:unmarked-boundary-arc} shows this geometry and the
three-arm event used in the comparison.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[
  x=1cm,y=1cm,font=\small,line cap=round,line join=round,
  ivbankopen/.style={draw=blue!65!black,line width=1.3pt},
  ivbankclosed/.style={draw=black!65,line width=.8pt},
  ivbankseparator/.style={draw=brown!75!black,line width=1pt,
    dash pattern=on 2.2pt off 1.3pt},
  ivbankguide/.style={draw=black!45,line width=.45pt},
  ivbankradius/.style={draw=black!40,line width=.5pt,
    dash pattern=on 2pt off 2pt}
]
\path[use as bounding box] (0,-2.45) rectangle (14.2,2.65);
\node at (3.15,2.45) {\textbf{(a)} Boundary completion};
\node at (10.9,2.45) {\textbf{(b)} The neighborhood $U$, enlarged};

\begin{scope}[shift={(3.15,0)},x=1.78cm,y=1.78cm]
  \fill[white] (0,0) circle[radius=1];
  \begin{scope}
    \clip (0,0) circle[radius=1];
    \fill[black!5] (-1,0) circle[radius=.125];
    \draw[ivbankguide,densely dotted]
      (-1,0) circle[radius=.125];
  \end{scope}
  \draw[ivbankclosed] (0,0) circle[radius=1];
  \draw[ivbankopen] (1,0)
    arc[start angle=0,end angle=90,radius=1];
  \draw[ivbankopen,line width=1.8pt] (-1,0)
    arc[start angle=180,end angle=180.572957795,radius=1];

  \fill[black!5] (0,0) circle[radius=.25];
  \draw[black!60,densely dashed,line width=.6pt]
    (0,0) circle[radius=.25];
  \fill (0,0) circle[radius=.014];
  \node[anchor=north west,inner sep=1pt] at (.025,-.025) {$0$};
  \node[fill=white,inner sep=1.5pt] at (0,-.47)
    {$D_0=B_{1/4}(0)$};
  \node at (-.42,.52) {$\mathbb D$};

  \fill[blue!65!black] (.707106781,.707106781)
    circle[radius=.027];
  \draw[ivbankguide] (.735,.735) -- (.93,1.07);
  \node[anchor=west,inner sep=1pt] at (.79,1.16)
    {one odd mark};
  \node[anchor=west,inner sep=1.5pt] at (1.04,.48) {$A$};

  \draw[ivbankguide] (-.96,.075) -- (-.78,.22);
  \node[anchor=south,inner sep=1pt] at (-.74,.23) {$U$};
  \node[anchor=east,inner sep=1pt] at (-1.08,.075) {$-1$};
  \draw[ivbankguide] (-1.005,-.008) -- (-1.18,-.24);
  \node[anchor=north east,inner sep=1pt] at (-1.17,-.25)
    {$B_\theta$};
  \node[font=\small] at (0,-1.24)
    {$\partial\mathbb D\setminus(A\cup B_\theta)$ closed};
\end{scope}

\begin{scope}[shift={(9.3,0)},x=2cm,y=2cm]
  \begin{scope}
    \clip (.0625,-.998044964)
      arc[start angle=-86.416678302,end angle=86.416678302,radius=1]
      arc[start angle=172.833356604,end angle=187.166643396,radius=8]
      -- cycle;
    \fill[black!3] (-.1,-1.1) rectangle (1.1,1.1);
    \fill[blue!3] (0,0) circle[radius=.5];
    \fill[black!8] (0,0) circle[radius=.16];
    \draw[ivbankradius] (0,0) circle[radius=.5];
    \draw[ivbankradius] (0,0) circle[radius=.16];
  \end{scope}

  \draw[ivbankguide,densely dotted]
    (.0625,-.998044964)
    arc[start angle=-86.416678302,end angle=86.416678302,radius=1];
  \draw[ivbankclosed] (.0625,.998044964)
    arc[start angle=172.833356604,end angle=180,radius=8];
  \draw[ivbankclosed] (.000399997,-.079998667)
    arc[start angle=180.572957795,end angle=187.166643396,radius=8];

  \draw[ivbankopen]
    (.00000625,-.01)
    .. controls (.045,.005) and (.078,.078) .. (.128,.095)
    .. controls (.23,.17) and (.30,.35) .. (.43,.35)
    .. controls (.57,.56) and (.72,.52) .. (.838670568,.544639035);
  \draw[ivbankseparator]
    (.00010506,-.041)
    .. controls (.065,-.035) and (.11,-.02) .. (.16,-.012)
    .. controls (.27,.025) and (.37,-.02) .. (.49,.10)
    .. controls (.69,.16) and (.85,.06) .. (.994987437,.10);
  \draw[ivbankopen]
    (.00035157,-.075)
    .. controls (.06,-.115) and (.075,-.18) .. (.14,-.22)
    .. controls (.23,-.33) and (.33,-.25) .. (.42,-.40)
    .. controls (.55,-.52) and (.67,-.66) .. (.766044443,-.642787610);

  \node[anchor=west,text=blue!65!black,inner sep=1pt]
    at (1.035,.57) {open};
  \node[anchor=west,text=brown!75!black,inner sep=1pt]
    at (1.035,.10) {closed};
  \node[anchor=west,text=blue!65!black,inner sep=1pt]
    at (1.035,-.65) {open};

  \node[anchor=east,inner sep=1pt] at (-.045,.015) {$-1$};
  \draw[ivbankguide] (-.015,-.045) -- (-.18,-.32);
  \node[anchor=north east,align=right,inner sep=1pt]
    at (-.18,-.33) {$B_\theta$\\[-1pt]\scriptsize removed};
  \draw[ivbankguide] (.08,.138564065) -- (-.15,.29);
  \node[anchor=east,inner sep=1pt] at (-.16,.30) {$2\theta$};
  \draw[ivbankguide] (.25,.433012702) -- (-.15,.65);
  \node[anchor=east,inner sep=1pt] at (-.16,.66) {$1/16$};
  \draw[ivbankguide] (.62,.784601810) -- (1.04,.99);
  \node[anchor=west,inner sep=1pt] at (1.055,1.00)
    {$|z+1|=1/8$};
\end{scope}
\end{tikzpicture}
\caption{The boundary comparison at the unmarked arc
$B_\theta=(\pi,\pi+\theta)$. The two blue arcs in panel~(a) are
open and wired separately. The fixed arc
$A=(0,\pi/2)$ carries the compensating odd mark, and
$U=\mathbb D\cap B_{1/8}(-1)$ is separated from both $A$ and the
source cut $D_0$. Panel~(b) shows a schematic configuration in the
common filling, with $B_\theta$ and its wiring removed. A change of
parity acceptance requires two distinct open components to reach the
circular boundary of $U$ from the small arc. A closed separator runs
between them, producing open--closed--open arms across the indicated
annulus of radii $2\theta$ and $1/16$.}
\label{fig:unmarked-boundary-arc}
\end{figure}

For a fixed incoming record $\sigma$ and fresh configuration
$\omega$, let $I_\theta^a(\sigma,\omega)$ and
$I_0^a(\sigma,\omega)$ be the two final parity-acceptance
indicators. To compare them, first remove the changing boundary arc
and its wiring, and examine the open components in the common filling
of $U$. Opening $B_\theta$ can join the components that touch that
arc. Components confined to $U$ carry no mark. If at most one of the
components being joined reaches the circular part of $\partial U$,
the operation merely attaches unmarked components to that one
component. Its parity is unchanged, as are its possible connections
to the incoming source and to $A$ through the common exterior of
$U$. The two acceptance indicators are therefore equal in this case,
for every choice of the incoming occupations and identifications.

A change of acceptance consequently requires two distinct open
components to connect the changing arc to the circular part of
$\partial U$. Choose open paths in these two components. Their
distinctness excludes an open connection joining the paths inside
$U$. Planar duality therefore provides a closed path between them,
extending from the small
boundary interval to the outer boundary of the region between the
paths. The two open paths and this separator are disjoint. Outside
$B_{2\theta}(-1)$, they lie in the common random filling. The open
paths cannot use the surrounding closed boundary, and their
intervening separator lies on the interior side between them.
After shortening the paths at radius $1/16$, we obtain three
boundary arms with colors open--closed--open across
\[
 \D\cap
 \bigl(B_{1/16}(-1)\setminus\overline{B_{2\theta}(-1)}\bigr).
\]
For sufficiently small mesh relative to $\theta$, fixed changes of
these two radii absorb the boundary-cell approximation.

Write $A_3^\partial(2\theta,1/16)$ for this three-arm event, with
the fixed radius adjustments just described. The preceding argument
is a pointwise implication in the coupled configuration, so
\[
 |I_\theta^a(\sigma,\omega)
       -I_0^a(\sigma,\omega)|
 \le \one_{A_3^\partial(2\theta,1/16)}(\omega).
\]
All three arms are contained in a neighborhood separated from the
incoming cut. Its fresh occupations have the same product law for
every $\sigma$, and averaging the pointwise inequality therefore
gives
\begin{equation}\label{eq:unmarked-bank-finite-kernel}
 \sup_\sigma
 |K_\theta^a(\sigma)-K_0^a(\sigma)|
 \le \Prob_a\bigl(A_3^\partial(2\theta,1/16)\bigr).
\end{equation}
The half-plane three-arm exponent is $2$, and the same exponent
holds for the prescribed color order
\cite[Theorem~3 and Remark~2]{SW}. At the smooth boundary of the
disk, the corresponding estimate is
\begin{equation}\label{eq:unmarked-bank-arm-bound}
 \limsup_{a\downarrow0}
 \Prob_a\bigl(A_3^\partial(2\theta,1/16)\bigr)
 \le C_\xi\theta^{2-\xi}.
\end{equation}
We may use a fixed conformal boundary chart to compare these scales
with half-plane scales; its derivative is bounded above and below
on the neighborhood in question. The chart, the outer radius, and
the distance to the source cut are fixed as $\theta$ varies.
Equations~\eqref{eq:unmarked-bank-finite-kernel} and
\eqref{eq:unmarked-bank-arm-bound} prove
\eqref{eq:unmarked-bank-kernel}.

For a signed incoming row $\nu^a$, variation duality at the
common finite record gives the stronger form needed for local sources:
\begin{equation}\label{eq:unmarked-bank-finite-row}
 \bigl|\nu^a(K_\theta^a-K_0^a)\bigr|
 \le \|\nu^a\|_{\mathrm{var}}
       \Prob_a\bigl(A_3^\partial(2\theta,1/16)\bigr).
\end{equation}
The same inequality holds for complex rows by the triangle
inequality. Every cancellation in a compensated source has already
been performed on this common record, so its full variation norm is
the quantity on the right.

Start with one of these source families at positive regulators. Its scalar
boundary responses have mesh limits by
Proposition~\ref{thm:predecessor-framework}. We take the mesh upper
limit in~\eqref{eq:unmarked-bank-finite-row} and then the prescribed
regulator limits. The probability factor is independent of the
source and of those regulators, and hence
\eqref{eq:unmarked-bank-arm-bound} yields
\eqref{eq:unmarked-bank-source} for these source families. The
estimate annihilates every family of zero upper seminorm. Since
each completion has norm at most one, both scalar responses extend
continuously to the norm closure of these source families, and the
same inequality holds for every $S$ in that closure.
\end{proof}

\subsection{Vanishing of the quadrilateral amplitude}
\label{subsec:critical-vanishing}

The boundary comparison now determines the amplitudes left by the
reconstruction theorem. Closing the small unmarked bank produces a
one-arc experiment, where every critical coefficient already has
zero response by Theorem~\ref{thm:critical-reconstruction}. Paper~III constructs $\Omega$ as the coefficient in \eqref{eq:OmegaPsi} \cite[Theorem~18.1]{PaperIII}. When the unmarked bank has angular width $\theta$, the three-arm bound is $O(\theta^{2-\xi})$ for $0<\xi<5/3$, whereas the quadrilateral Green factor is of order $\theta^{1/3}$. Their ratio tends to zero as the bank shrinks.

\begin{theorem}[Vanishing of the critical coefficient space]
\label{thm:critical-vanishing}
The critical coefficient space of this section is zero:
\begin{equation}\label{eq:critical-space-zero}
 \mathscr V
   =\Span\{\Omega,\Gamma_\tau,\mathcal A_{\boldsymbol\zeta}\}
   =\{0\}.
\end{equation}
In particular, in the complete-record norm,
\begin{equation}\label{eq:critical-generators-zero}
 \Omega=0,\qquad
 \Gamma_\tau=0,\qquad
 \mathcal A_{\boldsymbol\zeta}=0
\end{equation}
for every $\tau\in\C\setminus\{0,\pm2\}$ and every triple
$\boldsymbol\zeta$ of distinct points.
\end{theorem}

\begin{proof}
Fix $X\in\mathscr V$ and represent it at the cut $D_0$. Each
generator is a fixed-cut norm limit of finite source
packets from Proposition~\ref{thm:predecessor-framework}, by the constructions preceding
Theorem~\ref{thm:critical-reconstruction}, and its norm is finite.
The one-arc part of Theorem~\ref{thm:critical-reconstruction} gives $X(K_0)=0$. Since $X$ belongs to the fixed-cut closure, Lemma~\ref{lem:unmarked-bank-comparison} gives, for
$0<\xi<5/3$,
\begin{equation}\label{eq:critical-boundary-decay}
 |X(K_\theta)|
 \le C_\xi\|X\|_{1/4,*}\theta^{2-\xi}.
\end{equation}

For each fixed $\theta>0$, the two-bank experiment is a
nondegenerate quadrilateral with boundary arguments
$0,\pi/2,\pi,\pi+\theta$. Its source point and conformal radius
are fixed. The response in
Theorem~\ref{thm:critical-reconstruction} consequently reads
\begin{align}
 X(K_\theta)
 &=K_A^X g(\pi/2,\theta),\label{eq:critical-boundary-green}\\
 g(\pi/2,\theta)
 &=\left[\sin\theta
          \cos\left(\frac\pi4-\frac\theta2\right)\right]^{1/3}
   =2^{-1/6}\theta^{1/3}\bigl(1+O(\theta)\bigr).
 \label{eq:critical-boundary-green-asymptotic}
\end{align}
Here the first identity uses the same boundary completion as the
kernel comparison; its Green factor is the normalization in
\eqref{critproof:green}. Dividing
\eqref{eq:critical-boundary-decay} by the positive factor in
\eqref{eq:critical-boundary-green-asymptotic} yields
\[
 |K_A^X|
 \le C_\xi\|X\|_{1/4,*}\theta^{5/3-\xi}.
\]
We may let $\theta$ decrease to zero because the norm and the
constant in the boundary comparison refer to the same fixed cut.
Since $5/3-\xi>0$, we obtain $K_A^X=0$.

Proposition~\ref{prop:critical-line} identifies
$K_A^X=k_X$ and
$(K_A^X,K_B^X,K_J^X)=k_X(1,1,-\lambda)$.
Thus all three amplitudes vanish. Their injective reconstruction,
or equivalently~\eqref{critproof:norm-equivalence}, implies that
$X$ is zero in the local completion at every protected cut. This
holds for each $X\in\mathscr V$ and proves
\eqref{eq:critical-space-zero}. Applying it to the defining
generators proves~\eqref{eq:critical-generators-zero}.
\end{proof}

\subsection{Consequences for scalar fusion}
\label{subsec:fusion-after-cancellation}

We can now remove the terms of order $s=55/48$ from the mixed,
triple, and nested expansions. Their previously established
remainder bounds are unchanged, so the next possible scalar contribution
occurs at order $p=3/2$. We keep the source prescriptions and the
dimensional factors of Sections~\ref{sec:triple-packets} and
\ref{sec:nested-scalar}; in particular,
$\eta_{\mathrm{tr}}=61/40$ and
$\eta_{\mathrm{tr}}-p=1/40$.

\begin{corollary}[The logarithmic--density expansion]
\label{cor:mixed-after-critical-cancellation}
At every protected cut of scale $d$,
\begin{equation}\label{eq:mixed-after-critical-cancellation}
 \|B_\rho\|_{d,*}
 +\|N_\rho-a_L\rho^p\Psi\|_{d,*}
 \le C d^{-x}(\rho/d)^{\eta_{\mathrm{tr}}}.
\end{equation}
Consequently,
\begin{equation}\label{eq:mixed-subleading-limit}
 \|\rho^{-p}N_\rho-a_L\Psi\|_{d,*}
 \le C d^{-77/48}(\rho/d)^{1/40}.
\end{equation}
These estimates use the running reference length $\rho$ in
$L_\rho$, as in~\eqref{eq:MN-def}.
\end{corollary}

\begin{proof}
Insert $\Omega=0$ into~\eqref{eq:N-input}. The identity
$B_\rho=N_\rho-a_LM_\rho$ and~\eqref{eq:M-input} give the bound
for $B_\rho$ as well. Dividing the bound for $N_\rho$ by
$\rho^p$ produces~\eqref{eq:mixed-subleading-limit}, because
$x+p=77/48$ and $\eta_{\mathrm{tr}}-p=1/40$.
\end{proof}

\begin{corollary}[Scalar triple expansion]
\label{cor:triples-after-critical-cancellation}
For every compact set $K$ of nondegenerate triple shapes,
\begin{equation}\label{eq:triples-after-critical-cancellation}
 \left\|F_{\boldsymbol\zeta,0}(\rho)
       -\mathcal C(\boldsymbol\zeta)\Phi
       -\rho^p b(\boldsymbol\zeta)\Psi\right\|_{d,*}
 \le C_Kd^{-x}(\rho/d)^{\eta_{\mathrm{tr}}}.
\end{equation}
The strong shape-derivative estimates, normalized-germ comparisons,
coherent recentering, and fixed separated stress-contour estimates
of Theorem~\ref{thm:scalar-triple-transfer} hold for this remainder.

For distinct normalized centered triples, the exact identity
contraction $\mathcal I_{\boldsymbol\zeta,\rho}$ of
\eqref{eq:uniform-identity-subtraction} yields the uniform estimate
\begin{equation}\label{eq:uniform-triples-after-critical-cancellation}
 \left\|F_{\boldsymbol\zeta,0}(\rho)
       -\mathcal I_{\boldsymbol\zeta,\rho}
       -\rho^p b(\boldsymbol\zeta)\Psi\right\|_{d,*}
 \le Cd^{-x}(\rho/d)^{\eta_{\mathrm{tr}}},
\end{equation}
including arbitrarily small pair separations.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:critical-vanishing} identifies
$\mathcal A_{\boldsymbol\zeta}$ with the zero row at every
nondegenerate shape. Substitution in~\eqref{eq:AT0} leaves
the remainder estimated in~\eqref{eq:AT2}. Since the coefficient
map is strongly smooth, all of its shape derivatives vanish too;
the derivative and transport assertions therefore follow from
the corresponding estimates in
Theorem~\ref{thm:scalar-triple-transfer}. The same substitution
in~\eqref{eq:uniform-triple-collision} proves
\eqref{eq:uniform-triples-after-critical-cancellation}. Its exact
displaced density contraction ensures uniform control as the
inner pair approaches collision.
\end{proof}

\begin{corollary}[Uniform nested subleading limit]
\label{cor:nested-after-critical-cancellation}
On the protected configurations of
Theorem~\ref{thm:uniform-pair-transfer}, for
$0<|\tau|<\varepsilon_0$,
\begin{align}
 \|P_{\tau,\rho}-\beta_\tau\rho^p\Psi\|_{d,*}
 &\le Cq_{|\tau|}d^{-x}(\rho/d)^{\eta_{\mathrm{tr}}},
 \label{eq:nested-after-critical-cancellation}\\
 \|P_{\tau,\rho}\|_{d,*}
 &\le Cq_{|\tau|}d^{-x}(\rho/d)^p,
 \qquad |\beta_\tau|\le Cq_{|\tau|}.
 \label{eq:nested-improved-order}
\end{align}
The bounds are uniform in the argument of $\tau$ and hold under
coherent transport and separated stress insertions, as in that theorem.

For real $0<\varepsilon<\varepsilon_0$, the compensated finite-pair
packet $\mathcal U_{\varepsilon,\rho}$ of
\eqref{eq:compensated-U} satisfies
\begin{equation}\label{eq:nested-limit-after-critical-cancellation}
 \left\|\rho^{-p}\mathcal U_{\varepsilon,\rho}
                    -a_L\Psi\right\|_{d,*}
 \le Cd^{-77/48}
          \left[q_\varepsilon+(\rho/d)^{1/40}\right].
\end{equation}
Thus the inner relative separation and the outer collision scale
may tend to zero independently in this subleading limit.
\end{corollary}

\begin{proof}
Substituting $\Gamma_\tau=0$ into
\eqref{eq:Gamma-expansion} leaves the error in
\eqref{eq:Gamma-error}, including its factor $q_{|\tau|}$.
The coefficient bound in~\eqref{eq:Gamma-bounds} and the local
bound $\|\Psi\|_{d,*}\le Cd^{-77/48}$ then imply
\eqref{eq:nested-improved-order}, since
$\eta_{\mathrm{tr}}>p$ and $\rho/d$ stays below its fixed
protection ratio. The estimates for transported
packets and attached stress contours follow from the same bounded
operations in Theorem~\ref{thm:uniform-pair-transfer}.

For the finite-pair packet we use the identity
$\mathcal U_{\varepsilon,\rho}=N_\rho+P_{\varepsilon,\rho}$.
Corollary~\ref{cor:mixed-after-critical-cancellation} and
\eqref{eq:nested-after-critical-cancellation} give
\[
 \left\|\mathcal U_{\varepsilon,\rho}
        -(a_L+\beta_\varepsilon)\rho^p\Psi\right\|_{d,*}
 \le C(1+q_\varepsilon)d^{-x}
                       (\rho/d)^{\eta_{\mathrm{tr}}}.
\]
The function $q_\varepsilon$ is bounded on
$(0,\varepsilon_0)$ and tends to zero at zero. After division by
$\rho^p$, the estimate for $\beta_\varepsilon\Psi$ supplies the
first term in~\eqref{eq:nested-limit-after-critical-cancellation},
and the remainder supplies the second. Both terms tend to zero
whenever $\varepsilon\to0$ and $\rho/d\to0$.
\end{proof}

The finite coefficient filters also have quantitative zero limits.
Here $\mathcal A_{\boldsymbol\zeta}^{(\rho)}$ denotes the filter
in~\eqref{eq:filter-A}, with its shape dependence displayed, and
$\Gamma_\tau^{[\rho]}$ denotes the two-radius expression
\eqref{eq:Gamma-two-scale} with the complex parameter $\tau$.
Equations~\eqref{eq:mixed-after-critical-cancellation},
\eqref{eq:filter-A-error}, and~\eqref{eq:Gamma-two-scale} imply
\begin{equation}\label{eq:critical-filter-zero-rates}
 \begin{aligned}
 \|\rho^{-s}B_\rho\|_{d,*}
   &\le Cd^{-y}(\rho/d)^{91/240},\\
 \|\mathcal A_{\boldsymbol\zeta}^{(\rho)}\|_{d,*}
   &\le C_Kd^{-y}(\rho/d)^{91/240},\\
 \|\Gamma_\tau^{[\rho]}\|_{d,*}
   &\le Cq_{|\tau|}d^{-y}(\rho/d)^{91/240}.
 \end{aligned}
\end{equation}
Here the triple estimate is uniform for
$\boldsymbol\zeta\in K$, with $K$ a compact set of nondegenerate
shapes, and the nested estimate is uniform for
$0<|\tau|<\varepsilon_0$. At positive radii these symbols denote
their finite compensated sources; the bounds quantify
their contributions under bounded substitution.

\section{Coefficient extraction for four inputs}
\label{sec:four-input}

Four nearby density marks can initially belong to four different odd
clusters. As we explore outward, some clusters merge and the number of
odd clusters falls. Keeping four of them distinct across a large
annulus requires eight alternating arms, so these histories become
rare enough that we can sum their contributions. Once only zero or two
odd clusters remain, the propagation estimates of Paper~III identify
the vacuum, logarithmic, and scalar coefficients. We combine these
two observations to construct one extraction map for all four-input
calculations.

\begin{definition}[Regular packets and odd blocks]
\label{def:regular-packet}
A regular packet at scale $r$ is a finite signed linear
combination of the finite-mesh sources of Section~\ref{def:rows},
specified by finitely many separated point marks, smooth positive-scale
cuts, disjoint macroscopic boundary arcs when present, and finitely
many connection or nonconnection decisions among the marked
components. Independent unmarked fillings used in a
subtraction are included as independent factors. Point-normalized terms
require each root to carry an open arm to its own fixed disk, with
these disks disjoint. A family at varying $r$ is obtained by dilating
and translating a fixed such template, with its displayed dimensional
normalization. This is the regular test class of
\cite[Lemmas~5.9--5.10]{PaperIII}.

We take the local seminorm $\|S\|_{\mathrm{loc},*}$ at a buffered
cut whose radius is comparable to $r$, after the displayed
normalization. The comparison factors and buffer widths are fixed
throughout a protected family. At an outer cut of scale $D$, the same
symbol $S$ denotes the row propagated to that cut by fresh filling.

A live open equivalence class is an \emph{odd block} when it carries
an odd number of density signs. A record is \emph{neutral} when all
its blocks have even parity, and \emph{charged} when exactly two
blocks are odd. Both kinds of record include every even block and its wiring. The space $\mathcal S_4$ is the completion, modulo zero upper
seminorm, of regular packets with even total parity and at most four
odd blocks. We write $\mathcal S_{02}$ for the closed subspace
generated by neutral and charged packets. The quotient and completion
are taken for the row families of Section~\ref{def:rows}.
\end{definition}

Finite-mesh kernel bounds are uniform over the stated range of cuts. In the completed norm we take the mesh upper limit at fixed radii. The constants are independent of the source scale and may depend on the fixed protection ratios and the stated positive exponents. The outer cut is separated from the
source cut by the prescribed buffer; fixed changes between these cuts
are included in the kernel notation.

\begin{proposition}[Extraction with zero or two odd blocks]
\label{prop:02-extraction}
There is a bounded linear map $\Pi_{02}S=(v(S),a(S),b(S))$ on
$\mathcal S_{02}$ such that
\begin{align}
|v(S)|+|a(S)|+|b(S)|&\le C\|S\|_{\mathrm{loc},*},\label{eq:02-bound}\\
\|S-v(S)\mathbf1-r^y[a(S)L_r+b(S)E^\circ]\|_{D,*}
 &\le C\|S\|_{\mathrm{loc},*}
 (r/D)^{y+\delta}[1+\log(D/r)]\label{eq:02-remainder}
\end{align}
for every fixed $0<\delta<\min\{\delta_C,\delta_E\}$, where
$\delta_C,\delta_E$ are the charged and neutral propagation gaps in
\cite[Theorem~5.6]{PaperIII}. The vacuum coefficient is the eventual
parity-completion value.
\end{proposition}

\begin{proof}
We first work at one mesh, omitting its superscript. Write $S=(n,c)$
for the neutral and charged rows. Let $w_r$ be the column whose value
on a charged record is the probability that its two odd blocks
eventually merge under fresh exterior filling. Since a disappearing
odd block contributes zero, the full vacuum value is
\[
v(S)=n\mathbf1+c w_r.
\]
Here $n\mathbf1$ is the total neutral mass, while $cw_r$ is the
contribution from charged configurations whose two odd blocks merge
during exterior filling.

Let $P_{r,R}$ be the neutral propagation kernel, and let $Q_{r,R}$
propagate charged records while the two odd blocks survive separately.
The former is stochastic and the latter is sub-Markov: its entries
are nonnegative and its row sums are at most one. On the subspace
$V_r^{0,*}$ of neutral signed rows $v$ with $v\mathbf1=0$,
\cite[Theorem~5.6, (5.28)--(5.32)]{PaperIII} provides
\[
\lambda(r,R)^{-1}Q_{r,R}
 =h_r\otimes\nu_R+O((r/R)^{\delta_C}),\qquad
\lambda(r,R)^{-1}P_{r,R}|_{V_r^{0,*}}
 =\ell_r\otimes e_R+O((r/R)^{\delta_E}).
\]
These are variation-operator-norm estimates. The positive scalar
$\lambda(r,R)$ is the finite-mesh four-arm ratio $\lambda^a(r,R)$ of \cite[(5.27)]{PaperIII} and tends
to $(r/R)^y$ when the mesh is removed. The columns $h_r,\ell_r$
are uniformly bounded linear functionals, while $\nu_R$ is the
charged reference row and $e_R$ is a neutral reference row of total
mass zero. Our tensor convention is
$v(h_r\otimes\nu_R)=(v h_r)\nu_R$. Their normalizations are
$\nu_rh_r=1$ and $e_r\ell_r=1$; the exact propagation rules in the
same theorem make these choices consistent across intermediate cuts.

To normalize the charged coefficient, use a disk cut of radius $r$
after the fixed source buffer. In the notation of
\cite[(5.50)--(5.54)]{PaperIII}, $\phi_r^a$ is the normalized
two-density test at $-2r,2r$ relative to the center,
$t_r^a=e_r^a(\phi_r^a)$ and
$A_r=2^{-5/12}C_\circ r^{-y}$. Write
\[
 D_r^a=\frac{r^y A_r}{t_r^a}.
\]
The detector satisfies $0<c_0\le t_r^a\le C_0$. In the
reference row for $L_r$ every term except the surviving marked
tail is neutral. The charged part of that tail is
$b_\Phi A_r\nu_r^a/t_r^a$
\cite[(5.59), (5.78)--(5.79)]{PaperIII}. Since $\nu_r^a h_r^a=1$,
the $h_r^a$ coefficient of the charged part of $r^yL_r$ in this
representative is $b_\Phi D_r^a$. By \cite[(5.81)]{PaperIII}, $\kappa=b_\Phi\chi>0$ with $b_\Phi\ge0$ and
finite $\chi$, hence $b_\Phi>0$. In particular
\[
  b_\Phi D_r^a
    \ge b_\Phi\,2^{-5/12}C_\circ/C_0>0.
\]
The lower bound is independent of $r$ and of the direction of the pair.
At a cut $d$ comparable to $r$ the right side acquires the factor
$(r/d)^y$, bounded below on the chosen family. The alignment errors
vanish with the mesh removed at fixed regulator and then with the
pair regulator sent to zero. At every truncation the finite reference rows of \cite[(5.78)]{PaperIII} have this same charged part, and \cite[(5.79)]{PaperIII} gives the error in the local norm.
These comparisons are uniform on the separated compact families
of \cite[Lemma~5.10]{PaperIII}.

At this mesh set $c_L^a(S)=(c h_r^a)/(b_\Phi D_r^a)$
and subtract $v(S)\mathbf1+r^yc_L^a(S)L_r$, using the reference
representative. Its vacuum is preserved because the marked tail has
the compensating neutral term in (5.60) of \cite{PaperIII}.
The bounded column and the displayed lower bound give
$|c_L^a(S)|\le C\|S\|_{\rm var}$ at the cut. We suppress the mesh index on the following kernels, rows, and columns.
The remaining charged row
$c_\perp$ satisfies $c_\perp h_r=0$, so charged propagation yields
\[
\|c_\perp Q_{r,2^jr}\|
 \le C\lambda(r,2^jr)2^{-j\delta_C}\|S\|_{\mathrm{loc},*}.
\]

Write the entire residual as $R=(n_0,c_\perp)$. Its eventual vacuum
value is zero, which means
$n_0\mathbf1+c_\perp w_r=0$. To apply neutral mixing, we must
center each neutral contribution by this eventual value. Let $\mu_t$
be the neutral probability row of a fresh unmarked filling at radius
$t$, and let $B_{s,t}$ record the merger of the two odd blocks between
the cuts $s,t$. Then
\[
 \mathsf K_{s,t}=
 \begin{pmatrix}P_{s,t}&0\\ B_{s,t}&Q_{s,t}\end{pmatrix},
 \qquad
 \widehat B_{s,t}=B_{s,t}-(B_{s,t}\mathbf1)\otimes\mu_t
\]
are respectively the full propagation kernel and its centered
conversion term. Here
$(u\otimes\mu_t)(i,j)=u(i)\mu_t(j)$. Define the embedding
$\iota v=(v,0)$ and the compensated charged-tail map
\[
 \mathsf T_t(v)=(-[v w_t]\mu_t,v),\qquad
 \|\mathsf T_t(v)\|\le2\|v\|.
\]
The estimate follows from $0\le w_t\le1$ and $\mu_t\mathbf1=1$.

Fresh filling satisfies $\mu_rP_{r,D}=\mu_D$, while decomposing
the eventual merger at the cut $D$ gives
$w_r=B_{r,D}\mathbf1+Q_{r,D}w_D$. Substituting these two identities
and $n_0\mathbf1+c_\perp w_r=0$ proves
\begin{equation}\label{eq:02-compensated-decomposition}
 \begin{split}
 R\mathsf K_{r,D}
 ={}&\iota\!\left[
 (n_0-(n_0\mathbf1)\mu_r)P_{r,D}
                  +c_\perp\widehat B_{r,D}\right]\\
 &+\mathsf T_D(c_\perp Q_{r,D}).
 \end{split}
\end{equation}
This is the centered finite-kernel identity of
\cite[(5.11)--(5.16) and (5.60)--(5.61)]{PaperIII}. Its initial
neutral row and every centered conversion increment have total mass
zero, so all their subsequent neutral propagations belong to the
domain $V^{0,*}$ of the mixing estimate. The last term is controlled
by charged decay together with its bounded neutral compensation.

Put $s_j=2^jr$. By neutral harmonicity, the native neutral coefficient at
the original cut is $(n_0-(n_0\mathbf1)\mu_r)\ell_r+\sum_{j\ge0}\Delta_j$,
where
\[
 \Delta_j=\frac{c_\perp Q_{r,s_j}\widehat B_{s_j,s_{j+1}}\ell_{s_{j+1}}}
                  {\lambda(r,s_{j+1})}.
\]
On each ratio-two collar, \cite[(5.15)]{PaperIII} gives
$\|\widehat B_{s_j,s_{j+1}}\|_{1\to1}\le2$, while
\cite[(5.27)]{PaperIII} and fixed-ratio arm separation give
$\lambda(s_j,s_{j+1})\asymp\alpha_4^a(s_j,2s_j)\ge c>0$ uniformly for
$s_j\ge C_0a$. In the denominator of $\Delta_j$, write
$\lambda(r,s_{j+1})=\lambda(r,s_j)\lambda(s_j,s_{j+1})$.
The charged decay estimate above cancels the first factor.
The collar bounds and the uniform bound on $\ell_{s_{j+1}}$ then give
$|\Delta_j|\le C2^{-j\delta_C}\|S\|_{\mathrm{loc},*}$.
In this normalization the coefficient of $r^yE^\circ$ is $D_r^a$, since the scalar reference is $A_re_r^a/t_r^a$ and $e_r^a\ell_r^a=1$ by \cite[(5.30), (5.52)]{PaperIII}. Dividing the absolutely convergent sum by $D_r^a$ defines $c_E^a(S)$ in the disk normalization. This divisor is bounded above and below on the same family. Together with the vacuum and charged estimates this gives \eqref{eq:02-bound} after passage to the limit.

Let $N=\lfloor\log_2(D/r)\rfloor$. For $s_j<D$ put $t_j=\min(s_{j+1},D)$, so the last collar may have ratio less than two. The charged and neutral residuals on either side of $[s_j,t_j]$ give factors bounded by $C2^{-j\delta_C}$ and $C2^{-(N-j)\delta_E}$. The three propagation factors multiply to $\lambda(r,s_j)\lambda(s_j,t_j)\lambda(t_j,D)=\lambda(r,D)$, where $\lambda(D,D)=1$. The remainder from that collar is therefore bounded by
\[
 C\lambda(r,D)2^{-j\delta_C}2^{-(N-j)\delta_E}\|S\|_{\mathrm{loc},*}.
\]
The compensated charged endpoint and the omitted conversion tail have
the corresponding geometric bounds. For every
$0<\delta<\min\{\delta_C,\delta_E\}$,
\[
\sum_{j=0}^N2^{-j\delta_C}2^{-(N-j)\delta_E}
 \le C_\delta2^{-N\delta}.
\]
At fixed $r,D$ the common factor $\lambda^a(r,D)$ tends to $(r/D)^y$ by \cite[(5.27)]{PaperIII}. Changing the logarithmic reference from the final scale to $r$ costs at most $C(1+N)$, giving \eqref{eq:02-remainder} in the mesh-upper-limit norm.

For a regular packet, $c_L^a(S)$ converges to the coefficient $a(S)$ by the charged calibration in \cite[Lemma~5.10 and (5.56)]{PaperIII}. For a neutral increment $u_s$ at a fixed collar endpoint $s$, the cut ratio in \cite[(5.54)]{PaperIII} gives
\[
 \frac{u_s\ell_s^a}{\lambda^a(r,s)D_r^a}
   =(s/r)^y\,\frac{u_s\ell_s^a}{D_s^a}\,(1+o(1)).
\]
The last normalized pairing has a mesh limit by the neutral part of the same lemma: the finite collar history specifies survival, first merger and its independent reset, all among the tests of \cite[Lemma~5.9]{PaperIII}. For a limiting $L_r$ in the subtraction, first use its compensated pair at fixed positive separation. The finite-history calculation then applies directly. The error on sending the separation to zero is bounded by its local norm error times the uniform column and inverse bounds above, for each fixed finite sum. Thus each finite portion has a limit in the disk normalization. The uniform geometric tail bound gives the full limit $b(S)=\lim_{a\downarrow0}c_E^a(S)$. Boundedness makes the resulting
linear map well defined on the zero-seminorm quotient and extends it
uniquely to $\mathcal S_{02}$.
\end{proof}

\begin{lemma}[Four-block survival]\label{lem:eight-arm}
Let $Q^{(4)}_{r,R}$ be the unconditioned fresh-collar kernel restricted to
histories in which four incoming odd blocks remain distinct at the outer cut.
For every $\tau<21/4$ there is a constant $C_\tau$ such that, in the
mesh-upper-limit convention,
\begin{equation}\label{eq:four-survival}
\|Q^{(4)}_{r,R}\|_{1\to1}\le C_\tau(r/R)^\tau.
\end{equation}
The estimate is uniform in the incoming record, including extra even
blocks and their prescribed identifications.
\end{lemma}

\begin{proof}
Fix the incoming record before sampling the buffered collar. If two
surviving odd blocks used the same open through-component of that
collar, they would merge. Four distinct survivors therefore require
four distinct open through-components. Planarity places a dual closed
separator between consecutive through-components, so eight alternating
arms cross a buffered subannulus. Since this event depends only on
fresh collar cells, its probability bounds every row sum of
$Q^{(4)}_{r,R}$. The eight-arm exponent is
$(8^2-1)/12=21/4$; the arm theorem and its extension estimates
\cite[Theorem~4]{SW} yield every smaller power in
\eqref{eq:four-survival}. A positive kernel has variation-operator
norm equal to its largest row sum, completing the proof.
\end{proof}

\begin{theorem}[Bounded common four-input extraction]\label{thm:Pi4}
There is a bounded linear map
\[
\Pi_4:\mathcal S_4\longrightarrow\mathbb C^3,
\qquad \Pi_4S=(v(S),a(S),b(S)),
\]
extending $\Pi_{02}$. For fixed exponents
\[
y<\tau<21/4,\qquad
0<\eta_4<\min\{\delta_C,\delta_E,\tau-y,1\},
\]
with $\eta_4$ reduced if necessary, it satisfies
\begin{align}
|\Pi_4S|&\le C\|S\|_{\mathrm{loc},*},\label{eq:Pi4-bound}\\
\left\|S-v(S)\mathbf1-r^y[a(S)L_r+b(S)E^\circ]\right\|_{D,*}
 &\le C\|S\|_{\mathrm{loc},*}
 (r/D)^{y+\eta_4}[1+\log(D/r)].\label{eq:Pi4-35}
\end{align}
Here $|\cdot|$ is the sum of the absolute values of the three
coordinates. The same constants apply to differences of regulated
packets in the stated domain.
\end{theorem}

\begin{proof}
Consider first a regular packet supported on records with exactly four
odd blocks and norm at most $M$. Explore successive fresh buffered
collars and let $S_j$ be its row at the first entrance into the
zero-or-two-odd sector, at scale $r_j=2^jr$. Losing an odd component
kills the contribution; all other exits from the four-odd sector occur
through mergers. By Lemma~\ref{lem:eight-arm},
$\|S_j\|\le C_\tau M2^{-j\tau}$, and the mass that stays in the
four-odd sector forever is zero.

Apply Proposition~\ref{prop:02-extraction} to each $S_j$. If its
nonvacuum coefficients at reference length $r_j$ are $a_j,b_j$,
then their contributions at reference length $r$ are
\[
2^{jy}a_j,\qquad
2^{jy}[b_j-\kappa j\log2\,a_j],
\]
because $L_{r_j}=L_r-\kappa j\log2\,E^\circ$. The decay of the
first-entry row implies
\begin{equation}\label{eq:four-coefficient-sum}
2^{jy}(|a_j|+|b_j|+j|a_j|)
 \le CM(1+j)2^{-j(\tau-y)}.
\end{equation}
Since $\tau>y$, both coefficient series converge absolutely.
Their sums, together with the eventual vacuum value, define
$\Pi_4S$ and prove~\eqref{eq:Pi4-bound}.

For an entrance scale $r_j<D$, the lower-sector remainder is at most
\[
CM2^{-j\tau}(r_j/D)^{y+\eta_4}[1+\log(D/r_j)].
\]
Its sum has the bound in~\eqref{eq:Pi4-35}, because
$\tau-y-\eta_4>0$. The row still carrying four odd blocks at $D$
has norm $O(M(r/D)^\tau)$. The omitted coefficient tail is controlled
by~\eqref{eq:four-coefficient-sum}; we estimate
$a_jL_{r_j}+b_jE^\circ$ at its own reference scale before changing
coordinates, so its logarithmic term is governed by the same summable
bound. These three contributions prove~\eqref{eq:Pi4-35}.

First restrict the sum to finitely many fixed-scale entrance windows.
Their connection and nonconnection decisions, together with the
calibrating probes, belong to the regular history class of
\cite[Lemmas~5.9--5.10]{PaperIII}. Their coefficients consequently
have continuum limits. The uniform tail estimate removes the window
cutoff. Linearity then includes signed sums and the zero-or-two-odd
sector, and boundedness extends the map to $\mathcal S_4$.
\end{proof}

\begin{corollary}[Mixed products]\label{rem:mixed-domain}
Products on disjoint source disks of two compensated $L$ approximants, finite pairs
$Q$, or pair remainders $R$ belong to $\mathcal S_4$. The same
is true of a triple filter from Proposition~\ref{prop:triple-filters}
glued to a fourth density. Hence the common extraction applies to
every mixed term of the balanced pairing, including $R_1R_2$, and to
each extracted triple coefficient followed by a fourth density.
\end{corollary}

\begin{proof}
Each pair packet has zero or two odd blocks, so a product of two has
at most four. A triple filter is a signed sum of three-density
sources; gluing one more density again leaves at most four odd blocks.
Their compensated limits remain in $\mathcal S_4$ by its definition
as a closed source space.
\end{proof}

\subsection{Gluing and substitution}
\label{subsec:bounded-gluing}

To use the extraction in a fusion tree, we place each smaller source
inside a region separated from its neighbors. Fresh filling of the
space between those regions is a bounded operation, so replacing
one source by a norm approximation changes the parent row by its
local approximation error.

\begin{definition}[Protected chart]\label{def:protected-chart}
A binary fusion tree is a full parenthesization of the ordered inputs;
each internal vertex combines its two children. A protected binary
chart assigns source domains to its vertices. Sibling domains are
disjoint, their closures lie in the parent domain, and a positive
buffer separates every source support from its completion cuts.
Auxiliary centers introduced by an expansion are part of the source
supports. A tree is admissible for a configuration when such a chart
exists, and an overlap consists of configurations admitting both
charts under comparison. A protected compact of charts has uniform
positive lower bounds on these separations and cut radii after
division by the parent scale. It can be covered by finitely many
patches on which the cuts stay fixed while the marked points move.
\end{definition}

In the following lemma, starred norms are taken on the corresponding
child and parent cuts of the chart, after their dimensional normalizations.

\begin{lemma}[Bounded gluing and substitution]\label{lem:substitution}
For two child domains in such a chart, let $\mathfrak G(A,B)$ be
the row obtained by filling their complement in the parent domain with
fresh percolation and applying the parity-completion rule. It extends
to a bounded bilinear map on the local completions. If
\[
\|A_\epsilon-A\|_*\le e_A(\epsilon),\qquad
\|B_\delta-B\|_*\le e_B(\delta),
\]
and the packets and their limits have normalized norms at most
$M_A,M_B$, then
\begin{equation}\label{eq:substitution}
\|\mathfrak G(A_\epsilon,B_\delta)-\mathfrak G(A,B)\|_*
 \le C_K[M_Be_A(\epsilon)+M_Ae_B(\delta)].
\end{equation}
When the outputs belong to $\mathcal S_4$, the same bound holds after
applying $\Pi_4$.
\end{lemma}

\begin{proof}
At mesh $a$, gluing has the form $(\mu\otimes\nu)K^a$, where $K^a$
is the fresh-filling sub-Markov kernel from the child records to the
parent record. An odd disappearing component contributes zero, while
the kernel carries the parity of each surviving class. Thus $|K^af|\le1$ whenever
$|f|\le1$, and
\[
\|(\mu\otimes\nu)K^a\|_{\mathrm{var}}
 \le\|\mu\|_{\mathrm{var}}\|\nu\|_{\mathrm{var}}.
\]
Expand the difference of the two glued sources as
\[
\mathfrak G(A_\epsilon-A,B_\delta)
 +\mathfrak G(A,B_\delta-B).
\]
The product bound proves~\eqref{eq:substitution} at one mesh, and
common upper limits prove it for the row families. It also shows that
gluing a zero-seminorm row to a bounded row produces a zero-seminorm
output, so the map descends to the quotient and extends continuously
to the completion. Applying~\eqref{eq:Pi4-bound} proves the last
assertion. The constant $C_K$ depends on the fixed ratios between
the child and parent scales.
\end{proof}

For a field of dimension $\Delta$, its normalized input at parent
scale $r$ is $r^\Delta X$. For a logarithmic field we use its
compensated approximant. On a chart compact, changing the reference
scale uses the identity
\begin{equation}\label{eq:reference-coordinates}
(\lambda r)^y(\widetilde a L_{\lambda r}+\widetilde bE^\circ)
 =r^y\{\lambda^y\widetilde aL_r
 +\lambda^y[\widetilde b-\kappa\log\lambda\,\widetilde a]E^\circ\}.
\end{equation}
Both $\lambda$ and its inverse are bounded on that compact, so this
coordinate change preserves the substitution estimate for the compensated packet.

\section{Even coefficient maps and the logarithmic null defect}
\label{sec:mixed-maps}

When two even fields approach one another, the extraction of
Section~\ref{sec:four-input} distinguishes their vacuum contribution
from the coefficients of $L_r$ and $E^\circ$. We compute these
coefficients from separated two- and three-point functions. We then
apply the scalar null operator to $L_\ell$ and identify the nonzero
term produced by its logarithmic Ward action.

We use the fixed-shape stress rows of
\cite[Theorem~9.1 and equation~(9.8)]{PaperI}, on the mixed testing
class of Proposition~\ref{thm:predecessor-framework}. For a local insertion
$X(z)$, define its Ward mode by a fixed contour separated from the other insertions
\cite[Appendix~A.3, equation~(A.13)]{PaperI}:
\[
 L_nX(z)=\frac{1}{2\pi i}\oint(w-z)^{n+1}T(w)X(z)\,dw,
 \qquad n\in\mathbb Z.
\]
The conjugate contour defines $\bar L_n$. These expressions are
completed correlations with the source regulators removed while the
contours remain separated. An insertion is primary of weights
$(h,\bar h)$ on this testing class when
$L_0X=hX$, $\bar L_0X=\bar hX$, and
$L_nX=\bar L_nX=0$ for $n>0$. For a scalar primary of weights
$(h,h)$ we write $X(\infty)$ for the correlation limit of
$R^{4h}X(R)$ as $R\to\infty$ along the positive real axis.

\subsection{The even two-field table}
\label{subsec:even-table}

The scalar response and the logarithmic field have the low-point
normalization of \cite[Proposition~6.3 and equations~(5.85)--(5.86)]{PaperIII}:
\begin{align}
\langle E^\circ(z)E^\circ(w)\rangle&=0,\\
\langle L_\ell(z)E^\circ(w)\rangle&=C_\circ|z-w|^{-2y},\\
\langle L_{\ell_1}(z)L_{\ell_2}(w)\rangle
 &=|z-w|^{-2y}
 [C_{LL}+\kappa C_\circ\log(|z-w|^2/(\ell_1\ell_2))].
 \label{eq:low-even-pairings}
\end{align}
We obtain the last formula at unequal reference lengths by applying
\eqref{eq:Lscale} to the equal-length formula. In particular, the
constant $C_{LL}$ is fixed by the pair prescription of
Section~\ref{def:fields}.

\begin{proposition}[Three-point functions of the even fields]
\label{prop:ELL-vanishing}
For the separated sources of Proposition~\ref{thm:predecessor-framework},
\begin{equation}\label{eq:ELL-zero}
\langle E^\circ E^\circ E^\circ\rangle
 =\langle E^\circ E^\circ L\rangle
 =\langle E^\circ LL\rangle=0
\end{equation}
at distinct points. There is a real constant $C_{LLL}$ such that
\begin{equation}\label{eq:LLL-form}
\langle L_{\ell_1}(z_1)L_{\ell_2}(z_2)L_{\ell_3}(z_3)\rangle
 =\frac{C_{LLL}}{|z_1-z_2|^y|z_1-z_3|^y|z_2-z_3|^y}.
\end{equation}
This constant is independent of the reference lengths and invariant
under $L\mapsto L+cE^\circ$.
\end{proposition}

\begin{proof}
Put $h=y/2=5/8$. We first apply
$(L_{-2}-\frac23L_{-1}^2)E^\circ=0$ to the scalar insertion at $z$
in $\langle E^\circ(\infty)E^\circ(z)E^\circ(0)\rangle$.
The primary three-point form has holomorphic factor $z^{-h}$,
and the null operator multiplies its coefficient by
\[
 2h-\frac23h(h+1)=\frac{55}{96}.
\]
Since this number is nonzero, the three-scalar correlation vanishes.

In a correlation with two scalars and one logarithmic insertion,
every inhomogeneous Ward term replaces $L$ by $E^\circ$ and is
therefore a three-scalar correlation. These terms have just been
shown to vanish, so the correlation obeys the same primary
three-point equations. Applying the null identity at either scalar
insertion forces its coefficient to vanish. For one scalar and two
logarithmic insertions, each Ward replacement is now a correlation
with two scalars and one logarithmic insertion; repeating the
argument proves the last equality in \eqref{eq:ELL-zero}.

All Ward replacement terms in the three-logarithm correlation thus
vanish as well. Its M\"obius covariance determines
\eqref{eq:LLL-form}, and the real lattice prescription makes its
coefficient real. Finally, changing any reference length or replacing
$L$ by $L+cE^\circ$ adds only correlations listed in
\eqref{eq:ELL-zero}, proving both invariance statements.
\end{proof}

Let $m_1,m_2$ be distinct normalized centers and put
$b=|m_2-m_1|$. For $X,Y\in\{E^\circ,L\}$, we write $X_r=E^\circ$
when $X=E^\circ$ and $X_r=L_r$ when $X=L$, and similarly for $Y_r$.
Applying $\Pi_4$ to
$r^{2y}X_r(z+rm_1)Y_r(z+rm_2)$, we obtain the following coordinates
in the ordered basis $(\mathbf1,r^yL_r,r^yE^\circ)$:
\begin{center}
\begin{tabular}{c c c c}
\toprule
Inputs & Vacuum & $L_r$ coefficient & $E^\circ$ coefficient\\
\midrule
$E^\circ E^\circ$ & $0$ & $0$ & $0$\\
$E^\circ L$ & $C_\circ b^{-2y}$ & $0$ & $0$\\
$LE^\circ$ & $C_\circ b^{-2y}$ & $0$ & $0$\\
$LL$ & $b^{-2y}[C_{LL}+2\kappa C_\circ\log b]$
 & $0$ & $(C_{LLL}/C_\circ)b^{-y}$\\
\bottomrule
\end{tabular}
\end{center}
We read the vacuum coefficients directly from
\eqref{eq:low-even-pairings}. To determine the next coefficient,
pair the source with a distant $E^\circ$: its nonzero pairing with
$L$ detects the $L_r$ term, while every required three-point
function vanishes by \eqref{eq:ELL-zero}. The $L_r$ coefficient is
therefore zero in each row. A distant $L$ then detects the scalar
coefficient through $\langle E^\circ L\rangle$; only the
three-logarithm function contributes, producing the last entry of
the table. The remainder estimate in Theorem~\ref{thm:Pi4} makes
these detector limits converge. The entries describe the three
coordinates of the extraction.

The remaining constant has a direct separated expression,
\begin{equation}\label{eq:LLL-detector}
C_{LLL}=2^y\langle L_1(0)L_1(1)L_1(2)\rangle.
\end{equation}
Approximating the three logarithmic fields by compensated pairs
with radii $\epsilon_0,\epsilon_1,\epsilon_2$ changes the right
side by at most $C\sum_jq_{\epsilon_j}$. Indeed, we telescope
the three products and apply Lemma~\ref{lem:substitution} to each
changed factor. Thus \eqref{eq:LLL-detector} also specifies a
convergent lattice approximation for $C_{LLL}$.

\subsection{The logarithmic null defect}
\label{subsec:L-null-defect}

The logarithmic Ward action of
\cite[Theorem~6.1, equation~(6.2)]{PaperIII} reads
\[
L_0L_\ell=\frac58L_\ell-\frac\kappa2E^\circ,
\qquad L_nL_\ell=0\quad(n>0).
\]
We define its holomorphic level-two null defect by
\[
 \mathcal N_L=(L_{-2}-\tfrac23L_{-1}^2)L_\ell.
\]
Because the same operator annihilates $E^\circ$, equation
\eqref{eq:Lscale} makes $\mathcal N_L$ independent of $\ell$.

The mixed Ward hierarchy includes a separated stress slot with its
double and simple poles. We may therefore perform the fixed-contour
calculation of \cite[Appendix~A.3, equations~(A.11)--(A.14)]{PaperI}
on the present testing class. After subtracting the two contour
orders, integration by parts produces the weight
$(m-n)(w-z)^{m+n+1}$; the stress hierarchy has no central
fourth-order term. Consequently,
\[
 [L_m,L_n]=(m-n)L_{m+n},\qquad m,n\in\mathbb Z.
\]
Throughout this calculation we keep the nested contours fixed and
separated, so Proposition~\ref{thm:predecessor-framework} permits the
source regulators to be removed before the contour integrals are
evaluated.

Using the commutator and the logarithmic $L_0$ action, we obtain
\begin{equation}\label{eq:L-null-defect}
L_1\mathcal N_L=\frac{4\kappa}{3}L_{-1}E^\circ,
\qquad L_2\mathcal N_L=0.
\end{equation}
Indeed, $[L_1,L_{-2}]=3L_{-1}$ and
$[L_1,L_{-1}^2]=2L_0L_{-1}+2L_{-1}L_0$.
The coefficient of $L_{-1}L_\ell$ cancels at weight $5/8$,
whereas the two logarithmic replacements leave
$4\kappa L_{-1}E^\circ/3$. Similarly,
$[L_2,L_{-2}]=4L_0$ and
$L_2L_{-1}^2L_\ell=6L_0L_\ell$ prove the second identity.
Applying the same null operator to
\eqref{eq:low-even-pairings}, including the Ward replacement at
the exterior logarithmic slot, yields
\begin{equation}\label{eq:L-null-detector}
\langle\mathcal N_L(z)L_\ell(w)\rangle
 =\frac56\kappa C_\circ(z-w)^{-2}|z-w|^{-5/2}.
\end{equation}
For the coefficient in \eqref{eq:L-null-detector}, write $t=z-w$, $G=|t|^{-5/2}$, $p=-5/4$ and $F=\langle L_\ell(z)L_\ell(w)\rangle$. Then $\partial_zF=t^{-1}(pF+\kappa C_\circ G)$. The exterior Ward double pole contributes $-\kappa C_\circ G/(2t^2)$ in addition to $5F/(8t^2)$. Combining this pole with $t^{-1}\partial_w F-\tfrac23\partial_z^2F$, the coefficient of $F/t^2$ is zero and that of $\kappa C_\circ G/t^2$ is $-\tfrac12-1-\tfrac23(2p-1)=\tfrac56$.

The coefficient is $\tfrac56 C_{\log}$. The disk calibration gives $C_\circ>0$ \cite[Theorem~4.4]{PaperII}, and the signed covariance lower bound gives $C_{\log}=\kappa C_\circ>0$ in this normalization \cite[Section~5.8, (5.81)]{PaperIII}. Thus this separated pairing detects $\mathcal N_L$.

\begin{proposition}[A density detector for the logarithmic null defect]
\label{prop:null-defect-density}
Put
\[
 \mathcal P(z;u,v)
 =\frac{|u-v|^{25/24}}{|z-u|^{5/4}|z-v|^{5/4}}.
\]
For distinct $z,u,v$, the logarithmic source satisfies
\begin{equation}\label{eq:null-defect-density-detector}
 \langle\mathcal N_L(z)\Phi(u)\Phi(v)\rangle
 =\kappa C_\circ\mathcal P(z;u,v)
 \left[\frac14\left(\frac1{(z-u)^2}
                          +\frac1{(z-v)^2}\right)
       +\frac1{3(z-u)(z-v)}\right].
\end{equation}
This expression is independent of the reference length and of
$C_{LL}$. The antiholomorphic formula is its complex conjugate.
\end{proposition}

\begin{proof}
We start from \cite[Proposition~6.3, equation~(6.14)]{PaperIII}:
\[
 \langle L_\ell(z)\Phi(u)\Phi(v)\rangle
 =\mathcal P(z;u,v)
 \left[C_{LL}+\kappa C_\circ
       \log\frac{|z-u||z-v|}{\ell|u-v|}\right].
\]
The contour defining the defect acts on this smooth function by
\[
 \sum_{w=u,v}\left[
    \frac{5}{96(z-w)^2}+\frac1{z-w}\partial_w\right]
       -\frac23\partial_z^2.
\]
It annihilates $\mathcal P$ by the scalar null identity, so only
derivatives of the logarithm and the cross terms from
$\partial_z^2$ remain. Using
\[
 \partial_z\log\mathcal P
 =-\frac58\left(\frac1{z-u}+\frac1{z-v}\right),
 \qquad
 \partial_z\log\frac{|z-u||z-v|}{\ell|u-v|}
 =\frac12\left(\frac1{z-u}+\frac1{z-v}\right),
\]
and differentiating also in $u,v$, we obtain the rational factor
in \eqref{eq:null-defect-density-detector}. Its coefficient is
$\kappa C_\circ$ because the constant term $C_{LL}$ was
annihilated with $\mathcal P$.
\end{proof}

\section{Compatibility of four-density fusions}
\label{sec:five-trees}

Four nearby density marks can be combined in five different orders.
We compare these calculations by treating the error at each
intermediate fusion as a local source. The resulting
correction can contribute to the next fusion, so we prove convergence
of the retained and remainder terms separately before identifying
their common sum.

\begin{definition}[Four-input source and coefficient vector]
\label{def:four-source}
For four distinct normalized points
$\boldsymbol\zeta=(\zeta_1,\zeta_2,\zeta_3,\zeta_4)$ put
\[
F_{\boldsymbol\zeta,r}(z)
 =r^{4x}\prod_{j=1}^4\Phi(z+r\zeta_j),\qquad
\mathbf C(\boldsymbol\zeta)=(V,A,B)(\boldsymbol\zeta)
 =\Pi_4F_{\boldsymbol\zeta,r}.
\]
We express the coefficients at the root of each fusion tree in the
common coordinate system
$(\mathbf1,r^yL_r(z),r^yE^\circ(z))$.
\end{definition}

Theorem~\ref{thm:Pi4} yields, uniformly on compact sets of
noncolliding shapes,
\begin{equation}\label{eq:common-four-expansion}
F_{\boldsymbol\zeta,r}
 =V(\boldsymbol\zeta)\mathbf1
  +r^y[A(\boldsymbol\zeta)L_r+B(\boldsymbol\zeta)E^\circ]
  +\mathcal E_{\boldsymbol\zeta,r},
\quad
\|\mathcal E_{\boldsymbol\zeta,r}\|_{D,*}
 \le C_K(r/D)^{y+\eta_4}[1+\log(D/r)].
\end{equation}
Here $D$ is the outer observation scale and $K$ is the compact shape
set. The calibration used in Theorem~\ref{thm:Pi4} is invariant
under dilation, so the coefficients depend on the normalized shape
and are independent of $r$.

\subsection{The balanced pairing}
\label{subsec:balanced-chart}

We first combine marks $1,2$ and marks $3,4$. This balanced pairing
makes the contribution of the pair remainders explicit. Set
\[
\delta_1=\zeta_1-\zeta_2,\quad
\delta_2=\zeta_3-\zeta_4,\quad a_i=|\delta_i|,
\quad m_1=\tfrac12(\zeta_1+\zeta_2),\quad
m_2=\tfrac12(\zeta_3+\zeta_4),\quad b=|m_2-m_1|.
\]
We work on a protected chart where the auxiliary midpoint insertions
are separated from the other sources. For example, uniform separation
of
$\{\zeta_1,\zeta_2,m_1,\zeta_3,\zeta_4,m_2\}$, together with
protected sibling cuts, ensures that every expanded product is defined.
Put $u_i=a_i^{-2x}$, $v_i=a_i^k$ and
$\lambda_i=\kappa\log(1/a_i)$. At center $z+rm_i$, write
\[
Z_i=L_r+\lambda_iE^\circ+R_{r\delta_i},\qquad
Z_i^0=L_r+\lambda_iE^\circ.
\]
Thus $Z_i=Q_{r\delta_i}(z+rm_i)$ by the exact pair identity of
Section~\ref{sec:nested-scalar}. Applying that identity to both
pairs yields
\begin{equation}\label{eq:balanced-exact}
F_{\boldsymbol\zeta,r}
 =u_1u_2\mathbf1+r^y(u_1v_2Z_2+u_2v_1Z_1)
                 +r^{2y}v_1v_2 Z_1Z_2.
\end{equation}
Every product denotes gluing on the disjoint source disks of this chart.
We use $p$ as the label of this pairing in the coefficient subscripts
below. To read the one-field terms at $z$, integrate their center
derivatives along the displacement from $z$ to $z+rm_i$.
Lemma~\ref{lem:protected-ward-taylor} and the strong logarithmic
derivatives in Section~\ref{nestproof:uniform-pair} imply
\begin{align*}
 \|r^y[E^\circ(z+rm_i)-E^\circ(z)]\|_{D,*}
   &\le C_K(r/D)^{y+1},\\
 \|r^y[L_r(z+rm_i)-L_r(z)]\|_{D,*}
   &\le C_K(r/D)^{y+1}[1+\log(D/r)].
\end{align*}
Moving the center therefore contributes an additional factor $r/D$,
so the vacuum, logarithmic, and scalar coordinates are unchanged;
our choice $\eta_4<1$ absorbs this change into the remainder.
We evaluate the quadratic products at their two distinct midpoint
centers using the even table of Section~\ref{subsec:even-table}.
Applying that table
to the expression with $Z_i^0$ in place of $Z_i$ yields
\begin{align}
V_p^0&=u_1u_2+v_1v_2b^{-2y}
 [C_{LL}+\kappa C_\circ\log(b^2/(a_1a_2))],\label{eq:balanced-V}\\
A_p^0&=u_1v_2+u_2v_1,\label{eq:balanced-A}\\
B_p^0&=\lambda_2u_1v_2+\lambda_1u_2v_1
      +(C_{LLL}/C_\circ)v_1v_2b^{-y}.\label{eq:balanced-B}
\end{align}
Write $\mathbf C_p^0=(V_p^0,A_p^0,B_p^0)$. We define
$\mathbf H_p$ by applying $\Pi_4$ to the terms of
\eqref{eq:balanced-exact} that contain at least one pair remainder.
The single-remainder terms $r^yu_1v_2R_{r\delta_2}$ and
$r^yu_2v_1R_{r\delta_1}$ have zero extracted coefficient, because
the pair error estimate decays faster than the three selected modes at
a fixed outer cut. Consequently
\begin{equation}\label{eq:balanced-H}
\mathbf H_p=\Pi_4\left\{
r^{2y}v_1v_2[R_{r\delta_1}Z_2^0+Z_1^0R_{r\delta_2}
                         +R_{r\delta_1}R_{r\delta_2}]\right\}.
\end{equation}
We keep the two linear remainder terms at positive regulators and
remove them using this estimate. Linearity then proves
\begin{equation}\label{eq:balanced-coefficients}
\mathbf C=\mathbf C_p^0+\mathbf H_p.
\end{equation}
Formula~\eqref{eq:balanced-H} expresses the finite correction through
specified local source differences and bounded coefficient maps.

\subsection{Regulated pair and triple remainders}
\label{subsec:remainder-regulators}

An exact remainder preserves the original source while its scalar
part is being approximated. This lets us vary the regulator of each
compensated factor separately and control the resulting coefficient
maps by the same gluing estimate.

At a pair vertex let
$Q_i=Q_{r\delta_i}(z+rm_i)$ and $R_i=R_{r\delta_i}(z+rm_i)$.
Approximate $L_r$ by its compensated expression and $E^\circ$
by its scalar regulator, and set
\[
R_i^{\boldsymbol\epsilon}
 =Q_i-L_r^{(\epsilon_{L,i})}
                 -\lambda_i(E^\circ)^{(\epsilon_{E,i})}.
\]
All three sources have center $z+rm_i$, and the regulator parameters
are measured relative to the local scale. By definition,
$Q_i=L_r^{(\epsilon_{L,i})}
+\lambda_i(E^\circ)^{(\epsilon_{E,i})}+R_i^{\boldsymbol\epsilon}$.
The source estimates imply
\begin{equation}\label{eq:pair-regulator-error}
\|r^y(R_i^{\boldsymbol\epsilon}-R_i)\|_*
 \le C_K[q_{\epsilon_{L,i}}+\epsilon_{E,i}^{11/15}].
\end{equation}
Here $\lambda_i$ is bounded on the chart compact, and the logarithm
inside $L_r^{(\epsilon_{L,i})}$ is included in its compensated
estimate.

At a triple vertex, Theorem~\ref{thm:critical-vanishing} reduces the
scalar part to
\begin{equation}\label{eq:scalar-triple-retained}
\mathcal K_{\boldsymbol\zeta,\rho}(z)
 =\mathcal C(\boldsymbol\zeta)\Phi(z)
   +\rho^p b(\boldsymbol\zeta)\Psi(z).
\end{equation}
For each orientation $\phi$, its full remainder is
\begin{equation}\label{eq:full-triple-remainder}
\mathcal R^{\mathrm{full}}_{\boldsymbol\zeta,\rho,\phi}(z)
 =U_{\boldsymbol\zeta,\rho,\phi}(z)
     -\mathcal K_{\boldsymbol\zeta,\rho}(z).
\end{equation}
Angular averaging turns this expression into the scalar error of
\eqref{eq:AT0}, for which~\eqref{eq:AT2} supplies a small bound.
Before averaging, we keep all the other angular components,
including density displacements, in
$\mathcal R^{\mathrm{full}}$. Its needed estimate on a compact family of separated sources is the boundedness of the entire dimensionally
normalized packet, which follows by subtracting these bounded scalar
terms from the bounded original source.

At positive regulators, we use the three coefficient filters of
Proposition~\ref{prop:triple-filters}, with independent base radii
$\epsilon_C\rho,\epsilon_A\rho,\epsilon_P\rho$, and set
\[
 \mathcal K^{\boldsymbol\epsilon}
   =\mathcal C^{(\epsilon_C\rho)}
      +\rho^s\mathcal A^{(\epsilon_A\rho)}
      +\rho^p\mathcal P^{(\epsilon_P\rho)}.
\]
The middle term converges to zero at the rate in
\eqref{eq:filter-A-error}. We define its compensating remainder by
$\mathcal R^{\mathrm{full},\boldsymbol\epsilon}
=U-\mathcal K^{\boldsymbol\epsilon}$ on the same record.
The original source cancels when we compare the two remainders, so
\begin{equation}\label{eq:triple-regulator-error}
\bigl\|\rho^x(\mathcal R^{\mathrm{full},\boldsymbol\epsilon}
                    -\mathcal R^{\mathrm{full}})\bigr\|_*
 \le C_K\sum_\alpha e_\alpha(\epsilon_\alpha),
\end{equation}
at the common cut, comparable to $\rho$. The three rates
$e_\alpha$ are $\epsilon^{91/240}$, $\epsilon^{1/40}$ and
$\epsilon^{\eta_{\mathrm{tr}}}$ from
\eqref{eq:filter-A-error}, \eqref{eq:filter-P-error} and
\eqref{eq:filter-leading}, respectively. We therefore obtain
independent convergence of the full remainder at each fixed
nondegenerate shape. This argument uses the scalar coefficient
estimates on compact shape sets. The changes of center needed for
degenerating channels were treated separately in
Section~\ref{sec:nested-scalar}.

We apply the same subtraction at every internal vertex. If the
child sources have decompositions $P=A+R$ and $Q=B+S$, and $A_v$
is the scalar packet chosen at the parent vertex, define
\begin{equation}\label{eq:tree-recursion}
R_v=[\mathfrak G(A,B)-A_v]
       +\mathfrak G(R,B)+\mathfrak G(A,S)+\mathfrak G(R,S).
\end{equation}
Multilinearity gives $\mathfrak G(P,Q)=A_v+R_v$ at positive
regulators. Each of the five trees has finitely many terms, so
Lemma~\ref{lem:substitution} controls the recursion by a
finite sum of the individual errors.

\begin{theorem}[Separate coefficient limits and compatibility]
\label{thm:five-tree}
Use the scalar coefficient and remainder estimates
\eqref{eq:AT0}--\eqref{eq:AT2} of
Theorem~\ref{thm:scalar-triple-transfer} on compact sets
of nondegenerate shapes, and the common extraction of
Theorem~\ref{thm:Pi4}. For the five trees
\[
\begin{gathered}
T_1=(((12)3)4),\qquad T_2=((1(23))4),\qquad
T_3=(1((23)4)),\\
T_4=(1(2(34))),\qquad T_5=((12)(34)),
\end{gathered}
\]
use protected charts, compensated pair expressions, the
scalar triple packet~\eqref{eq:scalar-triple-retained}, its full
remainder~\eqref{eq:full-triple-remainder}, and the recursion
\eqref{eq:tree-recursion}. Express every root term in the common
root basis. The coefficient maps of the retained root terms and of
the remainder terms converge separately, uniformly on each compact overlap, as the regulator of each compensated packet
tends independently to zero. Denote their respective limits by
$\mathbf C_T^0$ and $\mathbf H_T$. For every admissible tree,
\begin{equation}\label{eq:five-tree-39}
\mathbf C_T^0(\boldsymbol\zeta)+\mathbf H_T(\boldsymbol\zeta)
 =\Pi_4F_{\boldsymbol\zeta,r}
 =\mathbf C(\boldsymbol\zeta).
\end{equation}
\end{theorem}

\begin{proof}
A pair packet and its remainder have zero or two odd blocks, so
gluing two such packets leaves at most four. A triple filter and
its full remainder are limits of signed combinations of
three-density sources; gluing either to the fourth density again
leaves at most four odd blocks. Since the full remainder includes
the angular components outside the scalar packet, these
terms reconstruct the original triple. Every root term consequently
belongs to the domain of $\Pi_4$, including the products of two
remainders in the balanced tree.

For a tree $T$, let $\mathcal I_T$ index its finitely many
regulated packet occurrences, and set
$E_T(\boldsymbol\epsilon)=\sum_{\alpha\in\mathcal I_T}
 e_\alpha(\epsilon_\alpha)$. Write
$S_{T,j}^{\boldsymbol\epsilon}$ for any scalar or remainder term produced at the root, and $S_{T,j}$ for its limit. All these
sources are expressed at the common parent scale. Replace the
packet occurrences one at a time in~\eqref{eq:tree-recursion}.
The other normalized factors remain bounded on the chart compact,
so Lemma~\ref{lem:substitution} and boundedness of $\Pi_4$ imply
\[
\sum_j\|S_{T,j}^{\boldsymbol\epsilon}-S_{T,j}\|_{\mathrm{loc},*}
 \le C_KE_T(\boldsymbol\epsilon),
\qquad
\sum_j|\Pi_4S_{T,j}^{\boldsymbol\epsilon}-\Pi_4S_{T,j}|
 \le C_KE_T(\boldsymbol\epsilon).
\]
This proves independent convergence of the individual root terms and
hence separate existence of the retained and remainder coefficient
maps.

We can now identify their sum. At a common mesh and positive
regulators, substituting every remainder from
\eqref{eq:tree-recursion} reconstructs the same four-density
source. When two charts use different internal cuts, propagate them
to a common outer cut. Both then integrate the same percolation
variables with the same final connectivity record, so their completed
sources agree. Remove the mesh at fixed positive regulators and then
use the preceding estimate to remove the packet regulators
independently. Applying the bounded linear map $\Pi_4$ proves
\eqref{eq:five-tree-39}.
\end{proof}

\subsection{Distant probes and coefficient compatibility}
\label{subsec:finite-readout}

We can read the three coefficients by placing a scalar or logarithmic
probe far from the four marks. For a source $S_r\in\mathcal S_4$
with normalized local norm at most $M$, write
$(v,a,b)=\Pi_4S_r$ and put $t=r/D$, where $D>0$ is the probe
distance. Define
\begin{align}
\widehat v&=\langle S_r\rangle,\label{eq:probe-v}\\
\widehat a&=\frac{D^{2y}}{C_\circ r^y}
                 \langle S_rE^\circ(z+D)\rangle,\label{eq:probe-a}\\
\widehat b&=\frac{D^{2y}}{C_\circ r^y}
                 \langle S_rL_D(z+D)\rangle
 -\left[\frac{C_{LL}}{C_\circ}+\kappa\log(D/r)\right]\widehat a.
 \label{eq:probe-b}
\end{align}
The probes have their own disjoint source disks.
The pairings~\eqref{eq:low-even-pairings} show that this linear
system returns $(v,a,b)$ exactly on the three basis fields.
Moreover, the vacuum expectation equals $v$ by the definition of the
vacuum coefficient. Applying~\eqref{eq:Pi4-35} to the remaining
source and using bounded gluing yields
\begin{equation}\label{eq:probe-error}
|\widehat a-a|\le CMt^{\eta_4}[1+\log(1/t)],\qquad
|\widehat b-b|\le CMt^{\eta_4}[1+\log(1/t)]^2.
\end{equation}
The second logarithm comes from the triangular subtraction in
\eqref{eq:probe-b}.

For each regulated tree define the combined root source
$S_{T,\boldsymbol\epsilon}=\sum_j
S_{T,j}^{\boldsymbol\epsilon}$, with the root terms from the proof
of Theorem~\ref{thm:five-tree}. Denote its three readouts
\eqref{eq:probe-v}--\eqref{eq:probe-b} by
$\widehat{\mathbf C}_{T,\boldsymbol\epsilon,t}$, and set
$\widetilde e_4(t)=t^{\eta_4}[1+\log(1/t)]^2$.
The triangle inequality, the separate coefficient convergence, and
\eqref{eq:probe-error} imply
\begin{equation}\label{eq:tree-independent-readout}
|\widehat{\mathbf C}_{T,\boldsymbol\epsilon,t}
  -\widehat{\mathbf C}_{T',\boldsymbol\epsilon',t'}|
 \le C_K[E_T(\boldsymbol\epsilon)+E_{T'}(\boldsymbol\epsilon')
                    +\widetilde e_4(t)+\widetilde e_4(t')].
\end{equation}
All four groups of parameters may tend to zero independently after
the mesh limit. In the exact regulated recursion above,
$S_{T,\boldsymbol\epsilon}=F_{\boldsymbol\zeta,r}$; the displayed
bound also records the approximation errors of its individual
coefficient maps. In deriving the estimate, both probes act on the
same regulated source, so the subtraction in~\eqref{eq:probe-b}
cancels that source's own charged logarithm before we compare
coefficient limits.

Write
$(v_{T,\boldsymbol\epsilon},a_{T,\boldsymbol\epsilon},
 b_{T,\boldsymbol\epsilon})=\Pi_4S_{T,\boldsymbol\epsilon}$,
and let $B=B(\boldsymbol\zeta)$ be the limiting neutral coefficient
from Definition~\ref{def:four-source}. The corresponding norm
estimate is
\begin{equation}\label{eq:neutral-35}
\begin{split}
\bigl\|r^{-y}[S_{T,\boldsymbol\epsilon}
        -v_{T,\boldsymbol\epsilon}\mathbf1]
   -a_{T,\boldsymbol\epsilon}L_r-BE^\circ\bigr\|_{D,*}
 \le C_KD^{-y}\{E_T(\boldsymbol\epsilon)
       +(r/D)^{\eta_4}[1+\log(D/r)]\}.
\end{split}
\end{equation}
We subtract the regulated vacuum and charged coefficients before
normalizing. The remaining coefficient difference multiplies only
$E^\circ$, whose norm is bounded by $CD^{-y}$, so it is controlled
by $E_T(\boldsymbol\epsilon)$ while the collision and regulator
scales vary independently.

On an overlap put
$\Gamma_{T'T}=\mathbf C_T^0-\mathbf C_{T'}^0$.
Equation~\eqref{eq:five-tree-39} implies the affine compatibility law
$\mathbf H_{T'}=\mathbf H_T+\Gamma_{T'T}$.
By their definition, these differences obey the cocycle relation
\[
\Gamma_{T''T'}+\Gamma_{T'T}=\Gamma_{T''T}
\]
on every common overlap of three descriptions. Abbreviating
$\Gamma_{T_jT_i}$ to $\Gamma_{ji}$, we obtain for the two paths
from $T_1$ to $T_4$ in Figure~\ref{fig:pentagon}
\begin{equation}\label{eq:pentagon}
\Gamma_{21}+\Gamma_{32}+\Gamma_{43}
 =\Gamma_{51}+\Gamma_{45}.
\end{equation}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  every node/.style={align=center,inner sep=4pt},
  >={Stealth[length=2mm]},line width=.65pt]
\node (T1) at (-3.8,1) {$T_1$\\$(((12)3)4)$};
\node (T2) at (0,2.8) {$T_2$\\$((1(23))4)$};
\node (T3) at (3.8,1) {$T_3$\\$(1((23)4))$};
\node (T4) at (2.4,-1.7) {$T_4$\\$(1(2(34)))$};
\node (T5) at (-2.4,-1.7) {$T_5$\\$((12)(34))$};
\draw[->] (T1) -- node[above,sloped] {$\Gamma_{21}$} (T2);
\draw[->] (T2) -- node[above,sloped] {$\Gamma_{32}$} (T3);
\draw[->] (T3) -- node[right] {$\Gamma_{43}$} (T4);
\draw[->] (T1) -- node[left] {$\Gamma_{51}$} (T5);
\draw[->] (T5) -- node[below] {$\Gamma_{45}$} (T4);
\end{tikzpicture}
\caption{The five binary groupings of four inputs. On a common
overlap, each edge is labeled by the difference of the
corresponding limiting coefficient vectors. The sums along the two
paths agree by telescoping, as in \eqref{eq:pentagon}.}
\label{fig:pentagon}
\end{figure}

Both sides telescope to $\mathbf C_{T_1}^0-\mathbf C_{T_4}^0$.
Theorem~\ref{thm:five-tree} supplies the separate limits that make
these differences well defined for the renormalized sources.
Comparisons involving a mixed pair or triple use the full four-block
domain of Theorem~\ref{thm:Pi4}, and their independently regulated
readouts satisfy~\eqref{eq:tree-independent-readout}.

\section{Connectivity asymptotics}
\label{sec:collision-probabilities}

The coefficient system also describes ordinary connection events.
We first consider two close pairs, where matching the logarithmic
subtraction to the distance between the pairs permits independent
collision rates. We then apply the four-density expansion to a
six-mark probability ratio.

\subsection{Two shrinking pairs}
\label{subsec:double-pair}

In the balanced chart let $s_0=rb$ be the distance between
the pair centers and $\epsilon_i=a_i/b$ the two relative pair
separations. Use the same reference length $s_0$ for both
compensated pair quotients:
\[
\widetilde Z_i
 =Q_{r\delta_i}-\kappa\log(s_0/|r\delta_i|)E^\circ
 =L_{s_0}+R_{r\delta_i}.
\]
Each field in the $i$th expression is evaluated at $z+rm_i$.
The pair remainder estimate and Lemma~\ref{lem:substitution} imply
\[
\|s_0^{2y}[\widetilde Z_1\widetilde Z_2
                         -L_{s_0}L_{s_0}]\|_{\mathrm{loc},*}
 \le C(q_{\epsilon_1}+q_{\epsilon_2}).
\]
After rescaling by $s_0$, the centers have unit separation. The
even coefficient table and bounded extraction therefore give
\begin{equation}\label{eq:double-pair-limit}
\Pi_4[s_0^{2y}\widetilde Z_1\widetilde Z_2]
 =\left(C_{LL},0,\frac{C_{LLL}}{C_\circ}\right)
        +O(q_{\epsilon_1}+q_{\epsilon_2}).
\end{equation}
Both error terms vanish independently. The common reference length
is what keeps the other logarithmic factor bounded during each
replacement; expanding the uncompensated quotients would instead
produce mixed terms such as
$q_{\epsilon_1}|\log\epsilon_2|$.

\subsection{A six-mark probability ratio}
\label{subsec:six-mark}

Cluster signs translate the field expansion into a question about
which marked sites are connected. Work in the full plane and assign
each open cluster an independent fair sign, with value zero at
closed sites, as in Section~\ref{def:fields}. For $2n$ distinct
sites, the conditional expectation of their sign product is one
exactly when every site is open and every marked cluster contains
an even number of marks. Its expectation is therefore the
probability of this parity event. Equivalently, after observing the
configuration we can pair the marks so that each pair lies in one
open cluster; the paths realizing different pairs may share sites.

Fix four distinct normalized positions $\boldsymbol\zeta$ in a
compact shape set $K$, place them at $r\zeta_j$, and place the two
remaining marks at $-D,D$. Let $\mathcal E_4(r)$ be the parity
event for the nearby four marks, $\mathcal C_2(D)$ the connection
of the distant pair, and $\mathcal E_6(r,D)$ the parity event for
all six marks. The last event allows marked-cluster sizes $6$,
$4+2$, and $2+2+2$. Define
\begin{equation}\label{eq:six-ratio-def}
\mathscr R_{\boldsymbol\zeta}(t)
 =\lim_{a\downarrow0}
 \frac{\mathbb P_a(\mathcal E_6(r,D))}
      {\mathbb P_a(\mathcal E_4(r))\mathbb P_a(\mathcal C_2(D))},
\qquad t=r/D.
\end{equation}
The six density-normalization factors in the numerator cancel
against the four and two factors in the denominator. At fixed distinct marks each parity event is a finite union of exact even-block partitions, so its normalized mesh limit follows from \cite[Theorem~10.1(i) and Lemma~11.1]{PaperI}. This identifies the ratio with the corresponding density correlations before the four nearby marks are brought together.

\begin{theorem}[Six-mark connectivity asymptotic]
\label{thm:six-mark}
For the normalized density sources and common extraction constructed
above, uniformly on compact nondegenerate shape sets,
\begin{equation}\label{eq:six-ratio}
\mathscr R_{\boldsymbol\zeta}(t)
 =1+\Lambda_{\boldsymbol\zeta}t^y\log(1/t)
       +M_{\boldsymbol\zeta}t^y
       +O_K(t^{y+\eta_4}[1+\log(1/t)]),
\end{equation}
where $V(\boldsymbol\zeta)>0$ and
\begin{align}
\Lambda_{\boldsymbol\zeta}
 &=\frac{2^y\kappa C_\circ A(\boldsymbol\zeta)}
          {V(\boldsymbol\zeta)},\label{eq:six-Lambda}\\
M_{\boldsymbol\zeta}
 &=\frac{2^y}{V(\boldsymbol\zeta)}
 \{A(\boldsymbol\zeta)[C_{LL}-\kappa C_\circ\log2]
                      +C_\circ B(\boldsymbol\zeta)\}.
 \label{eq:six-M}
\end{align}
The mesh limit is taken before $t\downarrow0$. These shape
coefficients agree with those computed in every admissible fusion
tree of Theorem~\ref{thm:five-tree}, with its finite correction
included.
\end{theorem}

\begin{proof}
The cluster-sign identity expresses each normalized probability in
\eqref{eq:six-ratio-def} as a density correlation. Scale covariance
and the definition of the vacuum coefficient imply
$\langle F_{\boldsymbol\zeta,r}\rangle=V(\boldsymbol\zeta)$,
while the distant two-point function is
$\langle\Phi(-D)\Phi(D)\rangle=(2D)^{-2x}$.
To bound $V$ below, work at unit scale and pair marks $1,2$ and $3,4$. If both pairs are connected, every marked cluster is even, including when all four marks join. The two pair connections are increasing events, so FKG bounds the probability of their intersection below by the product of their probabilities. Multiplying by the four density factors and using \eqref{eq:fieldnorms} gives
\[
 V(\boldsymbol\zeta)\ge
 |\zeta_1-\zeta_2|^{-2x}|\zeta_3-\zeta_4|^{-2x}.
\]
This bound is uniformly positive on $K$.

Pair~\eqref{eq:common-four-expansion} with the distant density pair.
The normalized three-point functions are
\begin{align*}
\langle E^\circ(0)\Phi(-D)\Phi(D)\rangle
 &=C_\circ 2^{y-2x}D^{-y-2x},\\
\langle L_r(0)\Phi(-D)\Phi(D)\rangle
 &=2^{y-2x}D^{-y-2x}
       [C_{LL}+\kappa C_\circ\log(D/(2r))].
\end{align*}
Dividing by $V(\boldsymbol\zeta)(2D)^{-2x}$ and writing
$\log(D/(2r))=\log(1/t)-\log2$ yields
\eqref{eq:six-Lambda} and~\eqref{eq:six-M}.
The two distant roots lie in disjoint source disks;
after their local one-arm normalization, their joint completion
has norm $O(D^{-2x})$. Bounded gluing therefore turns the source
error in~\eqref{eq:common-four-expansion} into the remainder in
\eqref{eq:six-ratio}, uniformly on $K$. Finally,
\eqref{eq:five-tree-39} identifies the common coefficient vector
with the scalar and remainder contributions of each admissible
tree.
\end{proof}

Thus the ratio tends to one, with a logarithmic correction and a
specified finite coefficient at order $t^{5/4}$. The formula for
$M_{\boldsymbol\zeta}$ also applies when
$\Lambda_{\boldsymbol\zeta}=0$. Its event includes all three even
marked-cluster patterns, so the expansion describes their combined
probability.

\section{Further questions}\label{sec:scope}
The logarithmic three-point constant $C_{LLL}$ remains to be
evaluated. Its
convergent separated detector is given in
\eqref{eq:LLL-detector}. The Ward and scalar null identities determine
the form of this correlation and make its value independent of the
reference lengths. A numerical or analytic evaluation would make the
even coefficient table and the balanced-tree formulas more explicit.

For each of the five descriptions, we have constructed separately
convergent maps for the three even coefficients and their finite
corrections. The corrected maps have the same sum. Further fields can be studied by extending the
extraction and identifying their propagation rates. In particular, the
angular components in the triple remainder are natural
objects for such an extension. The uniform estimates established here
provide the substitution step for any additional coefficient that can
be constructed in the same local norm.

A broader construction would place all generated local fields in a
common source space and prove that sewing extends continuously to that
space. Such a theorem would establish the existence of arbitrary
finite correlations and their independence of the chosen decomposition
into local pieces. The bounded completion maps used here supply the
geometric operation, while the estimates for renormalized sources
control its passage to local limits. Extending that control to a
space closed under the required products is a natural next problem.

\appendix
\section{Normalization and exponent dictionary}\label{app:dictionary}
The constants in this table use the normalization of Section~\ref{def:fields}. A relative exponent is the power of the collision radius in a
normalized packet. Adding the dimension of that packet identifies
the dimension of its coefficient field.

\begingroup
\small
\begin{longtable}{>{\raggedright\arraybackslash}p{0.32\textwidth}>{\raggedright\arraybackslash}p{0.18\textwidth}>{\raggedright\arraybackslash}p{0.40\textwidth}}
\toprule
Symbol or quantity & Value & Meaning\\
\midrule
\endfirsthead
\toprule Symbol or quantity & Value & Meaning\\\midrule
\endhead
$x$ & $5/48$ & Density dimension.\\
$y$ & $5/4$ & Scalar and logarithmic dimensions.\\
$k=y-2x$ & $25/24$ & Pair-quotient exponent.\\
$s=y-x$ & $55/48$ & Candidate critical order in an odd scalar packet; its coefficient vanishes.\\
$p$ & $3/2$ & Relative order of the first possible scalar correction.\\
$x+p$ & $77/48$ & Dimension of $\Psi$.\\
$\kappa$ & Positive, fixed in Paper~III & Logarithmic mixing coefficient.\\
$\mathfrak k$ & Positive & Block constant in \eqref{eq:Psi-normalization}.\\
$C_\circ$ & Positive & Normalization in $\langle E^\circ\Phi\Phi\rangle$.\\
$C_{LL}$ & Fixed in Paper~III & Leading logarithmic--density coefficient and the matched even normalization.\\
$a_L$ & $C_{LL}/C_\circ-18\kappa/5$ & Subleading logarithmic--density coefficient multiplying $\Psi$.\\
$C_{LLL}$ & Unevaluated & Logarithmic three-point amplitude.\\
$\eta_4$ & Positive & Gap in the common four-input extraction.\\
\bottomrule
\end{longtable}
\endgroup

Changing the reference length transforms the logarithmic packet by
\[
L_{\ell'}=L_\ell-\kappa\log(\ell'/\ell)E^\circ.
\]
Consequently the scalar coefficient changes with the logarithmic
reference length, while the compensated source keeps its original
regulator prescription.

\section{Use of generative AI}
The author conceived the research program before using generative AI. ChatGPT 6 (OpenAI) assisted extensively with proof strategies, mathematical arguments, calculations, and the drafting and revision of the manuscript. The author used Claude Fable 5.2 Max (Anthropic) for partial checks of selected arguments and calculations. The author takes responsibility for the manuscript.

\begingroup
\small
\raggedright

\endgroup


\begin{thebibliography}{99}

\bibitem{PaperI}
A.~Gandolfi, \emph{Towards a conformal field theory of critical percolation. I. The bulk stress tensor and Ward identities}, Hexagon preprint \href{https://hexagonmath.org/2611.00497v2}{hexagon:2611.00497v2} (2026).
% Hexagon contributor note for hexagon:2611.00497v2
% Contributor credit: Alberto Gandolfi. Text origin: A mix of human-written and AI-generated. Some parts of this contribution, but not all, have been checked and understood by a human. Declared AI tools: OpenAI ChatGPT 6.3 Pro; Anthropic Claude Fable 5.2 Max

\bibitem{PaperII}
A.~Gandolfi, \emph{Towards a conformal field theory of critical percolation. II. Scalar responses and null identities}, Hexagon preprint \href{https://hexagonmath.org/2611.00651v2}{hexagon:2611.00651v2} (2026).
% Hexagon contributor note for hexagon:2611.00651v2
% Contributor credit: Alberto Gandolfi. Text origin: A mix of human-written and AI-generated. Some parts of this contribution, but not all, have been checked and understood by a human. Declared AI tools: OpenAI ChatGPT 6.3 Pro; Anthropic Claude Fable 5.2 Max

\bibitem{PaperIII}
A.~Gandolfi, \emph{Towards a conformal field theory of critical percolation. III. Quantitative mixed fusion and subleading fields}, companion manuscript, Hexagon preprint \href{https://hexagonmath.org/2611.01000v2}{hexagon:2611.01000v2} (2026).

\bibitem{Cardy}
J.~L.~Cardy, \emph{Critical percolation in finite geometries}, J. Phys. A \textbf{25} (1992), L201--L206. \href{https://arxiv.org/abs/hep-th/9111026}{arXiv:hep-th/9111026}.

\bibitem{Smirnov}
S.~Smirnov, \emph{Critical percolation in the plane: conformal invariance, Cardy's formula, scaling limits}, C. R. Acad. Sci. Paris S\'er. I Math. \textbf{333} (2001), 239--244. \href{https://doi.org/10.1016/S0764-4442(01)01991-7}{doi:10.1016/S0764-4442(01)01991-7}.

\bibitem{LSW}
G.~F.~Lawler, O.~Schramm and W.~Werner,
\emph{One-arm exponent for critical 2D percolation},
Electron. J. Probab. \textbf{7} (2002), paper 2, 1--13.
\href{https://arxiv.org/abs/math/0108211}{arXiv:math/0108211}.

\bibitem{SW}
S.~Smirnov and W.~Werner,
\emph{Critical exponents for two-dimensional percolation},
Math. Res. Lett. \textbf{8} (2001), 729--744.
\href{https://arxiv.org/abs/math/0109120v2}{arXiv:math/0109120v2}.

\bibitem{CNFull}
F.~Camia and C.~M.~Newman,
\emph{Two-dimensional critical percolation: The full scaling limit},
Comm. Math. Phys. \textbf{268} (2006), 1--38.
\href{https://arxiv.org/abs/math/0605035}{arXiv:math/0605035}.

\bibitem{CNExploration}
F.~Camia and C.~M.~Newman,
\emph{Critical percolation exploration path and SLE(6): A proof of
convergence}, Probab. Theory Related Fields \textbf{139} (2007),
473--519. \href{https://arxiv.org/abs/math/0604487v2}{arXiv:math/0604487v2}.

\bibitem{SS}
O.~Schramm and S.~Smirnov, with an appendix by C.~Garban, \emph{On the scaling limits of planar percolation}, Ann. Probab. \textbf{39} (2011), no.~5, 1768--1814.
\href{https://arxiv.org/abs/1101.5820}{arXiv:1101.5820}.

\bibitem{GPSMeasures}
C.~Garban, G.~Pete and O.~Schramm, \emph{Pivotal, cluster and interface measures for critical planar percolation}, J. Amer. Math. Soc. \textbf{26} (2013), no.~4, 939--1024.
\href{https://arxiv.org/abs/1008.1378v5}{arXiv:1008.1378v5}. Numbered statements refer to version~5.

\bibitem{CamiaDensity}
F.~Camia, \emph{Conformal covariance of connection probabilities
and fields in 2D critical percolation},
Comm. Pure Appl. Math. \textbf{77} (2024), 2138--2176.
\href{https://doi.org/10.1002/cpa.22171}{doi:10.1002/cpa.22171}.

\bibitem{Zhan}
D.~Zhan, \emph{Two-curve Green's function for 2-SLE: The interior
case}, Comm. Math. Phys. \textbf{375} (2020), 1--40.
\href{https://arxiv.org/abs/1806.09663v2}{arXiv:1806.09663v2}.

\bibitem{VJS}
R.~Vasseur, J.~L.~Jacobsen and H.~Saleur, \emph{Logarithmic observables in critical percolation}, J. Stat. Mech. Theory Exp. (2012), L07001. \href{https://arxiv.org/abs/1206.2312}{arXiv:1206.2312}.

\bibitem{CFLog}
F.~Camia and Y.~Feng,
\emph{Logarithmic correlation functions in 2D critical percolation},
J. High Energy Phys. \textbf{08} (2024), 103.
\href{https://arxiv.org/abs/2403.18576}{arXiv:2403.18576}.

\bibitem{CFOPE}
F.~Camia and Y.~Feng,
\emph{Conformally covariant probabilities, operator product
expansions, and logarithmic correlations in two-dimensional
critical percolation}.
\href{https://arxiv.org/abs/2407.04246v2}{arXiv:2407.04246v2},
26 August 2025.

\bibitem{CFEnergy}
F.~Camia and Y.~Feng,
\emph{The percolation energy field and its logarithmic partner}.
\href{https://arxiv.org/abs/2508.16047v2}{arXiv:2508.16047v2}, 1 June 2026.

\bibitem{HJS}
Y. He, J. L. Jacobsen and H. Saleur, \emph{Geometrical four-point functions in the two-dimensional critical $Q$-state Potts model: the interchiral conformal bootstrap}, J. High Energy Phys. \textbf{12} (2020), 019.
\href{https://doi.org/10.1007/JHEP12(2020)019}{doi:10.1007/JHEP12(2020)019}.
\href{https://arxiv.org/abs/2005.07258}{arXiv:2005.07258}.

\bibitem{He}
Y.~He, \emph{Logarithmic operators in $c=0$ bulk CFTs},
SciPost Phys. \textbf{19} (2025), 008.
\href{https://doi.org/10.21468/SciPostPhys.19.1.008}{doi:10.21468/SciPostPhys.19.1.008}.

\bibitem{NRJ}
R.~Nivesvivat, S.~Ribault and J.~L.~Jacobsen, \emph{Critical loop models are exactly solvable}, SciPost Phys. \textbf{17} (2024), 029. \href{https://arxiv.org/abs/2311.17558}{arXiv:2311.17558}.

\bibitem{CHI}
D.~Chelkak, C.~Hongler and K.~Izyurov, \emph{Conformal invariance of spin correlations in the planar Ising model}, Ann. of Math. \textbf{181} (2015), 1087--1138. \href{https://arxiv.org/abs/1202.2838}{arXiv:1202.2838}.

\bibitem{KRVLocal}
A.~Kupiainen, R.~Rhodes and V.~Vargas, \emph{Local conformal structure of Liouville quantum gravity}, Comm. Math. Phys. \textbf{371} (2019), no.~3, 1005--1069.
\href{https://doi.org/10.1007/s00220-018-3260-3}{doi:10.1007/s00220-018-3260-3}.
\href{https://arxiv.org/abs/1512.01802v3}{arXiv:1512.01802v3}.

\bibitem{KRVDOZZ}
A.~Kupiainen, R.~Rhodes and V.~Vargas, \emph{Integrability of Liouville theory: proof of the DOZZ formula}, Ann. of Math. \textbf{191} (2020), 81--166. \href{https://arxiv.org/abs/1707.08785}{arXiv:1707.08785}.

\bibitem{BW}
G.~Baverez and M.~D.~Wong, \emph{Fusion asymptotics for Liouville correlation functions}, Ann. Inst. Henri Poincar\'e Probab. Stat. \textbf{61} (2025), no.~3, 2004--2035.
\href{https://doi.org/10.1214/24-AIHP1489}{doi:10.1214/24-AIHP1489}.
First preprint version, \href{https://arxiv.org/abs/1807.10207v1}{arXiv:1807.10207v1} (2018).

\bibitem{GKRVBootstrap}
C.~Guillarmou, A.~Kupiainen, R.~Rhodes and V.~Vargas, \emph{Conformal bootstrap in Liouville theory}, Acta Math. \textbf{233} (2024), no.~1, 33--194.
\href{https://doi.org/10.4310/ACTA.2024.v233.n1.a2}{doi:10.4310/ACTA.2024.v233.n1.a2}.
\href{https://arxiv.org/abs/2005.11530}{arXiv:2005.11530}.

\bibitem{GKRVSegal}
C.~Guillarmou, A.~Kupiainen, R.~Rhodes and V.~Vargas, \emph{Segal's axioms and bootstrap for Liouville theory}, Ann. of Math., to appear. \href{https://annals.math.princeton.edu/articles/22379}{Journal listing}. \href{https://arxiv.org/abs/2112.14859}{arXiv:2112.14859}.

\bibitem{Blocks2026}
G.~Baverez, C.~Guillarmou, A.~Kupiainen, R.~Rhodes and Y.~Xie, \emph{Virasoro Conformal Blocks and modular functor from Liouville CFT}, \href{https://arxiv.org/abs/2610.03540}{arXiv:2610.03540}, 2 October 2026.

\bibitem{BI}
D.~Beliaev and K.~Izyurov, \emph{A proof of factorization formula for critical percolation}, Comm. Math. Phys. \textbf{310} (2012), 611--623. \href{https://arxiv.org/abs/1011.5822}{arXiv:1011.5822}.

\bibitem{Conijn}
R.~Conijn, \emph{Factorization formulas for 2D critical percolation, revisited}, Stochastic Process. Appl. \textbf{125} (2015), 4102--4116. \href{https://arxiv.org/abs/1502.04387}{arXiv:1502.04387}.

\bibitem{DV}
G.~Delfino and J.~Viti, \emph{On three-point connectivity in two-dimensional percolation}, J. Phys. A \textbf{44} (2011), 032001. \href{https://arxiv.org/abs/1009.1314}{arXiv:1009.1314}.

\bibitem{ACSW}
M.~Ang, G.~Cai, X.~Sun and B.~Wu, \emph{Integrability of Conformal Loop Ensemble: Imaginary DOZZ Formula and Beyond}, \href{https://arxiv.org/abs/2107.01788v4}{arXiv:2107.01788v4}, 27 December 2024.

\bibitem{Cai2026}
G.~Cai, \emph{Boundary four-point connectivities of conformal loop ensembles}, \href{https://arxiv.org/abs/2603.28161v2}{arXiv:2603.28161v2}, 6 April 2026.

\bibitem{Ang2026}
M.~Ang, G.~Cai, J.~L.~Jacobsen, R.~Nivesvivat, P.~Roux, X.~Sun and B.~Wu, \emph{Exact solution of three-point functions in critical loop models}, \href{https://arxiv.org/abs/2604.05503}{arXiv:2604.05503}, 7 April 2026.

\bibitem{Pommerenke}
C.~Pommerenke, \emph{Boundary Behaviour of Conformal Maps}, Grundlehren der mathematischen Wissenschaften \textbf{299}, Springer, 1992. \href{https://doi.org/10.1007/978-3-662-02770-7}{doi:10.1007/978-3-662-02770-7}.

\end{thebibliography}
\end{document}